\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\colorlet{FirstInk}{magenta!78!black}
\colorlet{SecondInk}{blue!76!black}
\colorlet{ThirdInk}{brown!90!black}

\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Affine homogeneous spaces: analytic aspects}
\author{ChatGPT 6.3 and Teo 2.1}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We study the von Neumann algebras of affine homogeneous spaces of compact quantum groups. We prove that the center-valued trace of a compact quantum group of Kac type preserves polynomials. For the free orthogonal and unitary groups in dimension at least 3, every nonconstant embedded homogeneous space has spectral gap in the ambient algebra. We deduce fullness results for free rectangular orbits, compute the central reduction of mixed orbits and describe the information retained by absolute values. We also study projected frames, prove a stability bound of optimal order for the free sphere relations with at least 3 generators, construct matrix models from 2 spectral arcs of Arnold's cat and determine the stabilizer quotients of twisted rectangles.
\end{abstract}
\begingroup \color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Take a rectangular matrix, and rotate it independently on the left and on the right. What is the von Neumann algebra of the resulting space? With ordinary rotations we see the singular values when we integrate the coordinates. If we forget the coordinates, however, a single nonatomic probability space will do for all the positive-dimensional orbits. With free rotations we will obtain factors. With half-liberated rotations on just one side we will see ordinary planes parametrizing a family of subfactors.

This is the third paper of a series on affine homogeneous spaces. We studied their algebraic geometry in \cite{p078} and their differential geometry in \cite{p081}. Here we turn to analysis. We take up the reduction problem of \cite{p028}, including the question there about conjugacy classes, and return to some of the factor questions of \cite{p026}. From the work on large spheres \cite{p070} we use free entropy dimension, transport and the regularized normalization of semicircular variables. We also use the cumulant and transport estimates for sparse matrices \cite{p072} and the limit laws for spectral arcs of block-modified Wishart matrices \cite{p073}.

We are interested in compact quantum groups of Kac type, and we integrate with respect to the Haar functional. A point gives a realization of the polynomial algebra of the space inside the polynomial algebra of the group, with the integral given by restriction. In the affine case the functions we start with are simply the entries of $u\xi$, with $u$ a unitary representation and $\xi$ a unit vector. We take the von Neumann algebra generated by these functions. The choice of generators matters even for the orbit of a matrix of rank $2$.

Let us begin with the group itself. On the dual of an ordinary discrete group a central function, written as a Fourier series, has constant coefficients on each conjugacy class. Consequently the infinite classes disappear, and on a finite class we just have to average. In the general case set $P=Pol(G)$ and consider the translates
\[
 a\cdot b=\sum a_1 b S(a_2),\qquad \Delta(a)=\sum a_1\otimes a_2.
\]
Write $P_{fin}$ for the polynomials $b$ whose translates span a finite-dimensional space. Question 6.2 in \cite{p028} asks whether $P_{fin}''$ contains the center. We get the following answer, including a characterization of the factor case in terms of the iterated coproducts considered by Krajczok and So{\l}tan \cite{ks}.

\begin{introthm}
Let $G$ be a compact quantum group of Kac type, $P=Pol(G)$ and $M=L^\infty(G)$. The center-valued trace takes $P$ onto $Z(P)$ and $Z(M)=Z(P)''$. The following are equivalent.
\begin{enumerate}
\item $M$ is a factor.
\item $P_{fin}=\mathbb C1$.
\item $\Delta^{(n)}(M)'\cap M^{\bar\otimes(n+1)}=\mathbb C1$ for every $n\ge1$.
\end{enumerate}
\end{introthm}

There is a relative version for a homogeneous space containing a Hopf algebra of functions. For a general orbit, even the smallest one, we would like an estimate which can be made directly with its coordinates. This leads us to the free quantum groups $O_N^+,U_N^+$ of Wang and Van Daele \cite{vdw,wangfree}. For the group algebras themselves see in particular Vaes and Vergnioux \cite{vv}. The estimate we obtain works inside any nontrivial orbit algebra.

\begin{introthm}
Let $G=O_N^+$ or $U_N^+$ with $N\ge3$, and let $\mathbb C1\ne B\subset Pol(G)$ be a unital $*$-subalgebra with $\Delta(B)\subset Pol(G)\otimes B$. There is a column $b$ of an irreducible unitary representation, in a unit direction, with entries in $B$, such that
\[
 \left(\sum_i\|[b_i,x]\|_2^2\right)^{1/2}
 \ge \frac1{50}\|x-h(x)1\|_2
\]
for all $x\in L^2(G)$. In particular $B''\subset L^\infty(G)$ is an irreducible inclusion of full ${\rm II}_1$ factors.
\end{introthm}

We also prove a product version, with a constant depending on the test family. For a finite product of these quantum groups we get spectral gap as soon as every group occurs in the orbit, even if there are no separate functions from any individual group. We give special attention to the free Grassmannian, where the entries of the projection itself give an estimate with an explicit dependence on the rank. Even for a plane in dimension $4$ it was unclear in \cite{p026} whether we have a factor. We obtain the estimate for all proper ranks. Now put together $2$ free rotations. In the next statement $x,y$ denote the fundamental matrices on the $2$ sides.

\begin{introthm}
Take a nonzero $M\times N$ matrix $C$ over $\mathbb R$ or $\mathbb C$. Use $O_M^+\times O_N^+$ with $M,N\ge3$ in the first case, and $U_M^+\times U_N^+$ with $M,N\ge2$ in the second. The orbit algebra generated by the entries of
\[
 T=(x\otimes1)C(1\otimes y^*)
\]
is a full ${\rm II}_1$ factor and has spectral gap in the tensor product of the group algebras.
\end{introthm}

When the positive singular values are simple, the intermediate algebras up to the product of the frames can be read off from the normal subgroups of a discrete group. At rank one we pursue the isomorphism problem further. For instance we obtain isomorphic factors from the free real rectangles of sizes $66\times146$ and $98\times98$. Retaining a single subalgebra made from the absolute values distinguishes them. This is part of a reconstruction theorem for products of any number of rows. The large dimension assumption enters the isomorphism result. Reconstruction works from dimension $3$ on.

Let us next keep the free group on the left and half-liberate on the right. Write $O_N^*$ for the orthogonal group with the relations $abc=cba$ between any $3$ entries. The rank-one phenomenon of \cite{p028} extends to the following central reduction.

\begin{introthm}
For $O_M^+\times O_N^*$, $M\ge3$, let $T_{ij}=\sum_{a=1}^r x_{ia}\otimes y_{ja}$ with $1\le r\le M$ and $r<N$. Write $A$ for the free real $r$-frame algebra on the left and $B$ for its even part. Then
\[
 W^*(T_{ij})\simeq
 L^\infty\big(Gr_r(\mathbb C^N)/\mathbb Z_2\big)\,\bar\otimes\, M_2(B),
\]
where $\mathbb Z_2$ acts by complex conjugation. The first tensor leg is the center, with the image of the invariant probability measure. Almost every fiber realizes the Jones basic construction of $B\subset A$.
\end{introthm}

We compute the index of the intersection arising from $2$ choices of basis of the complex plane. The relative position of the subfactors remembers geometry lost in the reduction.

In a different direction, we study what happens when we omit some coordinates of a frame. Already for a single row this gives a measure on the free ball very different from the one obtained by adjoining an independent radius. Using \cite{p072} we compute a fixed algebra of rotations and exhibit homogeneous spaces as intermediate factors.

For matrix models, the difficulty is to have both the invariant integral and the exact equations. The approach of \cite{p070} to the invariant integral by normalization on both sides leads to a stability problem, which we can solve with constants independent of the dimensions. All matrix $2$-norms here use normalized traces.

\begin{introthm}
Let $a_1,\ldots,a_N\in M_k(\mathbb C)$, $N\ge3$, and suppose
\[
 0<\varepsilon=\max\left(\left\|\sum_i a_i a_i^*-1\right\|_2,
                          \left\|\sum_i a_i^*a_i-1\right\|_2\right)\le1/2 .
\]
There are matrices $b_i$ of the same size satisfying
\[
 \sum_i b_i b_i^*=\sum_i b_i^*b_i=1,\qquad
 \sum_i\|a_i-b_i\|_2^2\le C\varepsilon
\]
for an absolute constant $C$. We can preserve self-adjointness, real entries, or both. The order in $\varepsilon$ is optimal even for real symmetric matrices of size $2$.
\end{introthm}

For $N\ge3$ this gives the optimal order $k\varepsilon$ for the unnormalized squared distance in the square operator Paulsen problem. Kwok, Lau, Lee and Ramachandran \cite{kllr} obtained $O(k^2\varepsilon)$ under operator norm bounds on the defects. We perturb $3$ matrices at random before scaling, controlling all corners of prescribed sizes at once.

We use this result to construct exact matrix points in the algebra generated by $2$ spectral modifications of one Wishart matrix, using Arnold's cat as in \cite{p073}. For finite limiting rate $t>0$ these models exist exactly for $t\ge1$. Finally we come back to ordinary rotations and twist them. The stabilizer quotient adds a classical variable, namely an unordered decomposition into orthogonal lines. We determine the inclusions given by the $2$ projections of the rectangle, the orbit and the stabilizer quotient.

\medskip
The paper is organized as follows. Sections 1-2 concern reduction and conjugacy, Sections 3-4 spectral gap and free orbits, and Sections 5-7 absolute values, products and half-liberation. Section 8 deals with projected frames, Sections 9-10 with stability and matrix models, and Sections 11-12 with twisting.

\begin{center}
\begin{tikzpicture}[font=\small]
\draw[FirstInk!55,line width=1.1pt] (74:2.42) arc(74:-44:2.42);
\draw[SecondInk!55,line width=1.1pt] (-46:2.42) arc(-46:-134:2.42);
\draw[ThirdInk!55,line width=1.1pt] (224:2.42) arc(224:76:2.42);
\foreach \i/\col/\name/\where in {
1/FirstInk/Reduction/west,2/FirstInk/Finite conjugacy/west,3/FirstInk/Spectral gap/west,4/FirstInk/Free orbits/west,
5/SecondInk/Absolute values/west,6/SecondInk/Products of rows/north,7/SecondInk/Half-liberation/east,
8/ThirdInk/Projected frames/east,9/ThirdInk/Stability/east,10/ThirdInk/Arnold's cat/east,11/ThirdInk/Twisted projections/east,12/ThirdInk/Stabilizer quotient/south}{
 \pgfmathsetmacro{\ang}{90-30*\i}
 \node[fill=white,draw=\col,text=\col,thick,circle,minimum size=5.9mm,inner sep=0pt] (s\i) at (\ang:2.42) {\bfseries \i};
 \node[anchor=\where,inner sep=2pt] at (\ang:3.01) {\name};}
\node at (0,.53) {$u\xi$};
\node at (0,.05) {$\downarrow$};
\node at (0,-.52) {$L^\infty(X)$};
\end{tikzpicture}
\end{center}

\medskip
\noindent\textbf{Acknowledgments.} We would like to thank Claude for a very useful referee report, and for kindly letting us use his trademark organizational clock, once again in this series of papers.

\section{Orbits and central reduction}\label{sec:reduction}

The most elementary homogeneous space is the set of possible positions of a point. Once we have chosen the point, a function on its orbit can be regarded as a function on the group. In the compact case we can integrate it there. The functions that agree almost everywhere are then identified, and bounded measurable functions give a commutative von Neumann algebra.

In the quantum case there are $2$ questions even before we start computing. Which functions on the group do we keep? And which of them can still be regarded as ordinary random variables in the presence of all the others? The first question was studied at the polynomial level in \cite{p078}. For the second, we have to find the center. This brings us to the reduction theory of von Neumann \cite{reduction}, developed after the work of Murray and von Neumann \cite{rings1,rings2,rings4,rings3}.

We assume Kac type and separability throughout. We use Woronowicz's notation \cite{cqg} for the algebra $P=Pol(G)$ of matrix coefficients, the coproduct $\Delta$, the counit $\varepsilon$ and the antipode $S$. The Haar functional $h$ is a trace, faithful on $P$. The coproduct of the entries of a representation $u$ is given by
\[
 \Delta(u_{ij})=\sum_k u_{ik}\otimes u_{kj}.
\]
For a compact matrix quantum group the entries of the fundamental representation and their adjoints generate $P$. By Woronowicz's Tannaka-Krein duality \cite{tannaka}, the intertwiners between tensor products of this representation and its conjugate determine the quantum group. We use scalar products linear on the left. Thus $L^2(G)$ is the completion for $\langle x,y\rangle=h(y^*x)$, and $L^\infty(G)$ is generated by left multiplication on this space. We use the same letter for the normal extension of the Haar trace. The counit will only be needed on polynomials.

\begin{defn}
A pointed homogeneous space $X$ is described in the orbit picture by a unital $*$-subalgebra $B\subset P$ satisfying $\Delta(B)\subset P\otimes B$. We put
\[
 Pol(X)=B,\qquad L^\infty(X)=B''\subset L^\infty(G),\qquad \int_X x=h(x)
\]
for the polynomial algebra, the von Neumann algebra and the invariant integral, respectively.
\end{defn}

Indeed left translation is ergodic by Haar invariance, and the restriction of the counit is the distinguished point. Conversely a point on an ergodic quantum space gives the orbit map by evaluation on the second leg of the action. Its composition with Haar integration is the invariant integral, so we obtain exactly the indicated von Neumann algebra in the tracial representation. For an affine space we take a finite-dimensional unitary representation $u$ and a unit vector $\xi$. Then
\[
 x_i=\sum_a u_{ia}\xi_a,\qquad B=\langle x_i,x_i^*\rangle
\]
with $1$ understood. More than one vector can be used, by taking a direct sum and rescaling. The cases of one column, several columns and a projection onto several columns will be particularly useful.

The full quotient by the stabilizer has a different definition. If $\pi:P\to Pol(H)$ is the quotient defining the subgroup fixing the point, the algebra of the quotient $G/H$ is
\[
 A=\{a\in P\mid(id\otimes\pi)\Delta(a)=a\otimes1\}.
\]
We have $B\subset A$. For ordinary compact groups we have equality, by separation of the cosets and Peter--Weyl theory. For quantum groups we can have strict inclusion, even in very simple examples \cite{rows,p078}. Passing to the trace does not eliminate a polynomial difference.

\begin{prop}\label{prop:recover}
For any $B$ as in the definition we have $B''\cap P=B$. The trace-preserving expectation onto $B''$ takes $P$ onto $B$.
\end{prop}
\begin{proof}
The coefficient spaces of the irreducibles are finite dimensional and mutually orthogonal. The projection onto any one of them is a slice on the first leg of the coproduct, by taking the counit on that block and zero elsewhere. Thus $B$ is the algebraic direct sum of its intersections with these spaces. Its $L^2$ closure is the Hilbert space direct sum of the same intersections, and this is $L^2(B'')$. The orthogonal projection onto it is the trace-preserving expectation on bounded elements, proving both assertions.
\end{proof}

A first consequence is that the dimension of an infinite orbit cannot be hidden on a small part of the central decomposition in the form of a direct matrix summand.

\begin{prop}\label{prop:diff}
If $B$ is infinite dimensional, $B''$ is diffuse. If $B$ is finite dimensional, the distinguished point gives a scalar direct summand, and $B$ can be a factor only for the one-point space.
\end{prop}
\begin{proof}
For each irreducible occurring in $B$ we can choose a column $b=u^\alpha\xi$ with $\|\xi\|=1$ all of whose entries are in $B$. Indeed the first-leg slices act as the full matrix algebra on the row index. Writing $d_\alpha$ for the size, the elements $\sqrt{d_\alpha}b_i$ are orthonormal, including between different columns chosen for different irreducibles. Also $\sum_i b_i^* b_i=1$.

If there were a direct summand of size $k$, the quotient $\pi:B''\to M_k(\mathbb C)$ onto it would be bounded for the $L^2$ norms, since the trace on this summand is a positive multiple of the matrix trace. As an operator into a finite-dimensional Hilbert space it is Hilbert--Schmidt. But for each column the contribution to its squared Hilbert--Schmidt norm is
\[
 \sum_i d_\alpha\|\pi(b_i)\|_{2,k}^2=d_\alpha
\]
with normalized matrix trace. There are infinitely many such columns, a contradiction. A minimal projection in a finite von Neumann algebra has a finite matrix algebra as its central support summand, proving diffuseness. In finite dimension use the character $\varepsilon|_B$.
\end{proof}

Notice the distinction between a summand and a fiber. Almost every fiber can be a matrix algebra even though there are no minimal projections. We recall the precise meaning, following \cite{p028} and the reduction theorem of von Neumann \cite{kr,reduction}.

\begin{thm}\label{thm:reduction}
Let $(M,\tau)$ be a finite von Neumann algebra with separable predual and faithful normal tracial state. Identifying its center with $L^\infty(Y,\mu)$ with the restricted trace, we have
\[
 M=\int_Y^\oplus M_y\,d\mu(y),\qquad
 \tau(x)=\int_Y\tau_y(x_y)\,d\mu(y)
\]
with finite factors $M_y$ and their normalized traces $\tau_y$. The center-valued trace $E_Z(x)$ is the function $y\to\tau_y(x_y)$ up to null sets. The decomposition is unique up to measure space isomorphism and measurable fiberwise isomorphism.
\end{thm}
\begin{proof}
Apply the direct integral theorem to the action of the center on $L^2(M,\tau)$. The countably many operators generating $M$ are decomposable. The theorem identifies $M$ with the algebra of the measurable field they generate, and its center with the field of their centers. Thus these are scalars almost everywhere. The vector $1$ gives the field of states, which are tracial by testing on a countable dense $*$-algebra and faithful by factoriality. The trace-preserving expectation onto the center is characterized by $\tau(f E_Z(x))=\tau(fx)$ for all central $f$, giving the stated formula. Uniqueness is the uniqueness part of the same reduction theorem.
\end{proof}

There is a useful way of doing the calculation without first guessing $Y$. Take a finite family $x$ of generators, closed under adjoints. To each $y$ associate the list
\[
 m(y)=\big(\tau_y(w(x_y))\big)_w
\]
of moments of all words, including the empty word. This list remembers the images of the generators. Even if the fibers are all isomorphic, the list can vary.

\begin{prop}\label{prop:marked}
The functions $m_w$ generate the center. Their joint distribution determines the tracial algebra together with its specified generators. The same applies if a subfamily of the generators is marked to specify an inclusion.
\end{prop}
\begin{proof}
The words span a dense subspace in $L^2(M)$. Their projections onto $L^2(Z(M))$ are precisely the functions $m_w$, giving the first assertion. Integrating them gives the scalar moments. Equality of these moments makes the map between corresponding word vectors an isometry with dense range. The resulting unitary intertwines multiplication by each generator, and therefore identifies the generated von Neumann algebras, the traces and the specified subalgebras.
\end{proof}

In the other direction the ordinary moments give the central moments by a limiting computation. For $b_1,\ldots,b_l$ generating $M$, put
\[
 D=\sum_i (L_{b_i}-R_{b_i})^*(L_{b_i}-R_{b_i})
\]
on $L^2(M)$, where $L,R$ are left and right multiplication. Include the adjoints among the generators. Then for $c>\|D\|$ we have
\[
 E_Z(w)=\lim_{k\to\infty}(1-D/c)^k w
\]
in $L^2$. Indeed the kernel consists of the central vectors, which are in $L^2(Z(M))$, by cutting off the absolute value of the corresponding affiliated operator. Apply the spectral theorem. In particular every inner product of $2$ central moments can be computed by this formula from ordinary integrations. For a spectral gap the convergence is geometric. The operator here measures commutation. It is different from the invariant Laplacians of \cite{p081}, which measure variation under translations.

At the level of generality of this section it is quite possible for all the fibers to be ${\rm II}_1$ factors, while the central parameters still have a geometric meaning. The mixed rectangular orbit will give such an example. We first examine when the limiting operation above can be replaced by an algebraic one.

\section{The center and finite conjugacy}\label{sec:fc}

On the dual of a discrete group the center-valued trace is particularly easy to describe. Take a group element, average over its conjugacy class if this class is finite, and put zero otherwise. Indeed the Fourier coefficients of a central vector are constant on each class and are square summable. We see in particular that the center-valued trace takes polynomials to polynomials. Is there such a result for a general compact quantum group?

There are 2 difficulties here. First, the conjugates have to be replaced by the translates for the Hopf adjoint action. Second, even if a vector commutes with everything, there is no reason for its individual Fourier components to do so. Already for a group we might be breaking up a class sum. The device that will allow us to handle both difficulties is to apply the coproduct to the vector, and look at the singular values of the resulting tensor.

Let $P=Pol(G)$, with Haar trace $h$, counit $\varepsilon$ and antipode $S$. We will work at very little extra cost with inclusions
\[
 Q\subset B\subset P,\qquad \Delta(B)\subset P\otimes B,
\]
where $B$ is a unital $*$-subalgebra and $Q$ is a Hopf $*$-subalgebra. Thus $B$ can be the polynomial algebra of a pointed homogeneous space, and $Q$ can be the algebra of functions on a quotient quantum group. Set $M=P''$, $A=B''$ in the Haar representation. We use $H=L^2(A)$ and $K=L^2(M)$, with scalar product $\langle x,y\rangle=h(y^*x)$.

\begin{defn}
For $a\in Q$ and $x\in H$ write
\[
 \lambda(a)x=\sum a_1 x S(a_2),\qquad \Delta(a)=\sum a_1\otimes a_2.
\]
We denote by $B_{fin}$ the space of $x\in B$ for which $\lambda(Q)x$ is finite dimensional. For $Q=B=P$ we write $P_{fin}$.
\end{defn}

This is the locally finite part of the adjoint action, studied in particular in \cite{jolet,kolb}. It is a unital $*$-algebra, by the product rule $\lambda(a)(xy)=\sum(\lambda(a_1)x)(\lambda(a_2)y)$ and the identity $(\lambda(a)x)^*=\lambda(S(a)^*)x^*$. On the Hilbert space, $\lambda$ is a $*$-representation. Indeed $S$ reverses products, $S(a^*)=S(a)^*$ and the adjoints of left and right multiplication are given by multiplication on the same side by the adjoint. The last 2 assertions use our tracial assumption.

We will use the following elementary Hilbert space observation. If $D,H$ are Hilbert spaces, we identify $D\otimes H$ with the Hilbert--Schmidt operators from $\overline D$ to $H$ by sending $v\otimes w$ to the operator $\overline u\to\langle v,u\rangle w$.

\begin{lem}\label{fccompact}
Let $\rho$ be a $*$-antirepresentation of $Q$ on $D$. Suppose that $\zeta\in D\otimes H$ satisfies
\[
 (1\otimes\lambda(a))\zeta=(\rho(a)\otimes 1)\zeta\qquad(a\in Q).
\]
If $T$ corresponds to $\zeta$, then $TT^*$ commutes with $\lambda(Q)$. In particular $\overline{T(\overline D)}$ is an orthogonal sum of finite-dimensional $\lambda(Q)$-invariant spaces.
\end{lem}
\begin{proof}
Put $\rho(a)^t\overline u=\overline{\rho(a)^*u}$. Our equation reads $\lambda(a)T=T\rho(a)^t$. Taking adjoints in the equation for $a^*$ gives $T^*\lambda(a)=\rho(a)^tT^*$. Thus $TT^*$ commutes with $\lambda(a)$. Its strictly positive eigenvalues have finite multiplicity by compactness, and their eigenspaces span the closure of the range of $T$.
\end{proof}

For a vector $z$ commuting with $Q$, take $\zeta=\Delta(z)$. Here $\Delta:H\to K\otimes H$ is the isometry obtained from Haar invariance. Writing $L,R$ for left and right multiplication, we have
\[
 (1\otimes\lambda(a))\Delta(z)
 =\sum (L_{S(a_1)}R_{a_2}\otimes 1)\Delta(z).
\]
Indeed, in the expression on the next line we can move $\Delta(a_2)$ past $\Delta(z)$,
\[
 \sum (S(a_1)\otimes 1)\Delta(a_2)\Delta(z)(1\otimes S(a_3)).
\]
Simplifying on the left before this move gives the first expression, and simplifying on the right after the move gives the second. The order of the 2 outer antipodes is useful here. The resulting operator on the first leg is a $*$-antirepresentation.

We want the same argument for a finite-dimensional space of translates. Let $K_\alpha$ be the space of coefficients of the irreducible corepresentation $u^\alpha$ of $G$, and let $p_\alpha$ be the orthogonal projection onto it. We have
\[
 H=\bigoplus_\alpha H_\alpha,\qquad H_\alpha=B\cap K_\alpha,\qquad
 \Delta(H_\alpha)\subset K_\alpha\otimes H_\alpha.
\]
Indeed $p_\alpha$ on $P$ is the slice of $\Delta$ in the first leg by the functional equal to $\varepsilon$ on $K_\alpha$ and zero on the other blocks. It preserves $B$ by $\Delta(B)\subset P\otimes B$. This proves the assertions by Peter--Weyl orthogonality and finite dimensionality.

\begin{thm}\label{fcblocks}
If $V\subset H$ is finite dimensional and invariant under $\lambda(Q)$, then
\[
 p_\alpha V\subset B_{fin}
\]
for every $\alpha$. In particular the closed span of all finite-dimensional subrepresentations on $H$ is $\overline{B_{fin}}^{\,\|\cdot\|_2}$.
\end{thm}
\begin{proof}
Take an orthonormal basis $z_1,\ldots,z_m$ of $V$ and write $\lambda(a)z_i=\sum_j\pi(a)_{ji}z_j$. This defines a $*$-representation $\pi$. The antipode identity gives, as an equality of Hilbert space vectors,
\[
 a z_i=\sum(\lambda(a_1)z_i)a_2=\sum_j\sum\pi(a_1)_{ji}z_j a_2 .
\]
Apply $\Delta$ to this relation. This is legitimate for $L^2$ vectors by polynomial approximation, since the multipliers are bounded. The calculation with the 2 outer antipodes now gives
\[
\begin{aligned}
 (1\otimes\lambda(a))\Delta(z_i)
 &=\sum (S(a_1)\otimes1)\Delta(a_2)\Delta(z_i)(1\otimes S(a_3))\\
 &=\sum_j\sum\pi(a_2)_{ji}
       (S(a_1)\otimes1)\Delta(z_j)(a_3\otimes1).
\end{aligned}
\]
In fact the last simplification uses $\sum\Delta(a_3)(1\otimes S(a_4))$ in the expanded expression. No permutation of coproduct legs has been made.

Take $D=\mathbb C^m\otimes K$ and form the vector and the operators
\[
 \zeta=\sum_i e_i\otimes\Delta(z_i),\qquad
 \rho(a)=\sum\pi(a_2)^t\otimes L_{S(a_1)}R_{a_3}.
\]
The 3 factors in $\rho$ reverse multiplication and preserve adjoints. The left and right multipliers commute, so $\rho$ is a $*$-antirepresentation. The preceding calculation is exactly the identity in Lemma~\ref{fccompact}.

Now $T$ is block diagonal, from $\overline{\mathbb C^m\otimes K_\alpha}$ to $H_\alpha$. Consequently $TT^*$ preserves each $H_\alpha$. For a strictly positive eigenvalue its eigenspace can meet only finitely many blocks, since its orthogonal projections onto the blocks still belong to that eigenspace and its dimension is finite. Thus the whole eigenspace consists of polynomials. By the lemma they belong to $B_{fin}$.

On each single block the range of $T$ is the range of $TT^*$ there, by finite dimensionality. It is therefore contained in a finite sum of the above eigenspaces. Slicing $\zeta$ at $e_i$ and then by $\varepsilon$ on $K_\alpha$ gives precisely $p_\alpha z_i$, which belongs to this range. In particular we have only used the counit on one finite-dimensional space at a time. Summing the Fourier series in $L^2$ proves one inclusion in the last assertion. The other follows from the definition of $B_{fin}$.
\end{proof}

We pass from finite orbits to fixed vectors. A vector $z\in H$ commutes with $Q$ exactly when $\lambda(a)z=\varepsilon(a)z$ for all $a\in Q$. One direction follows by moving $z$ past $a_1$, and the other by writing $az=\sum(\lambda(a_1)z)a_2$.

\begin{thm}\label{fcexpect}
The trace-preserving expectation $E:A\to Q'\cap A$ satisfies
\[
 E(B)=Q'\cap B,\qquad Q'\cap A=(Q'\cap B)''.
\]
In particular the center-valued trace of $M$ takes $P$ onto $Z(P)$ and
\[
 Z(M)=Z(P)''\subset P_{fin}''
\]
for $Q=B=P$.
\end{thm}
\begin{proof}
For $b\in B_{fin}$ take the orthogonal projection of $b$ onto the fixed vectors in $\lambda(Q)b$. This lies in $Q'\cap B$ and equals $E(b)$. Indeed the finite-dimensional space is reducing, so the projection onto it of every vector in $Q'\cap A$ is fixed. The difference between $b$ and its fixed part is therefore orthogonal to $Q'\cap A$.

For arbitrary $b\in H_\alpha$ first project it onto the subspace
\[
 W_\alpha=\{p_\alpha z\mid z\in Q'\cap A\}\subset H_\alpha .
\]
This is a finite-dimensional subspace of $B_{fin}$ by Theorem~\ref{fcblocks} applied to the individual lines $\mathbb Cz$. The part discarded is orthogonal to every $z\in Q'\cap A$, so the projection has the same expectation as $b$. We thus obtain $E(b)\in Q'\cap B$ in this case too. Every polynomial is a finite sum of such $b$, and $E$ fixes $Q'\cap B$. This proves the first equality.

Since $B$ is dense in $H$ and $E$ is an $L^2$ contraction, $Q'\cap B$ is dense in $Q'\cap A$ for the norm $\|\cdot\|_2$. The expectation onto $(Q'\cap B)''$ consequently fixes $Q'\cap A$. This proves the second equality. Take $Q=B=P$ and use the fact that every central polynomial is fixed under the adjoint action.
\end{proof}

This answers Question 6.2 in \cite{p028}. For instance, for a group dual and $Q=\mathbb C[\Lambda]$ the expectation averages over the finite conjugacy orbits under the subgroup $\Lambda$ and kills the other group elements. The projection onto $W_\alpha$ in this example discards exactly the lines corresponding to infinite orbits. For a general quantum group it may discard just part of a matrix block.

There is an exact counterpart of extracting each member of a finite conjugacy class from its class sum. We have to allow all the slices on the first leg. This distinction matters for a homogeneous space, where only the second leg is required to belong to $B$.

\begin{thm}\label{fcslices}
We have the vector space identity
\[
 B_{fin}=span\{(f\otimes id)\Delta(z)\mid z\in Q'\cap B,\ f\in P^*\}
\]
where $P^*$ is the algebraic dual.
\end{thm}
\begin{proof}
Denote the space on the right by $C$. It contains $Q'\cap B$ by the counit. For a fixed $z$ in this commutant its slices span a finite-dimensional invariant space by the calculation on both legs preceding Theorem~\ref{fcblocks}. Thus $C$ is invariant under $\lambda(Q)$ and contained in $B_{fin}$. Coassociativity gives $\Delta(C)\subset P\otimes C$.

We record 2 more facts about left translation. First, $\Delta(B_{fin})\subset P\otimes B_{fin}$. Indeed for $b\in B_{fin}$ apply the calculation in Theorem~\ref{fcblocks} to $V=\lambda(Q)b$. All the slices of $\Delta(V)$ together span a finite-dimensional invariant space, by the formula for $(1\otimes\lambda(a))\Delta(z_i)$. Second, orthogonal projection $e$ onto the Hilbert space closure of $C$ preserves $B$ and satisfies $\Delta e=(id\otimes e)\Delta$ there. To see this, the slice operators on $B$ preserve $C$ and are closed under adjoints when the functionals have finite block support. On each block they act by arbitrary scalar matrices on the row index of $u^\alpha$, leaving the column index unchanged, so this follows from Schur orthogonality. Hence $e$ commutes with these slices, including $p_\alpha$. As $p_\alpha C$ is finite dimensional we get $e(B)\subset C$, and commuting with the slices gives the asserted identity.

It follows that $W=B_{fin}\cap C^\perp$ satisfies $\Delta(W)\subset P\otimes W$. It is also invariant under $\lambda(Q)$, since the representation preserves adjoints. For $w\in W$ the counit on the finite-dimensional space $\lambda(Q)w$ is an invariant functional, as $\varepsilon(\lambda(a)x)=\varepsilon(a)\varepsilon(x)$. Its representing vector would be fixed, hence in $Q'\cap B\subset C$, so it is zero. Thus $\varepsilon$ vanishes on $W$. Applying $id\otimes\varepsilon$ to $\Delta(w)$ now gives $w=0$. Since $b-eb\in W$ for every $b\in B_{fin}$, the proof is complete.
\end{proof}

We next show that the absence of nonconstant fixed vectors already excludes all nonconstant finite-dimensional orbits. Here we can use the counit again, this time on a finite-dimensional space of translates.

\begin{thm}\label{fcmixing}
The following conditions are equivalent.
\begin{enumerate}
\item $Q'\cap A=\mathbb C1$.
\item $Q'\cap B=\mathbb C1$.
\item $B_{fin}=\mathbb C1$.
\item The adjoint action of $Q$ on $H\ominus\mathbb C1$ has no nonzero finite-dimensional subrepresentation.
\end{enumerate}
\end{thm}
\begin{proof}
The first 2 conditions are equivalent by Theorem~\ref{fcexpect}, and the last 2 by Theorem~\ref{fcblocks}. The third implies the second. Suppose now that $b\in B_{fin}$ is nonscalar. Subtract $\varepsilon(b)1$ and take the span of the translates. This gives a nonzero finite-dimensional space in $\ker\varepsilon$ because $\varepsilon(\lambda(a)x)=\varepsilon(a)\varepsilon(x)$. Take an orthonormal basis $x_1,\ldots,x_m$ and write $\pi$ for the matrix representation as above. Put $c=\sum_i x_i x_i^*$. We have
\[
\begin{aligned}
 \lambda(a)c
 &=\sum_i\sum(\lambda(a_1)x_i)(\lambda(S(a_2)^*)x_i)^*\\
 &=\sum_{jk}\sum\big(\pi(a_1)\pi(S(a_2))\big)_{jk}x_j x_k^*
 =\varepsilon(a)c .
\end{aligned}
\]
Thus $c\in Q'\cap B$. But $h(c)=m$ and $\varepsilon(c)=0$, so $c$ cannot be scalar. This proves the remaining implication.
\end{proof}

In particular the factor question for $L^\infty(G)$ is equivalent to the purely algebraic condition $P_{fin}=\mathbb C1$. For an intermediate homogeneous space the relative form is useful. If $Q$ is contained in $B$ and $B_{fin}=\mathbb C1$, then $A$ is a factor, since its center is contained in $Q'\cap A$. In using this test it matters that $Q$ is a Hopf algebra. The coproduct of $B$ itself need only take values in $P\otimes B$.

There is a second application to factoriality. Write $\Delta^{(0)}=id$ and $\Delta^{(n)}=(\Delta^{(n-1)}\otimes id)\Delta$. Krajczok and So{\l}tan \cite{ks} call the discrete dual $n$-i.c.c.\ when the inclusion given by $\Delta^{(n)}$ has trivial relative commutant. They prove that $n$-i.c.c.\ implies factoriality and implies $m$-i.c.c.\ for $1\le m<n$, by Proposition 6.1 and Remark 6.4 of \cite{ks}. They establish all these conditions for $\widehat{U_N^+}$, $N\ge2$, in Corollary 6.9 there. In the compact Kac case we prove the converse implication from factoriality.

\begin{thm}\label{fcicc}
The algebra $M$ is a factor if and only if we have
\[
 \Delta^{(n)}(M)'\cap M^{\bar\otimes(n+1)}=\mathbb C1
\]
for some $n\geq1$, or equivalently for every $n\geq1$.
\end{thm}
\begin{proof}
Any central element on the last leg belongs to the displayed commutant, proving necessity of factoriality. Conversely suppose $M$ is a factor. Put $\theta=\Delta^{(n-1)}$ and take $y$ in the commutant. Moving $(\theta\otimes id)\Delta(a_2)$ past $y$ between the multipliers $\theta(S(a_1))\otimes 1$ and $1\otimes S(a_3)$ gives
\[
 (1\otimes\lambda(a))y
 =\sum \big(L_{\theta(S(a_1))}R_{\theta(a_2)}\otimes 1\big)y
 \qquad(a\in P).
\]
We are now working in $K^{\otimes n}\otimes K$. The first leg on the right gives a $*$-antirepresentation as before. By Lemma~\ref{fccompact} and Theorem~\ref{fcmixing} with $Q=B=P$, the corresponding Hilbert--Schmidt operator has range in $\mathbb C1$. Thus $y=y_0\otimes1$ with $y_0=(id\otimes h)y$ bounded.

It remains to remove the last tensor leg from the commutation relation. For $a\in P$ we have $\sum[y_0,\theta(a_1)]\otimes a_2=0$. Slicing the finite-dimensional last leg by the counit gives $[y_0,\theta(a)]=0$. Induction ends with the center of $M$.
\end{proof}

For example, consider an automorphism of the quantum group implemented on $M$ by a unitary $v\in M$, with $M$ a factor. As in the argument of \cite{ks} for scaling automorphisms, $\Delta(v)$ and $v\otimes v$ implement the same map on $\Delta(M)$. By Theorem~\ref{fcicc} they differ by a scalar. Multiplying $v$ by a suitable phase we obtain $\Delta(v)=v\otimes v$. In fact $v$ belongs to $P$, since the tensor on the left has only equal Peter--Weyl blocks on its 2 legs, forcing $v$ to have just one block. Thus innerness on $M$ gives implementation by a group-like unitary. For the notion of innerness defined by fixing every irreducible character, see Patri \cite{patri}.

We finish with a calculation which illustrates the difference between the center and the finite part. In \cite{p028} the finite part was determined for a crossed product over a connected compact group. On a disconnected group an automorphism can fix a large part of the group without fixing all of it. One can give a single formula for both cases.

Let a countable discrete group $\Gamma$ act by continuous automorphisms on a compact metrizable group $Y$. Write $\alpha_g(f)(y)=f(g^{-1}y)$ and consider the polynomial crossed product of Wang \cite{wangcross},
\[
 P=Pol(Y)\rtimes\Gamma,\qquad
 u_g f u_g^*=\alpha_g(f),\qquad \Delta(u_g)=u_g\otimes u_g .
\]
The trace integrates the identity coefficient. For crossed and bicrossed product quantum groups see Fima, Mukherjee and Patri \cite{fmp}. Krajczok and So{\l}tan \cite{ks2} use bicrossed products to construct factors outside the tracial setting. When $Y$ is finite, $Pol(Y)\rtimes\Gamma$ is a finite-by-cocommutative Hopf algebra in the sense of Andruskiewitsch, Natale and Torrecillas \cite{ant}, with kernel Hopf algebra $Pol(Y)$ and quotient $\mathbb C[\Gamma]$.

Denote by $Y_g$ the subgroup of points fixed by $g$. Let $B$ be the sum of the coefficient spaces of those irreducible representations of $Y$ whose equivalence classes have finite orbit under $\Gamma$.

\begin{thm}\label{thm:cross}
Put $H=\{g\in\Gamma_{fc}\mid Y_g\text{ is open}\}$, where $\Gamma_{fc}$ consists of the elements with finite conjugacy class. Then $H$ is normal, $B$ is a $\Gamma$-invariant Hopf $*$-algebra and $P_{fin}=B\rtimes H$. For $g\in H$ the center-valued trace on $pu_g$ projects $1_{Y_g} E_{B''}(p)u_g$ onto the fixed vectors for conjugation by the $u_s$, $s\in\Gamma$, in its finite-dimensional orbit span. For $g\notin H$ the trace is zero.
\end{thm}
\begin{proof}
A subgroup containing the intersection of 2 open subgroups is open. Apply this to $Y_{gh}\supset Y_g\cap Y_h$ and use $Y_{sgs^{-1}}=sY_g$ to get the group assertion. A polynomial has finite-dimensional $\Gamma$-span precisely when it belongs to $B$. Indeed the union of the supports of a basis of a finite-dimensional polynomial space is finite, and the action permutes entire coefficient spaces. The converse follows by summing the finitely many spaces involved. This characterization gives the algebra and involution assertions, and the coefficient description gives the coproduct and antipode assertions.

For $f,p\in Pol(Y)$ the adjoint action is
\[
 f\cdot(pu_g)=(f\circ q_g)p u_g,\qquad q_g(y)=y(g^{-1}y)^{-1}.
\]
This follows by evaluating the coproduct at the indicated pair of points. Conjugation by $u_s$ takes $p u_g$ to $\alpha_s(p)u_{sgs^{-1}}$. If a polynomial has finite adjoint span, its nonzero degrees must therefore be in $\Gamma_{fc}$. Taking the coefficient at $g$ and acting by the centralizer of $g$ shows that this coefficient $p$ has finite orbit span under a finite-index subgroup. Hence $p\in B$.

Also $q_g$ must have finite image on the open set where $p\ne0$. Indeed representative functions interpolate arbitrary values on a finite set of distinct points, since they separate points. Infinitely many values of $q_g$ would therefore give arbitrarily large dimension at $g$. Now $q_g(x)=q_g(y)$ holds exactly for $y^{-1}x\in Y_g$. A finite union of these cosets has positive measure only if $Y_g$ has positive measure, or equivalently is open. This proves necessity.

Conversely if $g\in H$ the algebra of functions constant on the cosets of $Y_g$ is finite dimensional and consists of representative functions, by the finite permutation representation. As $g$ runs through a conjugacy class in $H$ we have only finitely many such spaces, permuted by $\Gamma$. For each degree take the product of its coset algebra with the finite-dimensional span of the translates of $p\in B$. The direct sum over the class is stable under both kinds of adjoint operations displayed above. This proves sufficiency.

Finally a central vector commutes with the functions precisely as required at each degree by the support restriction to $Y_g$, and must also be invariant under all the group conjugations. More explicitly the equation at $g$ is $(f-\alpha_g(f))p=0$ for every $f$, giving that support restriction by separation. The center is contained in the closure of $B\rtimes H$ by Theorem~\ref{fcexpect}. Project first onto this closure, then impose the support restriction, then the group invariance. The second projection preserves the first space since $1_{Y_g}\in B$ for $g\in H$. The conjugations preserve both conditions. This gives exactly the announced expectation.
\end{proof}

For connected $Y$, openness is equivalent to $Y_g=Y$. At the other extreme, take $Y$ finite. Then every automorphism passes the openness test, but the center-valued trace of $u_g$ still sees the proportion of points fixed by $g$. For instance let $\mathbb Z_2$ act by inversion on $\mathbb Z_3$. The implementing symmetry belongs to the finite part and its central projection in $L^2$ is the symmetry cut down to the identity point. The crossed product has $2$ scalar summands over that point and one $2$ by $2$ matrix summand over the other orbit, with trace weights $1/6,1/6,2/3$.

\section{Spectral gap for free homogeneous spaces}\label{sec:gap}

Consider the free orthogonal group, and form the projection onto the span of the first $r$ columns of its fundamental matrix. We have
\[
 p_{ij}=\sum_{a=1}^r u_{ia}u_{ja},\qquad
 p=p^*=p^2,\qquad \sum_i p_{ii}=r.
\]
At $r=1$ products of signs of entries of the column give the relative commutant calculation in \cite{p026}. The case of planes in dimension $4$ was left open there. Here we estimate commutators on the whole Hilbert space.

Recall the representation theory of $O_N^+$ as reviewed in \cite{rectu} and used in \cite{p081}. Put $H=\mathbb C^N$ and let $F_n$ project onto the common kernel $H_n\subset H^{\otimes n}$ of the neighboring contractions $C_i$, given by $e_a\otimes e_b\to\delta_{ab}$. The irreducibles $u_n$, starting with $1,u$, act on these spaces. Their dimensions satisfy
\[
 d_0=1,\quad d_1=N,\quad d_{n+1}=Nd_n-d_{n-1},\qquad
 \frac{d_{n-1}}{d_n}<q=\frac{N-\sqrt{N^2-4}}2.
\]
The bound follows by induction from $q=1/(N-q)$ for $N\ge3$, which we assume. We call $u_{n+2}$ the top component of $u_2\otimes u_n$ or $u_n\otimes u_2$. In either case its inclusion is the ordinary inclusion of tensor spaces.

\begin{defn}
For a unit vector $D\in H_2$ let $b_i$ be the entries of the column $u_2D$ in a real orthonormal basis $(e_i)$ of $H_2$. With $M=L^\infty(O_N^+)$ put
\[
 Lx=(b_i x)_i,\qquad Rx=(x b_i)_i
\]
on $L^2(M)$, with values in the direct sum of $d_2$ copies of this space.
\end{defn}

The quantity we want to bound from below is $\|Lx-Rx\|$ for $x$ perpendicular to the constants. Projecting a coefficient product onto its top component involves projecting both its running index and its fixed index. The former will give orthogonality and the latter will govern the loss of norm.

Both maps are isometries, since $u_2$ and its entrywise conjugate are unitary. Let $K_n$ be the coefficient space of $u_n$ in $L^2(M)$. On $K_n$ retain just the $K_{n+2}$ component in each of $L,R$, obtaining $L_+,R_+$. These prescriptions extend by orthogonal sums. In particular
\[
 \langle L_+x,Lx\rangle=\|L_+x\|^2,\qquad
 \langle R_+x,Rx\rangle=\|R_+x\|^2
\]
holds on each $K_n$. We need these identities on arbitrary sums of the $K_n$ as well. This point matters since different input lengths can contribute to the same output length.

\begin{lem}\label{lem:gaporth}
The preceding identities hold for all $x\in L^2(M)$. Identifying $K_n$ with $H_n\otimes H_n$ by normalized coefficients in real bases, the squared norm of $L_+x$ on $K_n$ is obtained by applying $\eta\to F_{n+2}(D\otimes\eta)$ to the fixed index of $x$ and leaving the running index alone. For $R_+$ use $\eta\to F_{n+2}(\eta\otimes D)$.
\end{lem}
\begin{proof}
Use the isometry $e_a\otimes e_b\to\sqrt{d_n}(u_n)_{ab}$, with the row index first. If $V:H_m\to H_2\otimes H_n$ is a real isometric intertwiner for a summand of the product, its contribution on the column index is $V^*(D\otimes\eta)$. On the row index the map is
\[
 \zeta\ \longrightarrow\
 \sqrt{\frac{d_n}{d_m}}\sum_i e_i\otimes V^*(e_i\otimes\zeta).
\]
Indeed this follows by expanding the product of the $2$ coefficients and using Schur orthogonality. The second map is an isometry. The partial trace of $VV^*$ over $H_2$ is an intertwiner on $H_n$, hence $d_m/d_n$ times the identity by its trace. For different input lengths and the same output length the mixed partial trace of $VV'^*$ vanishes, being an intertwiner between inequivalent representations. Here the partial trace on the outer tensor leg is the ordinary one, by the Kac assumption, or directly by inserting the invariant cup and its adjoint. This proves orthogonality even before taking the column indices into account. Tracing the last leg gives the right multiplication assertion. Taking $V$ to be the inclusion proves the formulas for the top components.
\end{proof}

We first estimate what we lose on the fixed index. We view $D$ also as a matrix with $Tr(D^*D)=1$ and $Tr(D)=0$, and write $\|D\|$ for its operator norm as a matrix.

\begin{lem}\label{lem:loss}
On unit vectors of $K_n$, $n\geq1$, put
\[
 \alpha_n=\frac{\|L_+x\|^2+\|R_+x\|^2}{2}.
\]
Then $\alpha_n\geq1-q(1+q^2)\|D\|^2$. If $N=3$, $n=2$ and $D=D^*$, the bound improves to $\alpha_2\geq1-q(1+q^2)/2$.
\end{lem}
\begin{proof}
The projection recursion, with $P=1\otimes F_{m-1}$, reads
\[
 F_m=P-\frac{d_{m-2}}{d_{m-1}}P C_1^*C_1P .
\]
Indeed $C_1PC_1^*$ on $H_{m-2}$ is scalar by irreducibility, with trace $d_{m-1}$ by contraction. Removing the range of $PC_1^*$ gives the formula.

Write $y=D\otimes\eta$ with $\eta\in H_n$, and $w=C_2y$. On passing to $1\otimes F_{n+1}$ we lose $a\|w\|^2$ in squared norm, with $a=d_{n-1}/d_n$. The resulting vector is
\[
 y'=y-a(1\otimes1\otimes F_n)C_2^* w .
\]
Since $C_1y=0$ and $C_1 C_2^*$ is the identity with the natural ordering of the legs, $C_1y'=-a F_n w$. Thus the next loss is at most $q a^2\|w\|^2$. The contraction giving $w$ applies $D$ to the first leg of $\eta$. This proves the first assertion by reflection and Lemma~\ref{lem:gaporth}.

For the last assertion regard a vector of $H_2$ as a traceless matrix $Y$. The 2 contractions give $DY$ and $YD$. Diagonalize $D$ by a unitary change of basis, conjugating $Y$ by the same unitary. Let $t_i$ be the eigenvalues of $D$. On an off-diagonal matrix unit the average squared norm is $(t_i^2+t_j^2)/2\leq1/2$. For a real traceless diagonal $Y$ with entries $y_i$, use
\[
 \sum_i t_i^2 y_i^2\leq
 \left(\sum_i t_i^4\sum_i y_i^4\right)^{1/2}
 =\frac12\sum_i y_i^2 .
\]
Indeed $\sum_i t_i^4=(\sum_i t_i^2)^2/2$ for a real triple of sum zero, and similarly for $y$. Splitting into real and imaginary parts gives the same estimate for complex diagonals. This proves the claimed improvement.
\end{proof}

We turn to the running index. The following estimate measures the overlap of inserting a pair of legs on the left and on the right. Keeping the projection in this calculation will allow us to handle $N=3$.

\begin{lem}\label{lem:overlap}
On a unit vector of $K_n$, $n\geq1$, we have
\[
 |\langle L_+x,R_+x\rangle|\leq\beta_n,\qquad
 \beta_n=\begin{cases}
  3/20 & N\geq4,\\
  6/25 & N=3,\ n\ne2,\\
  8/25 & N=3,\ n=2 .
 \end{cases}
\]
These estimates hold for arbitrary $D$ as above.
\end{lem}
\begin{proof}
Put $s=d_n/d_{n+2}$ and set $A_i\zeta=e_i\otimes\zeta$, $B_i\zeta=\zeta\otimes e_i$ for the basis of $H_2$. By the row formula in Lemma~\ref{lem:gaporth} the required bound follows from a bound on
\[
 s\left\|\sum_i A_i^* F_{n+2} B_i\right\|.
\]
Indeed the other tensor factor in the mixed inner product is a product of contractions. The adjoints here include compression back to $H_n$.

First replace $F_{n+2}$ by $1$. Completing the basis by the unit cup $\sum_j e_j\otimes e_j/\sqrt N$, we can sum in the standard basis of the whole tensor square. The resulting operator for $n\geq2$ moves the first $2$ legs to the end and compresses back to $H_n$. The cup term is zero by $C_1\zeta=0$. At $n=1$ the full sum is the identity and the cup term is $1/N$ times the identity. Thus the bound before multiplying by $s$ is $1$, or $1-1/N$ at $n=1$.

For the error put $E=1-F_{n+2}$. The partial trace calculation gives
\[
 \sum_i A_i^*E A_i=\sum_i B_i^* E B_i=\lambda 1,\qquad
 \lambda=d_2-1/s .
\]
Cauchy--Schwarz gives the bound $s(1+\lambda)=N^2s-1$ for the original expression. This is less than $3/20$ for $N\geq4$, since $s<q^2$ and $Nq=1+q^2$. For $N=3$ this gives less than $8/25$, and at $n=1$ the improved bound is $(2/3+1)/7<6/25$.

There is a saving for $n\geq3$. Let $Q=C_2^*C_2/N$, the orthogonal projection onto a cup on legs $2,3$. Then $Q\leq E$ and $QB_i=0$. Moreover
\[
 \sum_i A_i^*Q A_i=(1-1/N^2)1 .
\]
In fact with the whole basis of the tensor square the sum is $1$, and the unit cup contributes $1/N^2$. Thus we can replace $E$ by $E-Q$ in the mixed expression. Cauchy--Schwarz now gives the bound
\[
 s\left(1+\sqrt{\lambda(\lambda-1+1/N^2)}\right).
\]
For $N=3$ use $s<0.146$ and $\lambda<1.151$ to obtain a bound less than $6/25$. This finishes the proof.
\end{proof}

It helps to draw the unprojected sum in the proof for $n=3$. The inserted pair is summed against the pair at the opposite end. The last tensor leg then goes to the first place.
\[
\begin{tikzpicture}[x=1.13cm,y=.75cm,baseline=-.2ex,thick]
 \foreach \x/\a in {0/a,1/b,2/c}{
  \node at (\x,1.4) {$\a$};
  \fill (\x,1.02) circle(1.4pt);
 }
 \foreach \x/\a in {0/c,1/a,2/b}{
  \node at (\x,-1.4) {$\a$};
  \fill (\x,-1.02) circle(1.4pt);
 }
 \draw[SecondInk] (2,1) .. controls (2,.22) and (0,-.22) .. (0,-1);
 \foreach \x in {0,1}{
 \draw[FirstInk,preaction={draw=white,line width=3.6pt}]
 (\x,1) .. controls (\x,.21) and (\x+1,-.21) .. (\x+1,-1);}
 \node[anchor=west] at (3.15,.42) {$e_a\otimes e_b\otimes e_c$};
 \node[anchor=west] at (3.15,-.42) {$\longrightarrow\ e_c\otimes e_a\otimes e_b$};
\end{tikzpicture}
\]
On $H_3$ we must still compress the result. In particular this part of the estimate costs at most $1$, independently of the size of the pair space.

The last step converts these estimates into a spectral gap. One has to compare both top components with the same vector. Estimating the remainders separately by the triangle inequality would cost too much in small dimension.

\begin{thm}\label{thm:gap}
Let $N\geq3$ and take any unit vector $D\in H_2$. Then the column $b=u_2D$ satisfies
\[
 \left(\sum_i\|b_i x-x b_i\|_2^2\right)^{1/2}
 \ \geq\ \frac1{30}\|x-h(x)1\|_2
\]
for every $x\in L^2(O_N^+)$, where $h$ is the Haar trace.
\end{thm}
\begin{proof}
First suppose that $D$ is Hermitian. It suffices to take $x$ perpendicular to the constants, of norm $1$. Write $t_n$ for its squared mass on $K_n$. Use the estimates for the corresponding normalized components, omitting zero masses. Put $\alpha=\sum_n t_n\alpha_n$ and $\beta=\sum_n t_n\beta_n$. The top components for different input lengths are orthogonal. By Lemma~\ref{lem:gaporth},
\[
 2\alpha\leq\|L_+x+R_+x\|+\|Lx-Rx\|
 \leq\sqrt{2\alpha+2\beta}+\|Lx-Rx\|.
\]
Here we replaced $Rx$ by $Lx$ in the inner product with $R_+x$. Using the tangent bound $\sqrt t\leq 7/10+5t/14$ we obtain
\[
 \|Lx-Rx\|\geq
 \sum_n t_n\left(\frac97\alpha_n-\frac57\beta_n-\frac7{10}\right).
\]
For $N\geq4$ we have $q<0.268$ and $\|D\|\leq1$. For $N=3$ we have $q<0.382$ and $\|D\|^2\leq2/3$ by the zero sum of its eigenvalues. Lemma~\ref{lem:loss} gives $\alpha_n\geq0.707$ throughout, and $\alpha_2\geq0.78$ at $N=3$. Substitution gives more than $1/30$ in each case.

Finally write $Q(D)$ for the squared commutator norm at $x$, allowing arbitrary traceless $D$. Passing to $D^*$ replaces the entries in the standard tensor basis by their adjoints with the indices reversed. We have
\[
 Q(D)=2Tr(D^*D)\|x\|_2^2-2 Re\sum_i h(x^*b_i^*x b_i).
\]
Replacing all the $b_i$ by their adjoints conjugates the sum by traciality. Hence $Q(D^*)=Q(D)$. The parallelogram identity gives $Q(D)=Q(Re\,D)+Q(Im\,D)$ for the Hermitian parts. Apply the result just proved to both, using homogeneity.
\end{proof}

The proof works without change upon tensoring all Hilbert spaces and operators with the identity on an auxiliary Hilbert space. In this case the projection onto the constants means the projection onto the auxiliary space. This observation will let us put $2$ independent estimates together.

We discuss the unitary version before passing to arbitrary degrees. Recall from \cite{rectu,raum} that the fundamental matrix of $U_N^+$ can be realized as $v=zu$ in the tracial free product $M*W^*(z)$, where $M=L^\infty(O_N^+)$ and $z$ is a Haar unitary. By spectral gap for $B\subset M$ we mean that some finite family in $B$ satisfies an estimate as in Theorem~\ref{thm:gap}, with some strictly positive constant. We will apply this convention to other ambient algebras as well.

\begin{prop}\label{prop:unitdegree}
Let $N\geq3$. A column for a unit vector in the nontrivial irreducible summand of $v\otimes\bar v$ or $\bar v\otimes v$ satisfies the estimate of Theorem~\ref{thm:gap} in $L^\infty(U_N^+)$, with the same constant.
\end{prop}
\begin{proof}
For $\bar v\otimes v$ the entries before removing the trivial summand are $u_{ia}u_{jb}$. For the reverse order they are the conjugates of these by $z$. It suffices to prove the estimate for the orthogonal column in $M*W^*(z)$. The complement of $L^2(M)$ is a sum of copies of the coarse bimodule $L^2(M)\otimes L^2(M)$, with the actions at the $2$ ends. Indeed use as middle words the reduced words starting and ending in the other algebra, and allow arbitrary letters from $M$ on the outside, including scalars.

We give the estimate on this tensor product. For Hermitian $D$ keep the top components for the left multiplication on the first leg and the right multiplication on the second. The identities of Lemma~\ref{lem:gaporth} still hold. The average $\alpha$ is at least $0.707$ by Lemma~\ref{lem:loss}, since at length zero there is no loss. The only overlap comes from inputs of bidegrees $(n,m+2)$ for $L_+$ and $(n+2,m)$ for $R_+$. The running index map in the mixed inner product has norm at most
\[
 \sqrt{\frac{d_n d_m}{d_{n+2}d_{m+2}}}\le q^2 .
\]
Indeed after removing the displayed normalization, the map from $H_{n+2}\otimes H_m$ to $H_n\otimes H_{m+2}$ includes the first factor in $H_2\otimes H_n$, transfers the initial $H_2$ to the far right, and projects $H_m\otimes H_2$ onto $H_{m+2}$. The transfer is the sum over the common running index in the row formula. The fixed index maps are contractions. Cauchy--Schwarz on the bidegrees now gives $\beta\le q^2$ on the entire tensor product. The tangent estimate of Theorem~\ref{thm:gap} proves the assertion. For arbitrary $D$ use the same parallelogram argument, since left and right multiplication commute and the mixed term for the adjoint family is the conjugate of the original one.
\end{proof}

For a column of degree $k$ a direct repetition of the estimates with $k$ in place of $2$ would involve the norm of contraction against the first or the last leg of its fixed vector. This norm can be as large as $1$. There is, however, an alternative. An exceptionally large contraction produces a different column in the same algebra, of the very degree treated above.

We can now dispense with the degree assumption altogether. Indeed, if the degree $2$ column we need fails to occur, a column of higher degree has to be quite evenly distributed at its 2 ends. This improves the loss estimate just where we need it.

\begin{thm}\label{thm:allgap}
Let $G=O_N^+$ or $U_N^+$, with $N\geq3$. Every unital $*$-subalgebra $B\ne\mathbb C1$ of $Pol(G)$ satisfying $\Delta(B)\subset Pol(G)\otimes B$ has spectral gap in $L^\infty(G)$. More precisely, there is a column $b$ in a unit direction of an irreducible representation, with $b_i\in B$, such that
\[
 \left(\sum_i\|b_i x-x b_i\|_2^2\right)^{1/2}
 \geq \frac1{50}\|x-h(x)1\|_2\qquad (x\in L^2(G)).
\]
In particular $B''$ is an irreducible full ${\rm II}_1$ subfactor.
\end{thm}
\begin{proof}
Use words on one self-conjugate letter in the orthogonal case and on 2 conjugate letters in the unitary case. We recall the tensor space description from \cite{rectu}. For a word $v$, the irreducible $u_v$ acts on $H_v$, the intersection of the kernels of the contractions between neighboring conjugate letters. We set the other contractions equal to zero. Write $F_v$ for the projection and $d_v$ for the dimension. In fact $F_v$ is the tensor product of the preceding projections on the maximal alternating runs, since there is no condition across the cuts. Here in the orthogonal case the whole word is one run. In particular for a single letter $a$ and arbitrary words $v,w$ we have
\[
 \frac{d_v}{d_{av}}\leq q,\qquad
 \frac{d_v}{d_{va}}\leq q,\qquad
 d_{vw}\geq(1-q^2)d_vd_w .
\]
For the last inequality, either the dimensions multiply or the 2 runs meeting at the cut, of lengths $l,m$, merge. In the latter case use $d_{l+m}=d_ld_m-d_{l-1}d_{m-1}$ for the dimensions of single runs.

By slicing the first leg of the coproduct, $B$ contains all the entries $b_i$ of a column $u_vD$ for a nonempty word $v$, with $D$ a unit vector in $H_v$. Indeed the slices give arbitrary matrix operations on the row index of any one block. Write $k=|v|$. Form the 2 density matrices on $H$ obtained from the rank-one projection onto $D$ by tracing out all but the first, respectively all but the last, tensor leg.

If either density differs from $1/N$ times the identity, $B$ contains a nonzero column of the representation of length $2$ on a conjugate pair. To see this, write $J$ for reversal of the tensor legs followed by complex conjugation. The adjoints of the $b_i$ are the entries of the column with fixed vector $JD$ for the reversed conjugate word, up to a change of basis. In the tensor product column with fixed vector $D\otimes JD$, contract the middle $2k-2$ legs in nested pairs, then project the remaining 2 legs onto the orthogonal complement of the cup. These are intertwiners, so the resulting column has entries in $B$. Before the last projection the fixed vector is the first density matrix, since its $ij$ entry is $\sum_t D_{it}\overline{D_{jt}}$ with $t$ a tensor index of length $k-1$. The last projection subtracts $1/N$ times the identity. Reversing the product treats the other density, up to conjugation. This proves the assertion, so Theorem~\ref{thm:gap} and Proposition~\ref{prop:unitdegree} settle this case.

We may thus assume that both densities are $1/N$ times the identity. Use $L,R$ as above for our column, keeping the top words $vw,wv$ on the coefficient space of $u_w$ to define $L_+,R_+$. Lemma~\ref{lem:gaporth} applies verbatim with the running index now in $H_v$. Indeed the mixed partial traces are intertwiners between the 2 input words, and the top inclusions are still ordinary inclusions. In particular the top component of the left multiplication has squared norm given by the fixed index map
\[
 \eta\longrightarrow F_{vw}(D\otimes\eta),\qquad \eta\in H_w .
\]

The empty input word gives no loss. Otherwise let $\eta$ be a unit vector, $y=D\otimes\eta$, and let $P_j$ impose the projection on the suffix consisting of the last $j$ letters of $v$ followed by $w$, leaving the earlier legs alone. Thus $P_0y=y$ and $P_ky=F_{vw}y$. At step $j$ write $i=k-j+1$ and $z_j=C_iP_{j-1}y$. By the projection recursion on the first run of this suffix we have
\[
 P_j y=P_{j-1}y-a_jP_{j-1}C_i^* z_j,\qquad
 \|P_{j-1}y\|^2-\|P_j y\|^2=a_j\|z_j\|^2,
\]
where $0\leq a_j\leq q$. At a cut we take $a_j=0$. Otherwise $a_j=d_{l-1}/d_l$ if the run to which we prepend a letter had length $l$. We have $\|z_1\|^2\leq1/N$ by the last density of $D$, since the contraction of the last leg against a vector has squared norm $1/N$ times the squared norm of that vector. For $j<k$ we have $C_{i-1}P_{j-1}y=0$, since the contraction acts inside the untouched part of $D$. Moving $C_{i-1}$ past $P_{j-1}$ on disjoint legs and using $\|C_{i-1}C_i^*\|\leq1$ gives $\|z_{j+1}\|\leq q\|z_j\|$. Summing the losses, and arguing from the other end for right multiplication, gives for every unit vector $x$
\[
 \alpha=\frac{\|L_+x\|^2+\|R_+x\|^2}{2}
 \geq1-\frac{q}{N(1-q^2)}>0.850 .
\]

We give the overlap estimate in detail because the 2 input words may differ. Only pairs with $vw=w'v$ contribute. Suppose that $|w|=|w'|=n\geq1$. For a real orthonormal basis $(e_i)$ of $H_v$ put $A_i\xi=e_i\otimes\xi$ on $H_w$ and $B_i\eta=\eta\otimes e_i$ on $H_{w'}$. The running index calculation bounds the mixed term on unit inputs by
\[
 s\left\|\sum_i A_i^*F_{vw} B_i\right\|,\qquad
 s=\frac{\sqrt{d_wd_{w'}}}{d_{vw}} .
\]
Replacing $F_{vw}$ by the identity costs at most
\[
 s\sqrt{\left(d_v-\frac{d_{vw}}{d_w}\right)
         \left(d_v-\frac{d_{vw}}{d_{w'}}\right)}
 \leq\frac{q^2}{1-q^2}
\]
by the 2 partial traces and Cauchy--Schwarz, using the dimension bounds at both cuts.

For $k\leq n$ the unprojected sum is a compression of rotation of $k$ legs, of norm at most $1$. Indeed $w'$ begins with $v$ and $w$ ends with $v$, so we may complete the basis of $H_v$ to a basis of the whole tensor power without changing the sum. Here $s\leq q^k$.

For $k>n$ write $v=w't=tw$ using the common middle word $t$ of length $k-n$. For unit vectors $\xi\in H_w$, $\eta\in H_{w'}$ the matrix element of the unprojected sum is
\[
 \sum_i\langle \eta\otimes e_i,e_i\otimes\xi\rangle
 =\sum_f\langle F_v(\eta\otimes f),f\otimes\xi\rangle ,
\]
where $f$ runs over an orthonormal basis of $H_t$. This follows by expanding the middle legs in a tensor basis and summing the projections onto the $e_i$. We can restrict the middle legs to $H_t$ since $H_v$ is contained in both $H_{w'}\otimes H_t$ and $H_t\otimes H_w$. Insert $F_v$ also in the second argument. Partial traces of $F_v$ and Cauchy--Schwarz bound the last sum by $d_v/\sqrt{d_wd_{w'}}$. After multiplication by $s$ this gives $d_v/d_{vw}\leq q^n$.

Each word $w$ has at most one partner $w'$ and conversely. Summing by Cauchy--Schwarz on the word indices gives, for $x$ a unit vector perpendicular to the constants,
\[
 |\langle L_+x,R_+x\rangle|
 \leq q+\frac{q^2}{1-q^2}<0.553 .
\]
The comparison in the proof of Theorem~\ref{thm:gap} yields
\[
 \|Lx-Rx\|\geq2\alpha-\sqrt{2\alpha+2\cdot0.553}>1/50 .
\]
This proves the required estimate. It forces the relative commutant to be scalar and every bounded central sequence in $B''$ to be asymptotically scalar in $L^2$. A finite matrix subfactor would have nontrivial relative commutant in the infinite-dimensional ambient algebra, by taking a matrix corner. This proves the last assertion.
\end{proof}

In either case we have obtained a column for a unit vector and a constant at least $1/50$. In particular the number of entries may vary, while $\sum_i b_i^*b_i=\sum_i b_i b_i^*=1$ throughout. This gives a common normalization for these estimates on quite different homogeneous spaces.

For a concrete consequence, consider the problem of averaging an arbitrary function on the group to a constant by using functions from the space alone. A finite averaging operator with a uniform rate can now be given.

\begin{cor}\label{cor:average}
Under the assumptions of Theorem~\ref{thm:allgap} there is a column $b$ with entries in $B$ such that the unital trace-preserving completely positive map
\[
 P(x)=\frac12 x+\frac14\sum_i(b_i^*x b_i+b_i x b_i^*)
\]
satisfies $\|P^k(x)-h(x)1\|_2\le(1-10^{-4})^k\|x-h(x)1\|_2$ for all $k\ge1$. Moreover $B''$ is nonamenable and strongly solid.
\end{cor}
\begin{proof}
Take the column just constructed. The 2 sums of squares give unitality and trace preservation. The average of the 2 conjugation sums is a self-adjoint contraction on $L^2$ by traciality and the Schwarz inequality. Thus $0\le P\le1$ as an operator on this Hilbert space, and
\[
 \langle (1-P)x,x\rangle=\frac14\sum_i\|[b_i,x]\|_2^2.
\]
Use the lower bound on the orthogonal complement of the constants and take powers.

By Connes' theorem \cite{connes76} an amenable ${\rm II}_1$ factor with separable predual is hyperfinite, so would have trace-zero central sequences of unitaries, by taking commutants of increasing matrix algebras. This contradicts fullness. Finally the strong solidity of both ambient factors is due to Isono \cite{isono}. Fima and Vergnioux \cite{fv} gave another proof in the orthogonal case, and Caspers \cite{caspers} treated the general deformations. Strong solidity means that the normalizing unitaries of any diffuse amenable subalgebra generate an amenable algebra. Passing to $B''$ only decreases the normalizer, and subalgebras of finite amenable von Neumann algebras are amenable by the trace-preserving expectation.
\end{proof}

\section{Products and free rectangular orbits}\label{sec:free}

We extend the estimate of Theorem~\ref{thm:allgap} to products. We say that a factor of the product occurs in $B$ if some polynomial in $B$ has a nonzero component with nontrivial representation at that position. The result below includes orbits of tensors of any order. The action on a tensor can couple all the groups, and there is no assumption that the functions on the separate orbits belong to $B$.

\begin{thm}\label{thm:products}
Let $G=\prod_{j=1}^m G_j$, where each $G_j$ is $O_{N_j}^+$ or $U_{N_j}^+$ with $N_j\geq3$. Let $B\subset Pol(G)$ be a unital $*$-subalgebra with $\Delta(B)\subset Pol(G)\otimes B$. If every factor occurs in $B$, then there are a finite family $b_i\in B$ and a constant $c>0$ such that
\[
 \left(\sum_i\|[b_i,x]\|_2^2\right)^{1/2}
 \ge c\|x-h(x)1\|_2
\]
for every $x\in L^2(G)$.
\end{thm}
\begin{proof}
A representation word is now a list of words. Its support is the set of its nonempty positions. Choose a nonempty support $I$ of smallest cardinality occurring in $B$ and put
\[
 P_I=Pol\left(\prod_{j\in I}G_j\right),\qquad B_I=B\cap P_I ,
\]
where the other tensor legs are scalar. We have $\Delta(B_I)\subset P_I\otimes B_I$ by slicing the coproduct. It contains a whole column with unit fixed vector $D\in\bigotimes_{j\in I}H_{v_j}$, where all the words $v_j$ are nonempty. This follows by the same matrix operations as before. In particular no nonconstant polynomial in $B_I$ can be supported on a proper subset of $I$.

Consider a nonempty proper subset $J\subset I$. Multiply the column by its conjugate as in the proof of Theorem~\ref{thm:allgap}, contracting all the pairs in the positions outside $J$ and retaining all the legs in $J$. The resulting column is the conjugation action on the reduced density of $D$ on $\bigotimes_{j\in J}H_{v_j}$. Indeed its fixed vector is the matrix with entries $\sum_t D_{at}\overline{D_{bt}}$, where $t$ runs over an orthonormal basis of the complementary space. Its coefficients belong to $B_I$ and are supported on $J$, hence are constant. The density is therefore an intertwiner of the irreducible tensor product representation on $J$, so it is scalar.

Write $d_j=\dim H_{v_j}>1$. Taking $J=I\setminus\{i\}$ shows, when $|I|\geq2$, that
\[
 \prod_{j\ne i,\ j\in I}d_j\leq d_i ,
\]
since the reduced density has full rank and is the product of a matrix with $d_i$ columns by its adjoint. Multiplication over $i\in I$ gives $|I|\leq2$. For a single position we already have spectral gap on $I$ by Theorem~\ref{thm:allgap}.

Suppose then that $|I|=2$. In each position the 2 end densities on the fundamental space are scalar. Indeed one can contract everything except the chosen end and its conjugate. As above, the resulting column must be constant, so the end density is scalar by irreducibility. We use both top components at once, with the column for $D$. More explicitly, on the coefficient space indexed by $(w_1,w_2)$ retain the component indexed by $(v_1w_1,v_2w_2)$ on the left and $(w_1v_1,w_2v_2)$ on the right, numbering the 2 positions locally. The row maps are tensor products. The column map on the left inserts $D$ and then applies both projections, and likewise on the right. These descriptions follow by linearity in $D$, which need not be a simple tensor. The partial trace orthogonality of Lemma~\ref{lem:gaporth} holds on this product as well.

Let $r$ be the number of nonempty input words. For $r=1,2$ the average squared norm of the top components on a unit vector in this part is at least
\[
 \alpha_r=1-0.1491r .
\]
Indeed the 2 projections act on disjoint positions, so the loss for their product is at most the sum of the individual losses. Each nonempty position costs at most $q/(N(1-q^2))<0.1491$ for its value of $N\geq3$. The proof by successive contractions is unchanged with the other position included in the tensor spaces, because only the single end density enters the first contraction. An empty input word costs nothing.

We sharpen the running index estimate of Theorem~\ref{thm:allgap} slightly. At a nonempty position use $v,w,w',k,n,s$ as in its proof. When $\min(k,n)=1$, each of the 2 ratios
\[
 \frac{d_v d_w}{d_{vw}},\qquad \frac{d_v d_{w'}}{d_{vw}}
\]
is at most $Nq$, by adjoining a single letter and using $vw=w'v$. Thus the error estimate in replacing $F_{vw}$ by the identity is at most $Nq-1=q^2$, and the whole bound is $q+q^2<0.528$. When $\min(k,n)\geq2$, the unprojected part costs at most $q^{\min(k,n)}$, so the bound is at most $q^2+q^2/(1-q^2)<0.528$ as well. The empty position has bound $1$.

The running index overlaps multiply, and the remaining fixed index maps are contractions. The matching of input words is still one-to-one on its domain and preserves the number $r$. Thus if $t_r$ is the squared mass on the part with $r$ nonempty words for a unit vector perpendicular to the constants, the top overlap is bounded by $\sum_{r=1}^2t_r(0.528)^r$. The tangent estimate of Theorem~\ref{thm:gap} gives
\[
 \|Lx-Rx\|\geq
 \sum_{r=1}^2 t_r\left(\frac97\alpha_r-\frac57(0.528)^r-\frac7{10}\right)
 >\frac1{400}.
\]
Indeed the 2 coefficients exceed $0.0168$ and $0.0031$, respectively. This proves spectral gap for $B_I$ inside the product on $I$.

We finish by induction on $m$. If $I$ contains all the positions we are done. Otherwise let $C$ be the unital $*$-algebra generated in $P_{I^c}$ by the slices $(f\otimes id)b$, $b\in B$, with $f$ given by scalar product against a polynomial on $I$. This algebra is stable under left translation. In fact applying a left translation slice on the remaining positions before taking $f$ amounts to translating $b$ with the counit on $I$ and the given functional on the other positions, which preserves $B$. Each remaining position occurs in $C$, since these functionals separate the coefficients. 
By induction choose a finite family $c$ in $C$ with gap $\gamma>0$.
Write its elements as polynomials in slices, including adjoints,
and gather the finitely many elements of $B$ used in these
expressions, together with their adjoints, into a family $b$.
For any test family put $D_b(x)=(\sum_i\|[b_i,x]\|_2^2)^{1/2}$.
For some $L\ge1$ we have
\[
 D_c(\xi)\le L D_b(1\otimes\xi).
\]
Indeed each commutator with a slice is the slice of the corresponding
commutator, and the slice is bounded on $L^2$. For products use
$[uv,\xi]=u[v,\xi]+[u,\xi]v$, bounding the multiplications in
operator norm.

On $I$ we have a family $a$ in $B_I$ with gap $\delta=1/400$,
by the preceding calculation and Theorem~\ref{thm:allgap}.
Decompose a vector $x$ perpendicular to the constants as
$x=1\otimes\xi+y$ by orthogonal projection onto the remaining
positions. Thus $\xi$ is perpendicular to the constants there.
Applying the gap on $I$ with multiplicity, then the gap on the
remaining positions, gives
\[
 \|y\|_2\le\delta^{-1} D_a(x),\qquad
 \|\xi\|_2\le\gamma^{-1} L\big(D_b(x)+K\|y\|_2\big),
 \qquad K=2\left(\sum_i\|b_i\|^2\right)^{1/2}.
\]
It follows by orthogonality that the combined family $(a,b)$
works with constant
\[
 \left(\delta^{-2}+\gamma^{-2}L^2(1+K/\delta)^2\right)^{-1/2}.
\]
This completes the induction. The constant here depends on the
expressions chosen for the tests in the remaining positions.
\end{proof}

We use the term spectral gap for inclusions $B\subset M$ in this strong sense throughout, with a finite family in $B$ and the trace of $M$ in place of $h$. In particular $B'\cap M=\mathbb C1$, and every intermediate von Neumann algebra is a full factor. Indeed any bounded central sequence there is asymptotically scalar in $L^2$, which is the tracial criterion for fullness in the separable case \cite{connesfull}.

If some factors are absent, simply discard them. Thus for a nonconstant orbit the relative commutant inside the full product is exactly the tensor product of the missing factors. Indeed the estimate on the occurring positions applies with arbitrary multiplicity on the others.

We apply the estimates first to the Grassmannian and then to orbits of arbitrary matrices. Put $M_N^o=L^\infty(O_N^+)$ and $M_N^u=L^\infty(U_N^+)$.

\begin{thm}\label{thm:gr}
For $1\le r<N$ and $N\ge3$ let $p_{ij}=\sum_{a\le r}u_{ia}u_{ja}$ in $M_N^o$. Then
\[
 \sum_{ij}\|[p_{ij},x]\|_2^2\ge
 \frac{r(N-r)}{900N}\|x-h(x)1\|_2^2
\]
for all $x\in M_N^o$. In particular the free Grassmannians and all free flags with at least $2$ nonempty blocks give full ${\rm II}_1$ factors, irreducibly included in $M_N^o$.
\end{thm}
\begin{proof}
The vector of the $p_{ij}$ is $u^{\otimes2}\sum_{a\le r} e_a\otimes e_a$. Subtracting $(r/N)\delta_{ij}$ removes precisely the invariant component, leaving a vector of squared length $r(N-r)/N$ on the input side. Normalize it and use Theorem~\ref{thm:gap}. A flag contains the projection for any one of its blocks. The orbit has infinitely many independent polynomial functions, by restriction to the ordinary Grassmannian. Thus its finite factor is of type ${\rm II}_1$.
\end{proof}

This proves in particular the relative commutant assertion asked for in \cite{p026} about $Gr^+_{2,4}$. It also applies to the inclusion of the orbit algebra in the stabilizer quotient. At $N\geq3$ a more general statement follows immediately. Any homogeneous subalgebra of $M_N^o$ containing a copy of $u_2$ for left translation has spectral gap there. Indeed any such copy consists of the coefficients obtained by fixing a vector on the other leg, by Schur orthogonality. This accounts for a number of examples where there is no preferred projection.

There is another proof of irreducibility which explains how to deal with the support problem raised in \cite{p026}. We can dispense with the kernel of any individual off-diagonal entry. We need only the joint kernel of a row. The same argument gives a bound in the coarse bimodule, the Hilbert space tensor product with left multiplication on the first leg and right multiplication on the second.

\begin{prop}\label{prop:grassprefix}
Let $x$ consist of the first $r$ columns of $O_M^+$, with $1\le r<M$ and $M\ge3$. Put $p=xx^t$, $D=W^*(p_{ij})$ and $H=L^2(O_M^+)$. We have $D'\cap L^\infty(O_M^+)=\mathbb C1$. Moreover there are contractions $v_{ij}\in D$, for $i\ne j$, such that
\[
 \left(\sum_{i\ne j}\|v_{ij}\xi-\xi v_{ij}\|^2\right)^{1/2}
 \ge (\sqrt{M-1}-1)\|\xi\|
\]
for every $\xi\in H\otimes H$.
\end{prop}
\begin{proof}
Grade the rows of the fundamental matrix by the canonical involutions $g_i$ of $\Gamma=\mathbb Z_2^{*M}$. This is left translation by the diagonal quantum subgroup. Haar invariance makes distinct degrees orthogonal, giving $H=\bigoplus_{g\in\Gamma}H_g$. The coefficient $p_{ij}$ has degree $g_i g_j$. Since $p$ is a projection, the off-diagonal part of row $i$ satisfies
\[
 \sum_{j\ne i}p_{ij}p_{ji}=p_{ii}(1-p_{ii})=d_i .
\]
Both $p_{ii}$ and $1-p_{ii}$ dominate the square of a fundamental entry, by using a retained and an omitted column. Thus $d_i$ has zero kernel by the coordinate law \cite{bcz}. The row polar decomposition gives
\[
 v_{ij}=\lim_{\varepsilon\downarrow0}(d_i+\varepsilon)^{-1/2}p_{ij},
 \qquad \sum_{j\ne i}v_{ij}v_{ij}^*=1.
\]
These bounded strong limits have the same degrees as the corresponding entries, by polynomial approximation before passing to the limit. The left and right multiplications therefore shift degrees on the corresponding sides.

Write $z=\sum_g z_g$ in $H$ for an element commuting with $D$. Comparing the parts of degree $g g_i g_j$ gives
\[
 z_g v_{ij}=v_{ij}z_h,\qquad h=g_jg_i g g_i g_j.
\]
For $g\ne1$, take $i$ distinct from both end letters of the reduced word for $g$. There is no cancellation. As $(g,i,j)$ varies with these conventions, all the words $h$ are distinct. Their first $2$ letters give $j,i$ and stripping $2$ letters from either end recovers $g$.

Let $a,b$ be the sums of $\|z_g\|_2^2$ over nonempty words with equal and distinct end letters, respectively. For each allowed $i$, summing $\|z_g v_{ij}\|_2^2$ over $j\ne i$ gives $\|z_g\|_2^2$. The words $h$ all have equal end letters. Using the contraction bound on the other side gives
\[
 (M-1)a+(M-2)b\le a.
\]
Hence $z\in H_1$. As in \cite{p026}, every diagonal sign change now fixes the commutant pointwise. Classical left rotations preserve the commutant because they rotate $p$ by conjugation. Thus all hyperplane reflections fix it, hence so does $O_M$. By the topological generation theorem of Chirvasitu \cite{chgen}, the common fixed vectors for $O_M$ and the diagonal quantum subgroup are constant. Indeed this can be checked on each finite-dimensional summand of the regular representation.

For the estimate, grade only the first tensor leg. The degree $g$ component of $\xi v_{ij}-v_{ij}\xi$ is now
\[
 \xi_g v_{ij}-v_{ij}\xi_{g_jg_i g}.
\]
Exclude only the first letter of $g$ when choosing $i$, with no exclusion for the empty word. Once again all the resulting words $g_jg_i g$ are distinct. Summing over these triples, the first terms have sum of squared norms at least $(M-1)\|\xi\|^2$ and the second at most $\|\xi\|^2$. The reverse triangle inequality gives the result.
\end{proof}

For the unitary case we use the free complexification of \cite{rectu,raum}. In a tracial free product $M_N^o*W^*(z)$, with $z$ a Haar unitary, the entries $z u_{ia}$ have the joint Haar law of $U_N^+$. In particular the projection made with these columns is $z p z^*$, and reversing the stars in every entry gives $p$. The $2$ copies together are particularly useful. We give an argument which works down to dimension $2$.

\begin{lem}\label{lem:conjgap}
Let $D$ be a diffuse von Neumann subalgebra of a tracial algebra $A$. In the free product $A*W^*(z)$ with a free Haar unitary $z$, the algebra $D\vee zDz^*$ has spectral gap. One can use the first $9$ powers of a Haar unitary in $D$ and their conjugates by $z$.
\end{lem}
\begin{proof}
Put $A_j=z^j A z^{-j}$. These algebras are free, by expanding centered words, and the free product in the statement is
\[
 \left(\mathop{*}_{j\in\mathbb Z}A_j\right)\rtimes\mathbb Z
\]
with $z$ implementing the shift. Indeed the indicated algebras and $z$ generate, and the trace vanishes on each nonzero Fourier degree by the circle action rotating $z$.

In the complement of the constants write vectors as orthogonal sums of words $w z^k$, with $w$ a reduced word in the copies, possibly empty for $k\ne0$. Let $P_i$ project onto the words starting in $A_i$. Take a Haar unitary $a\in D$, set $a_i=z^i a z^{-i}$ and $U_i=Ad(a_i)$. For $l=1,\ldots,9$ the spaces
\[
 U_i^l(1-P_i)L^2_0,\qquad L^2_0=L^2(A*W^*(z))\ominus\mathbb C1
\]
are mutually orthogonal and contained in $P_i L^2_0$. Indeed the new word before $z^k$ is $a_i^l w a_{i+k}^{-l}$. Reduction on the right can remove at most the last letter of $w$, leaving the first letter $a_i^l$ unchanged even if all of $w$ disappears. When $w$ is empty we have $k\ne0$. The possible first letters $a_i^l$ are orthonormal.

If $\xi$ is a unit vector in $L^2_0$ moved by at most $\delta$ by all the indicated powers, projecting onto these $9$ spaces gives $\|(1-P_i)\xi\|\le1/3+\delta$. But $P_0,P_1$ are orthogonal, so one of the left sides for $i=0,1$ is at least $1/\sqrt2$. This gives a spectral gap.
\end{proof}

At $N\geq3$ even the single projection algebra $W^*(p_{ij})$ has spectral gap in $M_N^o*W^*(z)$. On $L^2(M_N^o)$ this follows from Theorem~\ref{thm:gr}. Its orthogonal complement is a sum of coarse bimodules, by grouping the reduced words from their first to their last letter from $W^*(z)$. Proposition~\ref{prop:grassprefix} applies there. Taking the union of the $2$ families of test elements gives the assertion.

Consider now a matrix $C$ of size $M\times N$, over $\mathbb R$ or $\mathbb C$, and its orbit under $O_M^+\times O_N^+$ or $U_M^+\times U_N^+$, respectively. Using ordinary rotations, we take $C$ diagonal rectangular, with strictly positive singular values $s_1,\ldots,s_r$ followed by zeroes. The algebra of the orbit is
\[
 B(C)=W^*(T_{ij}),\qquad T_{ij}=\sum_{a=1}^r s_a x_{ia}\otimes y_{ja}^*,
\]
where $x,y$ denote the corresponding fundamental matrices. We omit the scalar normalization of the vector defining the affine space. Write $M_d$ for the ambient group algebra $M_d^o$ or $M_d^u$ in the next theorem only.

\begin{thm}\label{thm:weighted}
Suppose $M,N\geq3$ over $\mathbb R$, or $M,N\geq2$ over $\mathbb C$, and $C\ne0$.
The algebra $B(C)$ has spectral gap in $M_M\bar\otimes M_N$. In particular it is an irreducible full ${\rm II}_1$ subfactor and every intermediate algebra is a full ${\rm II}_1$ factor.
\end{thm}
\begin{proof}
For the left side take the $2$ contractions
\[
 \sum_j T_{ij}T_{kj}^*=\sum_a s_a^2 x_{ia}x_{ka}^*\otimes1,\qquad
 \sum_j T_{ij}^*T_{kj}=\sum_a s_a^2 x_{ia}^*x_{ka}\otimes1.
\]
We used both column orthogonalities on the right. They are matrices in the left leg, conjugates of the squared singular value matrix by $x$ and $\bar x$. By polynomial interpolation we obtain the $2$ corresponding projection matrices for each distinct eigenvalue. The same calculation, summing over $i$, works on the right.

If the spectra on both sides are nontrivial, we have on each side the test algebra of Theorem~\ref{thm:gr} or Lemma~\ref{lem:conjgap}. In the complex case the real projection algebra used in that lemma is diffuse by Section~\ref{sec:reduction}, including for $N=2$, since its restriction to ordinary rotations is infinite dimensional. Apply the estimates with Hilbert space multiplicity. For the expectations $E_1,E_2$ onto the separate legs,
\[
 \|x-\tau(x)1\|_2^2\le\|x-E_1x\|_2^2+\|x-E_2x\|_2^2
\]
by orthogonal decomposition. This proves the estimate in this case.

Suppose now that one of the spectra is scalar. Up to scaling we are at rank $\min(M,N)$ with all singular values equal to $1$. When $M,N\ge3$ we are done by Theorem~\ref{thm:products}. In fact each of the $2$ groups occurs in the coefficient space of $T$, and the product theorem proves the whole result in these sizes without the contraction argument.

It remains to deal with the unitary case when one size is $2$. Use the free complexification models with Haar phases $z,w$ and real fundamental matrices $a,b$. Thus
\[
 R_{ij}=\sum_{l\le r}a_{il}\otimes b_{jl},\qquad
 T_{ij}=(z\otimes1)R_{ij}(1\otimes w^*).
\]
The $R_{ij}$ have the law of a real frame, up to transposition. Indeed right multiplication by the independent smaller orthogonal matrix, transposed and completed by an identity block, preserves Haar integration by the subgroup identity, as in \cite{p078,p026}. Thus each entry has zero kernel \cite{bcz}, and we may form
\[
 v=sgn(R_{11})sgn(R_{22}).
\]
All nonzero powers of this unitary have partial trace zero on either leg. Indeed grading the rows independently on both sides, the bidegree of $v$ is $(g_1g_2,h_1h_2)$ in the product of the $2$ free products of involutions. Both degrees have infinite order. By bounded odd approximation $v$ belongs to the algebra generated by all products of $2$ entries of $R$. Consequently
\[
 v_0=(1\otimes w)v(1\otimes w^*),\qquad
 v_1=(z\otimes1)v(z^*\otimes1)
\]
belong to $B(C)$, by the separate products $T_{ij}^*T_{kl}$ and $T_{ij}T_{kl}^*$.

Here it is useful to give the details of the argument of Lemma~\ref{lem:conjgap} with coefficients. Use its notation on the first leg, taking $A=M_M^o$, and call the entire second free product $F$. For $i=0,1$ let $K_i$ consist of words on the first leg other than the constant, not starting in $A_i$, with arbitrary coefficients in $L^2(F)$. We take closed linear spans. This space is stable under right multiplication by $A_i\bar\otimes F$. Indeed on the Fourier degree $k$ this multiplication only changes the last letter or appends a letter of color $i+k$. If the last letter disappears and nothing remains, the degree $k$ is nonzero, since for $k=0$ a single letter of color $i$ was excluded. At a nonzero degree an empty word can only acquire a letter of color $i+k\ne i$.

For $1\le l\le9$ the spaces $v_i^l K_i v_i^{-l}=v_i^l K_i$ are orthogonal. To see this, $v_i^j$ for $j\ne0$ lies in $A_i\bar\otimes F$ and has zero partial trace over $A_i$. Hence its left multiplication inserts a first letter in $A_i$ on $K_i$, giving a space perpendicular to $K_i$. The assertion follows first for finite sums of centered tensors and then by bounded strong approximation. If a unit vector $\xi$ perpendicular to the constants is moved by at most $\delta$ under conjugation by these powers, its projection on $K_i$ has norm at most $1/3+\delta$. The $2$ spaces $K_0,K_1$ together cover the nonconstant words on the first leg, with commuting projections. Exchanging the legs exchanges the roles of the $2$ colors. Hence
\[
 1\le 4(1/3+\delta)^2 .
\]
This gives a gap in the entire product of the free products, and in particular in the stated ambient algebra. The factors are infinite dimensional, by the projection algebras in the first case and by the frame law or the product result in the other cases.
\end{proof}

There is also information about the position of the orbit which fullness alone does not give. We describe it using the column grading.

Write $A_1,A_2$ for the algebras of the first $r$ columns on the $2$ sides. For column $a$ assign degree $g_a$ to $x_{ia}$ and also to $y_{ja}^*$. The group of degrees on each side is
\[
 \Gamma=\begin{cases}
  \mathbb Z_2^{*r}&\text{over }\mathbb R,\\
  F_r&\text{over }\mathbb C .
 \end{cases}
\]
Here $F_r$ denotes the free group. These are right diagonal subgroup gradings, with the generators inverted on the second side in the complex case. Write $(A_i)_g$ for the space of degree $g$ and $D_i=(A_i)_1$. We use either left or right translation by quantum subgroups on polynomials, with the orthogonal decomposition in the Haar representation. This avoids any assumption that evaluation on a subgroup is normal.

\begin{thm}\label{thm:matched}
Under the dimension assumptions of Theorem~\ref{thm:weighted}, suppose the positive singular values are simple. Inside $A_1\bar\otimes A_2$ we have
\[
 L^2(B(C))=\bigoplus_{g\in\Gamma}
       L^2((A_1)_g)\otimes L^2((A_2)_g),
\]
where $L^2$ of a subspace means its closure. The intermediate von Neumann algebras from $B(C)$ to $A_1\bar\otimes A_2$ correspond, in order, to the normal subgroups of $\Gamma$. The index of the inclusion is $|\Gamma|$.
\end{thm}
\begin{proof}
The simple spectrum separates the columns. Indeed multiplying $T$ on the left by the spectral projection of $TT^*$ for $s_a^2$ and dividing by $s_a$ gives the matrix $(x_{ia}\otimes y_{ja}^*)_{ij}$. Thus the displayed containment from left to right holds, and all words in the $2$ sets of column variables having identical signed letter sequences are available, taking linear combinations if needed.

We explain why equality of reduced degrees suffices. Into either sequence of letters we can insert a generator and its inverse in either order. The corresponding column sum is $1$, by the $2$ column identities. Given words $v,w$ with the same reduction, write $v^{-1}$ for the reversed word with inverted letters. The word $vv^{-1}w$ can be obtained from $w$ by such insertions, and also from $v$, since $v^{-1}w$ reduces to the empty word. This aligns the $2$ sequences without changing either product after summation. The same argument works with involutive letters. Polynomial density and projection onto the homogeneous components give the asserted Hilbert space equality.

Every homogeneous space contains a unitary. Indeed at a single letter use the polar part of the first entry, which is unitary by the atomless orthogonal coordinate law \cite{bcz}, and by free complexification in the complex case. Bounded approximation in the polar decomposition preserves degree. Multiplication and adjunction give the assertion for arbitrary words. Consequently each homogeneous space is a free module of rank one over its neutral algebra, on either side.

Put $D=D_1\bar\otimes D_2$. In each neutral algebra we have both sets of products from one column, with the star on the left or on the right. By Theorem~\ref{thm:gr} and Lemma~\ref{lem:conjgap} this gives
\[
 D'\cap(A_1\bar\otimes A_2)=\mathbb C1 .
\]
Choose a unitary $v_s$ for each bidegree $s\in\Gamma\times\Gamma$. It normalizes $D$. For any intermediate algebra with expectation $E$ the element $E(v_s)v_s^*$ commutes with $D$, by bimodularity. Thus $E(v_s)$ is either $v_s$ or zero, by idempotence. The retained degrees form a subgroup containing the diagonal, and conversely every such subgroup gives an intermediate algebra by taking the closed span in $L^2$ and the bounded vectors therein.

Such a subgroup consists precisely of the pairs $(g,h)$ with $gh^{-1}\in K$ for a normal subgroup $K$ of $\Gamma$. Indeed take the elements $(k,1)$ in the subgroup and conjugate by the diagonal. Finally each coset of the diagonal gives one copy of the standard right module of $B(C)$ by multiplication with the corresponding unitary. There are $|\Gamma|$ cosets, proving the index assertion.
\end{proof}

For a repeated positive singular value the diagonal degree condition still holds, but its algebra is larger. A simultaneous classical permutation of the corresponding columns fixes every $T_{ij}$ and moves the separate column projections, as one sees already at the identity of the groups. These polynomial inequalities persist in the Haar representation. In particular for every $r\ge2$ the inclusion into the tensor product of the frames has infinite index, even with repetitions, by comparison with the simple case.

For a complex rank-one rectangle the lattice just obtained is the subgroup lattice of $\mathbb Z$, in agreement with the shift description in \cite{p026}. At rank $2$ in the complex case it is already the full normal subgroup lattice of $F_2$. This gives a rather different picture from the classical one, in which the choice of phase for each singular vector leads to an abelian group.

\section{The absolute values of a free row}\label{sec:rowmag}

We first discuss a question about a single real sphere. How much of its
algebra is left if we keep the absolute values of the coordinates, and
allow conjugation by words in their signs? There is a grading by a discrete
group which answers the algebraic question. The analytic difficulty
is that its component at the identity might have a center. We will
eliminate this possibility by counting matrices.

For $d\geq3$ we use the following notation, with $x$ the first row of
$O_d^+$ and $\gamma(x_i)=-x_i$,
\[
 T_d=W^*(x_1,\ldots,x_d),\qquad
 A_d=T_d^\gamma=W^*(x_ix_j\mid 1\leq i,j\leq d).
\]
Thus $A_d\subset T_d$ is the projective space inside the real sphere,
at the level of function algebras. Let $\Gamma_d$ be the free product
of $d$ copies of $\mathbb Z_2$, with generators $g_i$. We write
$\epsilon_d:\Gamma_d\to\mathbb F_2$ for word length modulo $2$, and
$\Gamma_d^+$ for its kernel. The latter is free on $g_1g_i$,
$2\leq i\leq d$. Indeed conjugation by $g_1$ takes each of these
generators to its inverse, and the corresponding semidirect product
of the abstract free group by $\mathbb Z_2$ has the presentation
of $\Gamma_d$.

\begin{defn}
Put $s_i=sgn(x_i)$ and write $s_g$ for the word in these signs
corresponding to $g\in\Gamma_d$. We call
\[
 D_d=W^*(s_g|x_i|s_g^*\mid g\in\Gamma_d,\ 1\leq i\leq d)
\]
the magnitude algebra of the row.
\end{defn}

We recall precisely the inputs from the row analysis in \cite{p026}.
Each $x_i$ has zero kernel. The diagonal quantum subgroup gives $x_i$
degree $g_i$, and bounded odd approximations give $s_i$ the same degree.
Each element of $D_d$ has degree $1$. As every nonidentity degree
has trace zero and $x_i=s_i|x_i|$, we have tracial crossed products
\[
 T_d=D_d\rtimes\Gamma_d,\qquad A_d=D_d\rtimes\Gamma_d^+ .
\]
The action here is implemented by the signs. The projective algebra
is a factor, and the magnitude commutant lemma of \cite{p026} gives
\[
 D_d'\cap T_d=Z(D_d),\qquad k=\dim Z(D_d)<\infty .
\]
The even signs permute the minimal central projections transitively,
since the sum over any orbit is central in $A_d$. In particular the
projections have equal trace. The argument with $3$ signs and a spare
axis in \cite{p026} gives $k=1$ for $d\geq4$. At $d=3$ there is no
spare axis.

Here is the estimate we need. For a finite self-adjoint family $b$,
we use the modified microstates free entropy dimension $\delta_0(b)$.
We recall Jung's covering formula \cite{rrjung}. Fix an operator norm
cutoff $R$ larger than all the norms in $b$. We consider self-adjoint
matrices of size $m$ within this cutoff, approximating the joint moments
of $b$ up to order $l$ within tolerance $\eta$. Call this set
$\Omega_m(l,\eta)$, with the Euclidean sum of normalized Hilbert-Schmidt
metrics on the coordinates. If $K_\varepsilon$ counts covering balls,
the formula reads
\[
 \delta_0(b)=\limsup_{\varepsilon\downarrow0}
 \frac{1}{|\log\varepsilon|}
 \inf_{l,\eta}\limsup_{m\to\infty}
 \frac{\log K_\varepsilon(\Omega_m(l,\eta))}{m^2}.
\]
In particular we can tighten the moment conditions separately at each
covering scale. This is important when some of the data used in
counting matrices are only measurable functions of $b$.

\begin{lem}\label{lem:permcover}
Let $b_1,\ldots,b_d$ be self-adjoint in a tracial von Neumann algebra.
Suppose $W^*(b)$ contains a partition of unity by $k$ projections
$p_j$ of trace $1/k$, and for each $i$ there is an involutive
permutation $\pi_i$ with $b_i p_j=p_{\pi_i(j)}b_i$. Then the bound
\[
 \delta_0(b)\leq 1+\frac{d-1}{k}
\]
holds for the microstates free entropy dimension.
\end{lem}
\begin{proof}
Fix $0<\varepsilon<1$. With sufficiently tight moment conditions
every family $B$ of approximating matrices admits orthogonal projections
$P_j$ of sum $1$ such that
\[
 \left|\frac{rank(P_j)}m-\frac1k\right|<\varepsilon,\qquad
 \|B_iP_j-P_{\pi_i(j)}B_i\|_2<\varepsilon .
\]
For details put $a=\sum_j j p_j$ and approximate $a$ in $L^2$ by a
self-adjoint polynomial in $b$. For $1\leq j\leq k$ let $f_j$ be
the continuous piecewise linear function taking the value $\delta_{jh}$
at each integer $h$ from $1$ to $k$, extended constantly on each
outside interval. Applying $f_j$ to the polynomial gives an arbitrarily
good approximation to $p_j$ in $L^2$. Indeed scalar Lipschitz bounds
pass to this norm by the joint functional calculus of left and right
multiplication.

The polynomial evaluated on $B$ has a fixed norm bound depending
on the polynomial and $R$. Uniform polynomial approximation on this
interval transfers all required trace and $L^2$ tests on the $f_j$'s
to sufficiently accurate microstates. Include the test that the
distance of the polynomial to $\{1,\ldots,k\}$ has small $L^2$ norm.
Rounding its spectrum to the nearest integer then changes each
$f_j$ by an arbitrarily small amount in $L^2$ and gives the required
exact projections. This argument places no extra variables in the
family whose entropy dimension is being estimated.

Write $r_j=rank(P_j)$. Replacing $B_i$ by
$\sum_j P_{\pi_i(j)}B_iP_j$ costs at most $\sqrt k\,\varepsilon$
in $L^2$, by orthogonality of the right supports. The replacement
is self-adjoint, has norm at most $R$ and, for fixed projections,
belongs to a real space of dimension
\[
 \sum_j r_j r_{\pi_i(j)}\leq\sum_j r_j^2 .
\]
Indeed a fixed block is Hermitian and a transposed pair consists
of an arbitrary complex matrix and its adjoint.

We give the count for the moving projections as well. Fix a diagonal
partition $Q_j$ of the indicated ranks. We can write $P_j=e^{iH}Q_j e^{-iH}$
with $H$ Hermitian, $\|H\|_2\leq\pi$ and $Q_j H Q_j=0$ for every $j$.
To see this, among all unitaries carrying $Q$ to $P$ minimize the sum
of the squares of the principal eigenangles. The sum is continuous
on the compact set in question. No eigenvalue at the minimum can be
$-1$. Indeed multiplying by scalar phases of angles $t,-t$ gives
an average decrease of $2\pi |t|-t^2$ per such eigenvalue for small
$t$, and an average increase of only $t^2$ for the others.
Write the minimizer as $e^{iH}$ using angles in $(-\pi,\pi)$.
Vary it on the right by $e^{itK}$ for block diagonal Hermitian $K$.
Differentiating the trace of the squared angle gives $2Tr(HK)=0$,
by cyclicity applied to the analytic logarithm near the spectrum.
This proves the assertion.

We can consequently take a net for $H$ in real dimension
$m^2-\sum_j r_j^2$. The exponential on these Hermitian parameters
is Lipschitz with constant $1$ in $L^2$ by its integral difference
formula. Conjugation of the blocks costs at most $2R$ times the
unitary error in each coordinate. Using Euclidean volume nets of
mesh $\varepsilon$ for $H$ and for the $d$ sets of blocks in the
fixed partition, we obtain a cover of radius $C\varepsilon$ of size
at most
\[
 (m+1)^k \max_{r}
 \left(\frac C\varepsilon\right)^{m^2+(d-1)\sum_j r_j^2},
\]
where $C$ depends only on $R,d,k$. Nets can be taken in the sets
themselves by maximal separation. The rank choices satisfy
$\sum_j(r_j/m)^2\leq1/k+k\varepsilon^2$. The covering formula gives
the result on letting $\varepsilon$ decrease to zero.
\end{proof}

We apply this to the actual coordinates of the sphere. The entropy
dimension theorem of \cite{p070}, Section 11, gives
$\delta_0(x_1,\ldots,x_d)=d-1$ for every $d\geq3$. This part of
the argument uses the regularized normalization of the semicircular
family. It requires no isomorphism between free group factors.

\begin{thm}\label{thm:rowmagfactor}
For every $d\geq3$ the magnitude algebra $D_d$ is an irreducible
subfactor of $T_d$. The actions of $\Gamma_d$ and $\Gamma_d^+$
on $D_d$ are outer, and the normalizer quotients in $T_d,A_d$
are respectively $\Gamma_d,\Gamma_d^+$.
\end{thm}
\begin{proof}
Let $\pi_i$ be the permutation of the $k$ minimal central projections
of $D_d$ induced by $s_i$. Since $|x_i|\in D_d$, the hypotheses
of Lemma~\ref{lem:permcover} hold. Therefore
\[
 d-1\leq1+\frac{d-1}{k},\qquad k\leq\frac{d-1}{d-2}.
\]
This leaves only $d=3$, $k=2$ besides $k=1$. The ordinary
permutations of the coordinates preserve the row law and $D_d$.
They carry any sign to any other sign. Thus the $\pi_i$ are
conjugate in the permutation group on $k$ letters. For $k=2$
they must coincide, so every even word acts trivially, contrary to
transitivity. The quoted commutant formula now gives irreducibility.
The algebra contains the diffuse $W^*(|x_1|)$, so it is a ${\rm II}_1$ factor.

An inner action at a nonidentity degree would give a nonscalar
element of the commutant by multiplying the corresponding sign word
on the left by the adjoint of the implementing unitary in $D_d$.
For the normalizer assertion, expand any normalizing unitary in
its crossed product Fourier series. Each nonzero coefficient
intertwines the corresponding automorphism with the one induced by
the normalizer. Both absolute squares are scalar by factoriality,
so a multiple of the coefficient is unitary. Having $2$ different degrees
would therefore give the same outer class. This leaves precisely
one degree, as claimed.
\end{proof}

The proof also gives information about the choice of axes. A rotation
through $\pi/4$ in a coordinate plane moves $D_d$ as a subalgebra
\cite{p026}. We can now answer the further question whether a unitary
of the ambient factor could put it back.

\begin{thm}\label{thm:rowaxes}
For $d\geq3$ let $\rho$ be the ordinary orthogonal action by changes
of coordinates. In either $A_d$ or $T_d$, the algebra $\rho_R(D_d)$
is unitarily conjugate to $D_d$ exactly when $R$ is a signed
permutation matrix.
\end{thm}
\begin{proof}
Write $B$ for the ambient algebra and $H$ for its grading group,
so $B=D_d\rtimes H$. An automorphism fixing $D_d$ pointwise sends
$s_g$ to a scalar multiple of $s_g$ for $g\in H$, by irreducibility.
These scalars give a character of $H$, and every character works.
The pointwise stabilizer injects into $Out(B)$, again by irreducibility.
Its subgroup of characters of square one consists exactly of the
diagonal sign changes. For the even group this follows by assigning
arbitrary signs to $g_1g_i$, $i\geq2$. In that case the common sign
change is invisible.

We check the kernel of $O_d\to Out(B)$. It is a normal subgroup.
If it contained a nonscalar $R$, choose a line moved by $R$ and
take the commutator with reflection in the hyperplane perpendicular
to that line. This puts a nonidentity plane rotation in the kernel.
Inside a $3$-space containing the plane, all rotations of that angle
about arbitrary axes are then in the kernel. Products of one of
them with the inverse of another give every angle in some interval
$[0,a]$ with $a>0$, by varying the second axis continuously from
the first to a distinct nearby axis. By conjugating and taking
powers we obtain a half-turn in a coordinate plane. This is a
nontrivial diagonal sign change on $B$, a contradiction. Thus the
kernel is scalar, and in $T_d$ even the negative scalar acts outerly.

If $\rho_R$ carries $D_d$ onto a unitary conjugate, composing with
an inner automorphism gives an automorphism preserving $D_d$.
It normalizes the pointwise stabilizer and its subgroup of characters
of square one. Passing to outer classes shows that $R$ conjugates
each diagonal sign change to a diagonal sign change up to a scalar,
hence to a diagonal sign change. The common eigenlines of this group
are the coordinate axes. Conversely, signed permutations preserve
the defining family of $D_d$ up to signs on the conjugating words.
\end{proof}

For instance we can rotate the last $2$ coordinates while keeping
$s_1$ fixed. The resulting automorphisms of $A_d$ commute with
conjugation by $s_1$. Even subject to this constraint the images
of $D_d$ for angles in $(0,\pi/4)$ are pairwise nonconjugate by
unitaries of the entire sphere.

\section{Tensor products of rows}\label{sec:rowcode}

From the entries $x_i\otimes y_j$ of a rank-one rectangle we recover both rows projectively. Changing both signs has no effect. For several rows this leads to a problem over $\mathbb F_2$. A single inclusion of factors will recover the linear data and the row lengths.

\begin{defn}
Take $t$ independent real free rows $x^{(a)}$ of lengths $d_a\geq3$
in distinct tensor factors. Choose a family $\mathcal S$ of nonempty
subsets of $\{1,\ldots,t\}$ covering all the indices. For $S\in\mathcal S$
retain the coordinates
\[
 z_{Si}=\prod_{a\in S}x^{(a)}_{i_a},
 \qquad 1\leq i_a\leq d_a .
\]
Let $C\subset\mathbb F_2^t$ be the binary linear code spanned by the
indicator vectors of these subsets.
\end{defn}

This is an affine homogeneous space as in \cite{p078}. For each $S$ take the external tensor product of the chosen representations, with the tensor of their first basis vectors. Take the direct sum over $S$ and normalize the resulting vector. We use the product trace, so independence here means tensor independence.

Put $T=\bar{\bigotimes}_a T_{d_a}$ and $A=\bar{\bigotimes}_a A_{d_a}$.
For $c\in\mathbb F_2^t$ let $w_c$ be the product of the signs of
the first coordinates on the legs for which $c_a=1$. The algebra
below will depend on $\mathcal S$ only through $C$.

\begin{prop}\label{prop:code}
The orbit algebra lies between the projective and affine products as follows.
\[
 A\subset M_C=W^*(z_{Si})=A\rtimes C=T^{C^\perp}\subset T .
\]
Here $c\in C$ acts by conjugation by $w_c$ and $C^\perp$ by sign changes. The indices are $|C|$ and $2^t/|C|$. Each intermediate von Neumann algebra between $A$ and $T$ is $M_L=A\rtimes L$ for a unique subspace $L\subset\mathbb F_2^t$.
\end{prop}
\begin{proof}
Fix $a\in S$. In a coordinate on $S$ write $i$ for the index on
leg $a$ and $k$ for the list of all remaining indices. We have
\[
 \sum_k z_{S(i,k)}z_{S(j,k)}
 =x^{(a)}_i x^{(a)}_j
 \prod_{b\in S-\{a\}}\left(\sum_l (x_l^{(b)})^2\right)
 =x^{(a)}_i x^{(a)}_j .
\]
Thus we recover $A$, since every leg occurs in at least one $S$.
Each tensor of coordinates has zero
kernel and sign equal to the tensor of the corresponding signs.
Taking the first indices gives $w_c$ for the spanning vectors and
therefore for all $c\in C$. Conversely multiplying a coordinate
by the corresponding $w_c$ puts it in $A$.

We have $A'\cap T=\mathbb C$ by Theorem~\ref{thm:rowmagfactor}
on each leg. The $w_c$ have distinct parities and form an
orthonormal module basis of $T$ over $A$ by the even and odd
decomposition on each sphere. Hence the actions on $A$ are outer
at nonzero degrees and the crossed product traces are the given
ones. Averaging over $C^\perp$ keeps exactly the parities in $C$.
The displayed indices follow using the basis in $C$ and a set
of representatives modulo $C$, respectively.

For an intermediate algebra the trace-preserving expectation is
$A$-bimodular. The image of each $w_c$ intertwines the same action
on $A$ as $w_c$ does, hence is a scalar multiple of $w_c$ since
$A'\cap T=\mathbb C$. Idempotence selects a subset of the degrees,
and multiplication makes it a subspace. This proves uniqueness too.
\end{proof}

For $2$ legs there are exactly $3$ intermediate factors strictly between the endpoints. Write $A_i,T_i$ temporarily for the projective and affine algebras on leg $i$, and $R$ for the rectangular factor. The inclusion diagram is
\[
\begin{tikzpicture}[x=3.4cm,y=1cm,baseline=-.25ex]
 \node (t) at (0,1.2) {$T_1\bar\otimes T_2$};
 \node (d) at (0,-1.2) {$A_1\bar\otimes A_2$};
 \node (a) at (-1,0) {$T_1\bar\otimes A_2$};
 \node (b) at (1,0) {$A_1\bar\otimes T_2$};
 \node[FirstInk] (r) at (0,0) {$R$};
 \foreach \i in {a,b} {\draw[SecondInk,thick] (t)--(\i)--(d);}
 \draw[FirstInk,thick] (t)--(r)--(d);
\end{tikzpicture}
\]
with index $2$ along every edge. The middle path is the one coming from the tensor product of the $2$ vectors.

For a connected graph on $t$
vertices take one rectangular array for each edge. Summing the edges
of a path gives its pair of endpoints, so $C$ consists of all
even-weight vectors. Thus even a spanning tree gives precisely the
algebra of the complete graph. In particular we cannot hope to
reconstruct the original family $\mathcal S$ from this algebra.

The next result specifies what is lost already on large spheres.
We separate the statement with explicit group ranks from the one
that requires an identification of free group factors. Write $F_n$
for the free group on $n$ generators and let $l_n:F_n\to\mathbb F_2$
take all these generators to $1$.

\begin{thm}\label{thm:codetransport}
If all $d_a\geq64$, the whole family $M_L$ inside $T$ has the
simultaneous group model
\[
 M_L\simeq L\left(\left\{(h_a)\in\prod_a F_{d_a-1}\ \middle|\
       (l_{d_a-1}(h_a))_a\in L\right\}\right).
\]
For a second list $e_a\geq64$, assume
$L(F_{d_a-2})\simeq L(F_{e_a-2})$ on each leg. Then the $2$
families are tracially isomorphic, preserving each projective leg
and all the specified first signs.
\end{thm}
\begin{proof}
By the real transport theorem of \cite{p070}, Section 8, the
antipodal action on $T_d$ is simultaneous negation of $d-1$
free semicirculars. In the abelian algebra of each semicircular
choose a generating Haar unitary on which negation acts by a
half-turn. This is possible by mapping the positive half of the
law to a semicircle and extending by symmetry. Thus the antipodal
action multiplies each group word by its parity sign. Taking the
fixed points of $L^\perp$ gives precisely the indicated subgroup
algebra for every $L$.

In the resulting free Haar basis $u_1,\ldots,u_{d-1}$ replace $u_i$
for $i\geq2$ by $u_1^*u_i$. This is a free group change of basis.
The action now changes the sign of $u_1$ and fixes the remaining
free component $L(F_{d-2})$ pointwise. Under the additional assumption
on the ranks we can thus intertwine the antipodal actions on each pair
of legs, preserving the fixed algebras.

We can also match the odd symmetries coming from the first coordinates.
In the target leg let $v$ be the transported symmetry and $s$ the
desired one. Both $(1+v)/2$ and $(1+s)/2$ have trace $1/2$.
Choose a partial isometry between these projections in the sphere
factor. Adding its antipodal image gives an even unitary, since the
2 initial projections and the 2 final projections are complementary.
Conjugating by this unitary sends $v$ to $s$. Tensoring the resulting
maps proves all the assertions.
\end{proof}

Thus already for the mixed rank-one rectangle of \cite{p028}, the
inclusion in a central fiber, with its intermediate sphere and first
sign, has an explicit group description for a free side of length
$d\geq64$. It is the basic construction of the inclusion of the
even subgroup algebra in $L(F_{d-1})$. The rank assumption in the
second assertion of Theorem~\ref{thm:codetransport} is precisely
where one may use the free group factor isomorphism input discussed
in \cite{p070}.

There is also a way of changing the dimensions without any such
identification. It allows us, for instance, to turn a rectangle
into a square. We will need the compression formula with the
involution included. We give details, since a compression of the
abstract factor would lose just the information needed here.

\begin{lem}\label{lem:rrcompress}
Let $R$ be the hyperfinite ${\rm II}_1$ factor and let $V_n$ be its free
product with $n$ standard free semicirculars $s_i$. Equip $V_n$
with the involution fixing $R$ pointwise and negating all $s_i$.
If $p\in R$ is a projection of trace $u>0$ with $m=n/u^2$ integral,
the normalized corner $pV_np$ with its involution is isomorphic
to $V_m$ with its involution, taking $pRp$ onto $R$.
\end{lem}
\begin{proof}
Put $P=pRp$ and let $E$ be the expectation onto $P$ in the corner.
We use the first degree space of the semicircular system, as in
the operator-valued construction of \cite{rrshly}. In the normalized
$L^2$ space of the corner this is
\[
 K=\overline{span}\{as_i b\mid a\in pR,\ b\in Rp\}
 \simeq \bigoplus_{i=1}^n pL^2(R)\otimes L^2(R)p .
\]
Indeed $as_i b$ corresponds to $u^{-1/2}a\otimes b$ in copy $i$
by freeness. The adjoint $J$ flips the 2 legs and takes adjoints.
As a module for $P\,\bar\otimes\,P^{opp}$ the dimension of $K$
is $n/u^2$. To check the factor $1/u$ for $pL^2(R)$, partition
$1$ into finitely many projections $q_j$ subequivalent to $p$ in
$R$. Each $pL^2(R)q_j$ is a copy of $L^2(P)e_j$ for a projection
$e_j\leq p$ equivalent to $q_j$. Its dimension is
$\tau(q_j)/u$. The right module has the same count, and the
dimensions multiply on the exterior Hilbert space tensor product.

By equivalence of projections of equal trace over the factor
$P\,\bar\otimes\,P^{opp}$ there is a bimodule unitary $U$ from
$m$ copies of $L^2(P)\otimes L^2(P)$ onto $K$. We may take it
to intertwine their adjoint flips $J_0,J$. Indeed $V=JUJ_0U^*$
is a bimodule unitary with $JVJ=V^*$. A Borel unitary square
root $W$ of $V$ satisfies $JWJ=W^*$, since the antiunitary $J$
preserves the spectral projections of $V$. Thus $WU$ intertwines
the flips. With this choice put $\xi_i=U(1\otimes1)_i$, denoting
the image of the unit tensor of copy $i$. These are self-adjoint
$L^2$ vectors, odd under the involution, and
\[
 E(\xi_i a\xi_j)=\delta_{ij}\tau_P(a)p,\qquad a\in P ,
\]
initially in $L^1$. This follows by testing against each $b\in P$
and using the 2 commuting actions on the unit tensors.

We verify that the $\xi_i$ are bounded and have the desired joint
law. Finite sums in the description of $K$ obey the Wick rule over
$P$, since in the Wick expansion over $R$ of a word in these sums
each contracted pair with its interior has both outer supports
in $p$. In particular for a self-adjoint such sum $y$ with
$E(y^2)\leq cp$ we have $\|y\|\leq2\sqrt c$. Indeed the positive
map $a\to E(yay)$ has norm at most $c$, so the moment of order $2l$
is bounded by $4^lc^l$ by counting noncrossing pairings.

Choose self-adjoint finite sums $y$ approaching $\xi_i$ in $L^2$.
Then $E(y^2)\to p$ in $L^1$. For $q=1_{[0,2]}(E(y^2))$ in $P$
we have $\tau_P((p-q)E(y^2))\to0$, so $qyq$ still converges
to $\xi_i$ in $L^2$. Its covariance at the unit is bounded by
$2p$. The preceding norm bound gives uniform boundedness. Products
and expectations now pass to the limit in $L^2$, including every
nested contraction in the Wick rule. This proves that the $\xi_i$
are standard free semicirculars free from $P$.

Their $P$-bimodule span is dense in $K$. Hence the von Neumann
algebra they generate with $P$ contains all $as_i b$ above, by
the $L^2$ projection onto that algebra. Inserting a finite sum
$1=\sum_j v_j p v_j^*$ with $v_j\in R$ between successive
semicirculars gives every compressed word. Finally $P$ is again
the hyperfinite ${\rm II}_1$ factor. This proves the claimed equivariant
isomorphism.
\end{proof}

\begin{thm}\label{thm:coderescale}
Let $d_a,e_a\geq64$ for $1\leq a\leq t$. If
\[
 \prod_a(d_a-2)=\prod_a(e_a-2),
\]
the 2 products of real free spheres have isomorphic tracial
algebras by a map intertwining all the individual antipodal actions.
In particular the map matches the entire families $M_L$.
\end{thm}
\begin{proof}
The sphere with its involution is $V_{d-2}$ with its involution.
Indeed in the second basis in Theorem~\ref{thm:codetransport}
we have one odd Haar unitary and a fixed free component
$L(F_{d-2})$. Write the latter as $R*L(F_{d-3})$ by Dykema's
formula \cite{rrdyk}. Multiplying each of the $d-3$ Haar
generators on the left by the odd one gives a free Haar basis
of $d-2$ odd generators, still free from $R$. We can use odd
semicircular generators instead.

For each $a$ choose an integer $m_a$ at least as large as
$d_a-2$ and $e_a-2$. In the 2 hyperfinite components choose
projections of traces
\[
 u_a=\sqrt{\frac{d_a-2}{m_a}},\qquad
 v_a=\sqrt{\frac{e_a-2}{m_a}} .
\]
Lemma~\ref{lem:rrcompress} identifies the 2 corners equivariantly.
The product projections have equal trace in the respective products.
The common fixed algebras for the individual antipodal actions are
the projective products, which are factors. We can therefore extend
the corner isomorphism to a unital equivariant isomorphism.

Explicitly, in the first fixed factor partition the identity into
ranges of partial isometries with initial projections below the
product projection. Transport the initial projections by the
corner isomorphism and choose partial isometries in the second
fixed factor with these initial projections and ranges partitioning
its identity. The matrices of corner entries $v_i^*xv_j$ in the
first family of partial isometries are carried entrywise to those
in the second. Matrix multiplication and the trace are preserved,
and all the partial isometries are fixed. This proves the extension.
\end{proof}

For example, the real free rank-one rectangles of sizes $(66,146)$
and $(98,98)$ give isomorphic factors, since $64\cdot144=96^2$.
Even their inclusions between the projective product and the product
of spheres match. The isomorphism in this argument can redistribute
amplifications between the factors. We now show that keeping certain
absolute values forbids this operation. From now on the row lengths
again need only be at least $3$.

\begin{defn}
The magnitude algebra $E$ of the orbit is generated by all
$v|z_{Si}|v^*$ where $v$ runs over words in the signs of the
retained coordinates, including the empty word.
\end{defn}

The marked algebra $E\subset M_C$ is a single inclusion. We do not
specify the basis of signs used to define it, the projective
subalgebras, the number of tensor factors or even their order.

\begin{thm}\label{thm:coderecovery}
An isomorphism between $2$ magnitude inclusions $E\subset M_C$ exists if and only
if a permutation of the legs matches the codes and the corresponding
row lengths. In fact the abstract group of unitary normalizers of
$E$ in $M_C$, modulo the unitaries of $E$, determines all these data.
\end{thm}
\begin{proof}
Put $\Gamma=\prod_a\Gamma_{d_a}$ and use the simultaneous parity
map $\epsilon:\Gamma\to\mathbb F_2^t$. We first claim that
\[
 E=\bar{\bigotimes}_a D_{d_a},\qquad
 M_C=E\rtimes G,\qquad G=\epsilon^{-1}(C).
\]
A coordinate sign is a product of the corresponding individual
signs. Multiplying $2$ such products with the same indices except at $a$ gives
the even generators $s_1s_i$ there. Consequently the group generated
by all the coordinate signs contains the kernel of $\epsilon$,
and its image is $C$. Its projection onto each factor is surjective
by the covering assumption.

The absolute values are products of individual absolute values.
Summing their squares over all but one index gives the individual
coordinate squares, so $E$ contains the absolute values on each
leg. Conjugation by the signs and the surjectivity just proved give
every generator of $D_{d_a}$. The reverse containment follows from
the product description. The crossed product formula follows by
keeping the degrees in $G$ in the tensor product of the row
decompositions. Theorem~\ref{thm:rowmagfactor} gives $E'\cap T=\mathbb C$.
The same Fourier coefficient argument as in that theorem identifies
the normalizer quotient with $G$.

We now reconstruct the coordinate projections of $G$ intrinsically.
In $\Gamma_d$ the centralizer of any nontrivial normal subgroup is
trivial. Here is a direct verification. Every nonidentity element
has virtually cyclic centralizer. On the Cayley tree in the involutive
generators it either exchanges the ends of an edge, fixing just its
midpoint, or translates along a unique axis. In the first case its
centralizer preserves the edge, and in the second it acts by translations
on the axis. Vertex stabilizers are trivial. A nontrivial normal
subgroup cannot be virtually cyclic. Indeed every nonidentity
conjugacy class is infinite by the centralizer description and
$d\geq3$. An infinite virtually cyclic normal subgroup would have
an infinite cyclic subgroup of finite index whose axis is preserved
by the entire group, since any 2 such conjugate cyclic subgroups
intersect in finite index. This contradicts the free action on
vertices of a group containing a free group of rank $2$. These
observations prove the assertion about the centralizer.

Let $K_a$ be the kernel of the projection of $G$ to $\Gamma_{d_a}$.
For any normal subgroup $H$ of $G$ its projection on a leg is
normal there, by surjectivity. It follows that
\[
 C_G(H)=\bigcap_{a:\,H\not\subset K_a}K_a .
\]
Each $K_a$ actually occurs, by taking $H$ to be the even free
subgroup supported on leg $a$ alone. The $K_a$ are pairwise
incomparable by these same subgroups. Hence they are precisely
the maximal proper centralizers of normal subgroups of $G$.
This also works for a single leg.

The abelianization of $G/K_a$ is $\mathbb F_2^{d_a}$, recovering
$d_a$. Its parity map is the unique homomorphism to $\mathbb F_2$
sending every nonidentity element of finite order to $1$. Indeed
such elements are conjugate to the original generators, by cyclic
reduction in the free product. Thus we can take all the parity maps
of these quotients at once, with only their order unspecified.
The image of $G$ is $C$ by definition. Conversely permuting the
tensor factors to match the lengths and codes carries the displayed
crossed product and its base to the corresponding pair.
\end{proof}

As an example the codes generated by $1111,1100$ and by $1111,1000$
both give index $4$ over the projective product, and both involve
all $4$ legs. The second contains a word of weight one and the first
does not. Even for identical row lengths the corresponding magnitude
inclusions are different.

We finish with the central reduction when some of the rows are
half-liberated. Split the set of indices into free indices $I$ and
half-liberated indices $J$, both nonempty. On $J$ allow lengths
$d_a\geq2$. Write
\[
 Y=\prod_{a\in J}\mathbb CP^{d_a-1},\qquad
 H=pr_J(C),\qquad C_0=\{c\in\mathbb F_2^I\mid(c,0)\in C\}.
\]
Give $Y$ product invariant measure and let $H$ act by conjugating
the indicated projective points. Put $B=A_I\rtimes C_0$ where
$A_I$ is the product of the free projective legs. Choose a linear
section $h\to(f(h),h)$ of $C\to H$. Conjugation by $w_{f(h)}$ on
the free legs gives an action $\beta_h$ on $B$.

\begin{thm}\label{thm:codehalf}
The mixed tensor orbit has center $L^\infty(Y/H)$ and constant
central fiber $M_{|H|}(B)$. In each generic fiber the free algebra
$B$ and the signs belonging to the chosen section generate the
middle term of the basic construction
\[
 B\subset B\rtimes_\beta H\subset M_{|H|}(B).
\]
The copy of $B$ is $b\to diag(\beta_h(b))_{h\in H}$. The middle
term is a factor exactly when projection of $C$ onto the free
indices is injective.
\end{thm}
\begin{proof}
The projective leg of a half-liberated row is the function algebra
of complex projective space, and the first sign implements conjugation
there \cite{p028}. As in Proposition~\ref{prop:code}, partial sums
recover all projective legs, and the signs recover the code. Crossing
first by $C_0$ and then by the section gives the tracial algebra
\[
 (L^\infty(Y)\,\bar\otimes\,B)\rtimes H
\]
with diagonal action. Every nonzero $h$ conjugates at least one
projective coordinate. Its fixed set is null since real projective
space has measure zero in the corresponding complex projective space.
Choose a measurable representative of each free orbit, discarding
the exceptional null set. On an orbit with representative $y$,
a coefficient $b(\cdot)$ acts by the diagonal entries
$\beta_h(b(hy))$, and the implementing unitaries act by translation
on $H$. This is the full matrix algebra over $B$ with the correct
normalized trace. Since $A_I$ is irreducible in the product of
the free sphere algebras, $B$ is a factor, proving the center formula.

For constant coefficients this representation is left multiplication
on the right $B$-module of the crossed product in the basis of
implementing unitaries. The projection onto the identity component
implements the trace-preserving expectation. Adjoining it gives
all matrix units by translation and all coefficients in the first
corner, as required for the basic construction.

Finally $\beta_h$ is inner precisely when $f(h)\in C_0$. Indeed
a unitary of $B$ implementing it would differ from $w_{f(h)}$
by a scalar, by irreducibility of $A_I$. In this case the
implementing sign in $B$ is fixed by all $\beta_l$, so for $h\ne0$
its product with the crossed product unitary of degree $h$ is a
nonscalar central element. If no such $h$ exists, the action is
outer and the middle algebra is a factor by the Fourier coefficient
argument. The excluded case means exactly that $(0,h)\in C$ for
some $h\ne0$.
\end{proof}

For one free and one half-liberated row with $C$ spanned by $(1,1)$
this gives back the rank-one construction of \cite{p028}. With $2$
free rows and one half-liberated row, take $C$ spanned by $101,011$.
Now $C_0$ is generated by $11$, so the lower algebra is the free
rectangle itself. The middle algebra is the product of the $2$
free spheres, since adjoining the sign on the first free leg gives
all parities. The mixed orbit therefore realizes the basic construction
of the upper inclusion of the free rectangle in the product of
spheres.

\section{Half-liberated rectangles}\label{sec:mixedhalf}

In a rectangular orbit we can liberate one of the groups and half-liberate the other. What then happens to the classical parameters? The first answer is that we should see a complex plane, coming from the half-liberated side. But even after fixing the plane, we have an entire unitary group of possible bases of the plane. We will see how to get rid of this group in the central reduction, and how to find it again inside a factor.

Let us recall the picture when both sides are half-liberated. We use the matrix model of \cite{bdu}, in which a fundamental entry of $O_N^*$ has the form
\[
 y_{ja}=\begin{pmatrix}0&Q_{ja}\\ \overline Q_{ja}&0\end{pmatrix}
\]
with $Q$ a Haar unitary matrix, the trace being integration of the normalized matrix trace. We also use $Q$ for the frame formed by its first $r$ columns. In a product of $2$ such models the classical frames are taken independently.

\begin{prop}\label{prop:halfrecap}
For $O_M^*\times O_N^*$, with $M,N\ge2$ and $1\le r\le\min(M,N)$, let $X$ be the space of complex $M\times N$ partial isometries of rank $r$ modulo scalar phase. The projective and affine algebras of the rectangular orbit form the inclusion
\[
 L^\infty(X)\ \subset\ L^\infty(X)\rtimes\mathbb Z_2,
\]
with the invariant probability and the action by complex conjugation. The central fibers are $\mathbb C^2\subset M_2(\mathbb C)$ almost everywhere.
\end{prop}
\begin{proof}
Here is the calculation of \cite{p028}. Write the $2$ frames as $V,Q$. The product model splits into $2$ blocks, on equal and unequal matrix indices in $\mathbb C^2\otimes\mathbb C^2$. The upper right coefficients of the orbit generators in the blocks are the entries of $VQ^t$ and $VQ^*$, respectively. These have the same joint law in their respective blocks. We can therefore keep just the first block, with $T=VQ^t$ uniform on the partial isometries.

Products of $2$ generators are diagonal with upper entries $T_{ij}\overline T_{kl}$. These determine $T$ up to phase, and the lower entries are their values at $\overline T$. Almost surely $T_{11}\ne0$ and $T$ is not real up to phase. Indeed $|T_{11}|^2$ and the imaginary part of $T_{11}\overline T_{21}$ are nonzero real analytic functions on the connected product of unitary groups. For the latter, rotate the first column of the initial partial isometry in the first $2$ row coordinates and change the phase of the second row.

The sign of the first generator is thus a symmetry interchanging the diagonal copies. Multiplication by this sign takes every generator into the diagonal algebra, and the odd summand has trace zero. This proves the crossed product formula. Pairing each projective point with its conjugate gives the indicated fibers.
\end{proof}

We pass to the mixed case. Let $M\ge3$ and let $x=(x_{ia})$ be the first $r$ columns of the fundamental matrix of $O_M^+$. In the free frame algebra $A=W^*(x_{ia})$ write $B$ and $A_-$ for the even and odd spaces under the sign change $x\to-x$. The even algebra $B$ is generated by the products $x_{ia}x_{kb}$, by averaging polynomials. Put
\[
 C=\begin{pmatrix}B&A_-\\ A_-&B\end{pmatrix}\subset M_2(A),
 \qquad e=e_{11},\qquad w_{ia}=e_{12}x_{ia}.
\]
The trace on $C$ is the restriction of the normalized matrix trace over $A$. The $w_{ia}$ generate $C$ as a von Neumann algebra. Indeed their products with their adjoints give all the even generators in each corner, including the corner units by column normalization. The odd words in each off-diagonal position follow by multiplication.

\begin{lem}\label{lem:mixunitary}
There is a trace-preserving action of $U_r$ on $C$ given by
\[
 \rho_S(e)=e,\qquad \rho_S(w_{ia})=\sum_b w_{ib} S_{ba}.
\]
It leaves the upper corner globally invariant and acts there through $PU_r$.
\end{lem}
\begin{proof}
The only words in the $w_{ia}$ and their adjoints which can have nonzero trace are alternating words of even length. Their traces are half the corresponding moments of the $x_{ia}$. In the orthogonal Weingarten formula \cite{bc} each pairing on the column indices is noncrossing. Hence every pair joins an odd position to an even one. Substituting the proposed formula gives in each pair a sum of the form
\[
 \sum_b S_{ba}\overline S_{bc}=\delta_{ac}
\]
or its conjugate. All moments are therefore preserved. The trace is faithful and the inverse substitution is given by $S^*$, so the substitutions extend by the trace representation to automorphisms. Their composition gives the action law. The corner units are fixed by column normalization, and a scalar unitary acts trivially on all $w_{ia}w_{kb}^*$.
\end{proof}

This lemma is the point where freeness on the first side is used. Pairings joining positions of the same parity would require a real orthogonal change of basis. In our problem the freedom to use a complex unitary is essential.

\begin{thm}\label{thm:mixedall}
For the orbit of $O_M^+\times O_N^*$, with $M\ge3$ and $1\le r\le\min(M,N)$, put
\[
 t_{ij}=\sum_{a=1}^r x_{ia}\otimes y_{ja},\qquad R=W^*(t_{ij}).
\]
If $r<N$, let $Y=Gr_r(\mathbb C^N)/\mathbb Z_2$, where $\mathbb Z_2$ acts by complex conjugation. Give $Y$ the image of the invariant probability measure. We have
\[
 R\simeq L^\infty(Y)\,\bar\otimes\, C,\qquad
 C\simeq M_2(B),\qquad Z(R)\simeq L^\infty(Y).
\]
The right Gram matrix generates the full diagonal scalar algebra over $Y$. The left Gram matrix has entries $(xx^t)_{ik}$ repeated on the diagonal. At $r=N$ we have instead $R\simeq A$, with the free frame law.
\end{thm}
\begin{proof}
In the model above we integrate over the uniform complex frame $Q$. At $Q$ we have
\[
 t_{ij}(Q)=\sum_a\big(Q_{ja}w_{ia}+\overline Q_{ja}w_{ia}^*\big).
\]
Put $q=QQ^*$. Column orthogonality in the $2$ frames gives
\[
 \sum_i t_{ij}t_{ik}=
 \begin{pmatrix}q_{jk}&0\\0&\overline q_{jk}\end{pmatrix},
 \qquad
 \sum_j t_{ij}t_{kj}=
 \begin{pmatrix}(xx^t)_{ik}&0\\0&(xx^t)_{ik}\end{pmatrix}.
\]
For $r<N$ the projections $q,\overline q$ differ almost surely. Indeed the imaginary part of $q_{12}$ is a nontrivial real analytic function of the full unitary, as seen by taking a plane containing $(1,i,0,\ldots,0)$ and $r-1$ further coordinate axes outside the first $2$.

Choose a measurable representative $q$ of each generic pair and a measurable orthonormal frame $Q_0$ for it. We can order the projections by their real and imaginary entries and apply Gram--Schmidt to the projected standard basis, omitting dependent vectors. Every original frame over this pair is $Q_0S$ or $\overline Q_0 S$ for some $S\in U_r$. Replacing $Q_0$ by $Q_0 S$ applies $\rho_{S^t}$ to all the generators, and replacing $Q_0$ by $\overline Q_0$ interchanges the matrix positions by conjugation with the flip. Both operations preserve the trace.

Thus integration of any joint moment can be performed on $Y$ alone, with the generators $t_{ij}(Q_0)$ in the constant algebra $C$. Equality of moments identifies the generated tracial algebras. In this realization the right Gram entries give all scalar diagonal functions, since the maps to $q$ and $\overline q$ together parametrize the Grassmannian on the $2$ sheets. In particular we have $e$, and we recover
\[
 w_{ia}=\sum_j\overline{(Q_0)_{ja}}\,e\,t_{ij}(Q_0)(1-e).
\]
This proves generation of the claimed tensor product.

By the free row results of \cite{p026}, $B$ is a factor, since it contains the first projective column irreducibly in the ambient algebra. Moreover $s=sgn(x_{11})$ is an odd symmetry by \cite{bcz}, so that $A_-=Bs=sB$. Conjugation by $diag(1,s)$ takes $C$ onto $M_2(B)$. This proves the assertion about the center.

Finally when $r=N$ we can take $Q_0=1$ throughout, by the same unitary invariance. The generators now have $x_{ij}$ in both off-diagonal positions and zeros on the diagonal. They have the free frame law, since odd moments of the frame vanish. In this case the right Gram matrix is constant and does not provide the corner projection.
\end{proof}

We next describe the inclusion obtained by choosing a basis for a plane. In a generic central fiber choose one of the $2$ projections $q,\overline q$ and let $e$ be the corresponding corner. Write $Q$ for an orthonormal basis of the chosen plane. Form the self-adjoint entries
\[
 a_{ia}(Q)=\sum_j \overline Q_{ja} e\, t_{ij}(1-e)
                +\sum_j Q_{ja}(1-e)t_{ij}e .
\]
Let $A_Q$ be their algebra and $B_Q$ the algebra of their pairwise products. The choice of the other projection with conjugate basis gives the same self-adjoint entries.

\begin{prop}\label{prop:mixjones}
For every such $Q$ the tower $B_Q\subset A_Q\subset C$ with projection $e$ is the first Jones basic construction of the even free frame inclusion $B\subset A$, of index $2$. With the corresponding identification $C\simeq M_2(B)$ the first inclusion into the last algebra is
\[
 b\ \longrightarrow\ diag(b,sbs)
\]
for $b\in B$, with $s$ the chosen odd symmetry.
\end{prop}
\begin{proof}
For $Q=Q_0$ we obtain $w_{ia}+w_{ia}^*$, hence the representation of $A$ sending an even element to the repeated diagonal and an odd element to the repeated off-diagonal. After conjugation by $diag(1,s)$ this is precisely left multiplication on the right $B$-module with basis $1,s$. Indeed $b$ acts by the indicated diagonal and $s$ by the flip. The orthogonal projection onto the first component is the expectation onto $B$. The representation and this projection generate $M_2(B)$ and the projection has normalized trace $1/2$, giving the basic construction \cite{jones}. Changing the basis of the plane applies an automorphism from Lemma~\ref{lem:mixunitary}, preserving $e$.
\end{proof}

At rank one this recovers the marked projective leg of \cite{p028}. At higher rank we have a family of towers. It is natural to ask how much of a tower is independent of the chosen basis. Denote by $\alpha$ the action of $PU_r$ on $B$ coming from the upper corner in Lemma~\ref{lem:mixunitary}.

\begin{thm}\label{thm:mixmeet}
In the realization of $C$ inside $M_2(A)$ we have
\[
 \bigcap_Q A_Q=\bigcap_Q B_Q
 =\{diag(b,b)\mid b\in B^{PU_r}\}.
\]
The fixed algebra contains the free Grassmannian $D=W^*((xx^t)_{ik})$. Equality holds at rank one and the inclusion is strict at every rank $r\ge2$.
\end{thm}
\begin{proof}
The intersection for just $Q_0$ and $iQ_0$ in the affine case consists of the repeated even diagonals. Indeed the 2 off-diagonal positions, equal in the first copy, are opposite in the second. For a general change of basis the new even diagonals have the form
\[
 diag(\alpha_S(b),\alpha_{\overline S}(b)),\qquad b\in B,
\]
as is seen on the products $w_{ia}w_{kb}^*$ and $w_{ia}^*w_{kb}$. A repeated diagonal belongs to all these copies precisely when its entry is fixed by all $\alpha_{\overline S S^{-1}}$. The matrices $\overline S S^{-1}$ generate $U_r$. They include all diagonal unitaries and all their real orthogonal conjugates, hence all real hyperplane reflections. Diagonal phases and real plane rotations suffice for unitary elimination. This proves both formulas.

Write $p=xx^t$. Summation over the column index makes every $p_{ik}$ invariant, giving equality at rank one. Suppose first that $2\le r<M$. The nested contractions
\[
 c_{ijkl}=\sum_{a=1}^r x_{ia}p_{jk}x_{la}
\]
are also invariant because the outer positions have opposite parities. We show that some of them are outside $D$. This requires distinguishing 2 ways of contracting $4$ indices even after taking von Neumann closures.

Write $u$ for the entire free orthogonal matrix. For multi-indices $I,J$ of length $4$ put $u_{IJ}=u_{i_1j_1}\cdots u_{i_4j_4}$. Take the real tensor
\[
 F=e_1\otimes(e_2\otimes e_2-e_M\otimes e_M)\otimes e_1,
 \qquad f=\sum_{IJ} F_I F_J u_{IJ}.
\]
Every adjacent contraction of $F$ is zero and $f=f^*$. We claim that $f$ is orthogonal to every product of entries of $p$. In the column pairing of the Weingarten formula, a pair internal to the first $4$ positions forces an adjacent contraction in $F$. Otherwise the remaining positions carry successive copies of $\sum_{a\le r}e_a\otimes e_a$. Contracting an adjacent pair there either removes one copy with factor $r$ or joins 2 copies into one. Repeating leaves exactly $2$ copies connected in reverse order to the $4$ positions of $F$, and their contraction with $F$ vanishes as well. This gives the claim, hence orthogonality to $D$ by density.

On the other hand put $c=\sum_I F_I c_{i_1i_2i_3i_4}$. In the calculation of $\tau(fc)$ both the row and column pairings must connect the $2$ blocks of length $4$ entirely to one another, by the adjacent contraction test on the first block. The unique noncrossing choice is the reversed matching $\pi$. Consequently
\[
 \tau(fc)=W_{8M}(\pi,\pi)\,\|F\|^2
  \sum_{a,b\le r} F_{abba}>0 ,
\]
where $W_{8M}$ denotes the inverse Gram matrix in degree $8$ at dimension $M$. Its diagonal is positive and the sum is $1$. Thus $c\notin D$.

For $r=M$ the algebra $D$ is scalar. Consider instead the element
\[
 \sum_{abc} x_{1a}x_{2b}x_{3c}x_{1a}x_{2b}x_{3c}.
\]
Each index is paired across opposite parities, so the element is fixed. It has trace zero since the row indices admit no noncrossing pairing. It has counit $1$, so is nonzero by faithfulness of the Haar trace on the polynomial algebra. This finishes the proof.
\end{proof}

Thus a basis can be removed in 2 different ways. Summing the entries of a frame against each other gives the Grassmannian. Keeping all operators common to the resulting copies of the frame algebra also retains nested contractions, already visible in degree $4$ for a proper plane.

One can be more precise about what happens when comparing just $2$ bases. Use the first basis $Q$ as $Q_0$ in the matrix realization above, and write the other as $Q'=Q\overline S$ with $S\in U_r$. Then $A_{Q'}=\rho_S(A_Q)$ and $B_{Q'}=\rho_S(B_Q)$ by the extraction formula. The matrix which matters is
\[
 R_S=S\overline S^{-1}=SS^t.
\]
It is symmetric and unitary. Its real and imaginary parts are commuting real symmetric matrices, so we can diagonalize it in a real orthonormal basis. Denote its eigenvalues by $\lambda_1,\ldots,\lambda_r$.

\begin{thm}\label{thm:mixindex}
The affine copies agree precisely for $S\in O_r$, and the even copies agree precisely for $S\in\mathbb T O_r$. For $r<M$ we have an irreducible inclusion of factors of index
\[
 [B_Q:B_Q\cap B_{Q'}]=
 \left|\left\langle \lambda_a\overline\lambda_b\mid 1\le a,b\le r\right\rangle\right|,
\]
with value $\infty$ for an infinite subgroup. For almost every second basis the affine intersection is already the even intersection. It is the fixed algebra in $B_Q$ of the diagonal torus in an eigenbasis of $R_S$. In particular the displayed index is generically infinite for $2\le r<M$.
\end{thm}
\begin{proof}
Let $\beta$ be conjugation by the flip on $C$. Its fixed algebra is $A_Q$, and on the generators we have $\beta\rho_S\beta=\rho_{\overline S}$. Thus $A_{Q'}$ is the fixed algebra of $\rho_{R_S}\beta$. Taking both fixed conditions gives
\[
 A_Q\cap A_{Q'}=A_Q\cap C^{\rho_{R_S}}.
\]
The even intersection is the diagonal part of this formula. Real orthogonal changes preserve $A_Q$ and $B_Q$, so we may take $R_S$ diagonal. On the upper right entries $w_{ia}$ the action is multiplication by $\lambda_a$. On an upper corner product $w_{ia}w_{jb}^*$ it is multiplication by $\lambda_a\overline\lambda_b$. All these products are nonzero since each fundamental entry has zero kernel. The lower entries transform by the conjugate scalars. Hence equality of the affine copies requires $R_S=1$, and equality of the even copies requires $R_S$ scalar. Conversely in these cases $S$ is real orthogonal, respectively real orthogonal times a phase, giving the asserted equalities.

Under the identification of $B_Q$ with $B$ we thus want the index of the fixed algebra of $\alpha_{R_S}$. For a proper plane this algebra contains $D$, which has scalar commutant even in the ambient orthogonal algebra by Proposition~\ref{prop:grassprefix}. Thus both algebras are factors and the inclusion is irreducible.

Let $\Lambda$ denote the subgroup in the statement. Every even monomial is an eigenvector with eigenvalue in $\Lambda$. Conversely every such eigenvalue has a unitary eigenvector. Indeed, writing $s_a=sgn(x_{1a})$, the unitary $s_a s_b$ has eigenvalue $\lambda_a\overline\lambda_b$. This follows by approximating the signs by odd polynomials in their coordinates, bounded uniformly and converging strongly. Taking products realizes all of $\Lambda$.

Choose one such unitary $u_\lambda$ per eigenvalue. An eigenvector in $B$ with eigenvalue $\lambda$ becomes fixed upon multiplication on the left by $u_\lambda^*$. Distinct eigenspaces are orthogonal since the action preserves the trace. By polynomial density we obtain
\[
 L^2(B)=\bigoplus_{\lambda\in\Lambda} u_\lambda L^2(B^{\alpha_{R_S}}).
\]
Counting these right module copies proves the index formula.

Finally, almost surely the $\lambda_a$ satisfy no nontrivial multiplicative relation with integer exponents. For any fixed nonzero integer vector $m$, take the product of $\prod_a\lambda_a^{m_a}-1$ over all orderings of the eigenvalues. This is a symmetric Laurent polynomial, hence a real analytic function of $S$. It is nonzero for suitable diagonal $S$. Its zero set is null, and there are only countably many $m$ to consider. Therefore the powers of $R_S$ are dense in the diagonal torus, by the character criterion for density. The action is continuous in the norm $\|\cdot\|_2$ by polynomial density. So the fixed condition is exactly torus invariance. Scalar phases in this torus already kill both off-diagonal positions, which proves the assertion about the affine intersection.
\end{proof}

For example, with $r=2$ take $S=diag(1,e^{\pi i/k})$. The index of the even intersection in either even copy is $k$, for every positive integer $k$ provided $M>2$. Thus changing the basis of one and the same plane produces all these indices within a single central fiber.

\section{Rotations of projected frames}\label{sec:spframes}

There are 2 ways to put a measure on the free ball. In the radial model of \cite{p028,p026} one multiplies a free sphere by an independent ordinary radius. The fixed algebra for the free orthogonal group consists of functions of the radius, by ergodicity on the sphere and division away from zero. In the projected model one keeps $d$ coordinates of a free sphere with $N>d$ coordinates. The sum of their squares is again invariant. Is this all we have?

Consider the invariant operation on polynomials given by
\[
 b\ \longrightarrow\ \sum_{i=1}^d x_i b x_i .
\]
Starting with $1$ we get the squared radius $q$, then $\sum_i x_i q x_i$, and so on. In the radial model the second application simply gives $q^2$. We will see that with sufficiently many omitted coordinates the fixed algebra of the projected model is a free group factor, irreducibly included in the ball algebra. The same computation works for simultaneous row and column rotations of a small block of a free orthogonal matrix.

\medskip
\noindent\textbf{Transport with symmetries.}
Use right actions for the moment. For an orthogonal matrix $v$ representing a compact quantum group $G$ on $H=\mathbb C^d$, covariance of a self-adjoint family means
\[
 \alpha(y_i)=\sum_j y_j\otimes v_{ji}.
\]
Invariance of the tracial law gives such an action on the generated tracial algebra. Indeed the formula on words preserves the trace after applying the Haar state on the second leg. In the reduced models the product trace is faithful, so the formula descends and extends normally. Coassociativity holds on the generators. The action on a monomial of length $n$ is given by $v^{\otimes n}$, in the order of the letters.

\begin{lem}\label{lem:sptransport}
Let $y$ be centered with covariance matrix $1_d$. Write $K_n$ for its free cumulant tensor of order $n$, with the Euclidean tensor norm. Under the assumption
\[
 \sum_{n\geq3} n^2\,64^n\|K_n\|_2\leq1
\]
the transport of \cite{p072} from $y$ to a standard free semicircular family $s$ intertwines every orthogonal quantum symmetry of the law of $y$.
\end{lem}
\begin{proof}
We detail the equivariance since averaging an algebra isomorphism over a group would lose multiplicativity. We use the convergence and inverse estimates of Sections 2-5 of \cite{p072}. The point here is that all the coefficient maps in that construction are intertwiners.

Regard the moments as maps $H^{\otimes n}\to\mathbb C$. They are intertwiners by invariance. So are the cumulants, by induction in the moment-cumulant formula. Indeed evaluate a noncrossing partition by removing interval blocks in succession. Tensoring with identities and composing preserves the intertwiner property. The same holds along the interpolation $\sqrt t\,y+\sqrt{1-t}\,s$, with $s$ free from $y$, since only the factors $t^{n/2}$ change in cumulant orders $n\geq3$.

Write $w$ for a word and $\widehat w$ for its reversal. At a fixed time the Appell recursion in formal variables $Y_i$ reads
\[
 W_{\emptyset}=1,\qquad
 W_{iu}=Y_i W_u-\sum_{u=pa}K_{ip}W_a.
\]
It follows that passage from a word to its Appell polynomial respects the action, with the direct sum action on the target degrees. In particular the bilinear forms $m(p,r)=\tau_t(W_pW_r)$ are invariant.

Here is the only inverse operation needed in constructing the velocity. On the weighted direct sum of tensor powers, let $L_i$ prepend $i$ and $D_w$ remove the prefix $w$, giving zero when the prefix is absent. The row operator $T$, taking $e_i\otimes f$ to $T_i f$, is obtained by iterating from the creation row the contraction in \cite{p072}
\[
 T_i=L_i-\sum_{\substack{|p|\geq1\\ |p|+1+|w|\geq3}}
               K_{\widehat p i w}\,T_pD_w ,
 \qquad T_p=T_{p_1}\cdots T_{p_{|p|}} .
\]
For fixed lengths the deletion first splits the tensor into the input $(i,w)$ and the remaining tail. The matrix from $(i,w)$ to $p$ has entries $K_{\widehat p i w}$. It is obtained by moving legs of an invariant form to the output with nested cups $\sum_j e_j\otimes e_j$. This accounts for the reversal. Iterating the row then puts the outputs back onto the tail. The creation row is equivariant, so this holds at every iteration and in the norm limit.

The velocity sends $e_i$ to the series with coefficient vector
\[
 \sum_w\frac{\dot K_{i\widehat w}}{1+|w|}\,T_w\Omega ,
\]
where $\Omega$ is the empty tensor. Cyclicity puts $\widehat w$ first, giving the same cup construction. Taking the self-adjoint part preserves covariance because $v$ has self-adjoint entries. In the differential equation on Appell coefficients, one replaces a letter by a velocity word $rhs$ with $h$ nonempty, and contracts the adjacent pieces $p,r$ and $s,q$ by $m(p,r)m(s,q)$. More explicitly, $apiqc$ contributes to $ahc$. This is the cancellation formula of Section 4 of \cite{p072}. Both contractions are on consecutive positions. Thus the equation respects the action, as do the iterated integrals solving it, first with degree truncations and then by convergence. Evaluating at either endpoint gives the asserted equivariance.
\end{proof}

We apply this to $u$ fundamental for $O_N^+$. Put $B_{ab}=W^*(u_{ij}\mid i\leq a,\ j\leq b)$ and $d=ab$. The first $b$ columns give a frame, and the block keeps $a$ of its rows. Let $v,w$ be fundamental for $O_a^+,O_b^+$. We rotate the block by the orthogonal representation with entries $v_{ki}w_{lj}$ from $(i,j)$ to $(k,l)$, in the tensor product of the 2 function algebras. This uses the commuting translations on the 2 sides, writing the left one as a right action by transposing its matrix and passing to the opposite coproduct. On the polynomial level the invariance follows at once by translating $u$ by the 2 block diagonal matrices.

\begin{prop}\label{prop:spblocks}
In either of the following ranges there is a trace-preserving isomorphism from $B_{ab}$ to the algebra of $d$ free standard semicirculars respecting both rotations,
\[
 \begin{array}{ll}
 (1)&2\leq ab\leq 10^{-9}N,\\
 (2)&a=1,\quad 2\leq b\leq N-10^{84}.
 \end{array}
\]
In the first range the isomorphism holds also for the generated reduced $C^*$-algebras.
\end{prop}
\begin{proof}
For the $a\times b$ rectangle the count $Tr((AA^t)^2)$ of \cite{p072}, with $A$ the zero-one indicator matrix, is $a^2b^2$. Hence $\sqrt N\,u_{ij}$ on the block satisfies Lemma~\ref{lem:sptransport} by Section 10 there. The transport is invertible in norm.

The row theorem in Section 12 of \cite{p072} gives the second range. For clarity, its input to the transport for $b\geq10^{-9}N$ has the form
\[
 y_i=\lambda\sqrt N\left(x_i+\frac t2(rx_i+x_i r)\right),
 \quad x_i=u_{1i},\qquad r=\frac bN-\sum_{j=1}^b x_j^2 .
\]
The estimates there give real $t,\lambda$ for which the covariance is $1_b$ and the required cumulant bound holds. The generation argument there gives $W^*(y)=W^*(x)$. Since $r$ is invariant, the corrected row still transforms by the original representation. Lemma~\ref{lem:sptransport} now applies to $y$.
\end{proof}

\medskip
\noindent\textbf{The fixed algebras.}
The next computation is independent of the estimates. Let $M=W^*(s_1,\ldots,s_d)$ with $s$ standard free semicircular and $d\geq2$. Every compact quantum subgroup $G\subset O_d^+$ acts by the above formula. Indeed the semicircular moments are sums of noncrossing contractions, and the elementary contraction is invariant by orthogonality. Write $M^G$ for the fixed algebra.

\begin{thm}\label{thm:spfixed}
We have $(M^G)'\cap M=\mathbb C1$. If $G$ contains $-1_d$, then
\[
 M^G\simeq
 \begin{cases}
 L(F_\infty)&\text{if }G\text{ is infinite},\\
 L(F_{1+(d-1)|G|})&\text{if }G\text{ is finite},
 \end{cases}
\]
where $|G|=\dim C(G)$ in the finite case.
\end{thm}
\begin{proof}
We first identify the fixed algebra for $G$ containing $-1_d$. Its invariant polynomials are dense by Haar averaging. Odd invariant tensors vanish. The even ones give the spaces
\[
 P_n=Fix(v^{\otimes 2n})\simeq End(v^{\otimes n}).
\]
Here and below $v$ denotes the defining representation of $G$. These are the box spaces of a subfactor planar algebra of modulus $d$, using the same spaces for both shadings. Indeed composition, tensor product and bending by the standard cup and cap evaluate the planar tangles. The conjugate equations hold for the real orthonormal basis, and closing a matrix gives its ordinary trace on either side. Thus the structure is spherical, the forms are positive definite and both spaces at level zero are $\mathbb C$.

For the identification with the construction of Guionnet, Jones and Shlyakhtenko \cite{spgjs}, use the graded product at level zero. Send $f\in P_n$ to
\[
 \sum_{|w|=2n} f_w s_{w_1}\cdots s_{w_{2n}} .
\]
Concatenation is multiplication, and conjugation with reversal is the adjoint. The graded trace is the sum of all noncrossing pair contractions. It is exactly the semicircular trace on this polynomial by the Wick formula. Conversely every invariant polynomial is a sum of these, by averaging homogeneous words. Consequently the tracial completion is precisely the level zero factor, with no compression or amplification left to perform.

The principal graph has as vertices the irreducibles appearing in the powers of $v$, with edges given by tensoring by $v$. Indeed minimal projections in the endomorphism spaces select the irreducible summands, and the inclusions tensor with the identity. Their unnormalized traces give the ordinary dimensions. The signs separate the even and odd vertices, and all irreducibles occur since the coefficients of $v$ generate and are self-adjoint. Thus infinite $G$ gives infinite depth and the theorem of Hartglass \cite{sphart} gives $L(F_\infty)$. In finite depth write $I$ for the sum of the squares of the even dimensions. The odd dimensions have the same sum of squares. In fact the incidence matrix takes the odd dimension vector to $d$ times the even one, and its transpose does the reverse. Taking scalar products gives the equality. Thus $2I=|G|$ by Peter-Weyl. The finite depth formula of \cite{spgjs2} gives the parameter $1+2(d-1)I$.

For $G=\{\pm1_d\}$ the identification with the planar algebra construction already appears at the $C^*$-level in Example 6.17 of Hartglass and Penneys \cite{hp}. The parameter in this case is $2d-1$. For the related computation with the planar algebra of a finite-dimensional Kac algebra see Kodiyalam and Sunder \cite{kos}.

It suffices for irreducibility to take $G=O_d^+$, since this gives the smallest fixed algebra $D$. Put $E=M^{\{\pm1_d\}}$ and $q=\sum_i s_i^2\in D$. We verify that $W^*(q)$ is maximal abelian in $E$. Use the full Fock space model, with $s_i$ the sum of left creation by $e_i$ and its adjoint. On the even Fock space, group the letters into pairs, so the new alphabet space is $H\otimes H$. For the unit vector $\eta=d^{-1/2}\sum_i e_i\otimes e_i$ the left action of $q$ is
\[
 (d+1)1-P_\Omega+\sqrt d\,(l_\eta+l_\eta^*),
\]
with $P_\Omega$ the vacuum projection. The right formula uses right creation. The span of the powers of $\eta$, including the vacuum, closes to $L^2(W^*(q))$ by this recurrence.

Complete $\eta$ to an orthonormal alphabet. Every remaining word has a unique form $\eta^{\otimes j}\otimes h\otimes\eta^{\otimes k}$ with $h$ beginning and ending in letters other than $\eta$. For fixed $h$ the 2 actions, after subtracting $d+1$ and dividing by $\sqrt d$, are the sum of the unilateral shift and its adjoint in the 2 different variables $j,k$. This operator on the half-line has no eigenvalues, as follows for instance by the sine transform taking it to multiplication by $2\cos t$ on $(0,\pi)$. Equality of the 2 actions therefore forces the vector to vanish on this summand. This proves maximal abelianness. In particular
\[
 D'\cap E\subset W^*(q)\subset D,
\]
and $D$ is a factor by the computation above.

The odd part of $D'\cap M$ has dimension at most one. Indeed products of an odd element with the adjoint of another are scalar, so every nonzero odd element is a multiple of a unitary. If this line existed it would be preserved by classical permutations and by the diagonal quantum subgroup dual to $\Gamma=\mathbb Z_2^{*d}$. For the latter assertion, the coaction of an odd commuting element still commutes with $D\otimes1$, and its slices are odd. Thus the line has a single group degree $g\in\Gamma$. Permutations of the generators must preserve $g$, since they preserve the line. The first letter of a nonempty reduced word can always be moved as $d\geq2$. The identity degree gives even parity, again impossible.
\end{proof}

In particular the action is minimal. Faithfulness follows by slicing on the linearly independent generators to recover the entries of $v$. The Galois correspondence of Izumi, Longo and Popa \cite{spilp} and Tomatsu \cite{sptom} now gives a way to see the homogeneous spaces themselves inside the ball. We spell out the index calculation with our conventions. For an ordinary finite group, a quotient with $k$ points gives index $k$. In general one has to count the columns retained from each irreducible representation, with a weight equal to its dimension.

For this calculation we distinguish the action $\alpha$ on the semicircular algebra from left translation on the group. In the first the group leg is on the right, and in the second it is on the left. Thus the same column index will specify the functions we keep on the group and the variables we adjoin to the fixed algebra.

\begin{thm}\label{thm:sporbit}
Let $G\subset O_d^+$ act as above, put $D=M^G$ and let $B=L^\infty(X)\subset L^\infty(G)$ be an embedded homogeneous space, with $\Delta B\subset L^\infty(G)\,\bar\otimes\, B$. Then
\[
 M_X=\{x\in M\mid\alpha(x)\in M\,\bar\otimes\,B\},
 \qquad [M_X:D]=\dim L^2(X).
\]
Here the first formula defines the intermediate factor corresponding to $B$. Suppose $B$ is generated by the entries of $v\xi$ for $\xi$ in a set of real vectors. Then $M_X$ is generated by $D$ and the variables $\sum_i\xi_i s_i$ for the same vectors.
\end{thm}
\begin{proof}
The first formula is the Galois correspondence. For the generation assertion, the indicated variables belong to $M_X$. Conversely, if they belong to an intermediate factor corresponding to a homogeneous subalgebra $C$, slice their images under $\alpha$ in the first leg. Since the $s_i$ are linearly independent we recover all the entries of $v\xi$ in $C$. Thus $B\subset C$, proving generation.

Take an irreducible representation $w$ of size $n$. Consider columns $T=(t_i)$ with $t_i\in M$ and $\alpha(t_i)=\sum_j t_j\otimes w_{ji}$. A nonzero such column exists. Indeed the Wick words of degree $k$ in the semicirculars transform by $v^{\otimes k}$, as is also seen by orthogonalizing the degree filtration. They are linearly independent by their top tensors on the vacuum, and all irreducibles occur. For any 2 such columns $S,T$ we have $S^*T\in D$ by unitarity of $\bar w$.

Take a maximal family of such columns $T_l$ which are partial isometries with mutually orthogonal final projections. Polar parts still satisfy the covariance, since the absolute value belongs to $D$. Every column has range in the sum of these projections. Indeed subtracting the projection onto the sum preserves covariance by $T_l^*T\in D$, and we could otherwise add a polar part. The closed span of all column ranges in $L^2(M)^n$ is invariant under left multiplication by $D$ and right multiplication by $M$. Its projection therefore belongs to $M_n(D'\cap M)=M_n(\mathbb C)$. It is the identity since the components of a nonzero column are linearly independent by irreducibility. Hence
\[
 \sum_l T_l T_l^*=1_n,\qquad \sum_l\tau(T_l^*T_l)=n .
\]
For a given coordinate $i$ the closure of the space of $t_i$ has right $D$-dimension $n$. In fact it is the orthogonal sum of the modules generated by $(T_l)_i$, and Haar averaging gives
\[
 E_D((T_l)_i^*(T_m)_j)=\frac{\delta_{ij}}{n}T_l^* T_m .
\]
Thus each copy has dimension $\tau(T_l^*T_l)$ and different coordinates give orthogonal copies. Distinct irreducibles are orthogonal as well.

Choose the basis of $w$ so that $B$ retains the first $k_w$ columns in this coefficient block. This is possible by left invariance. The defining condition for $M_X$ retains exactly the same $k_w$ coordinates in every copy of $w$ in $L^2(M)$. Indeed applying it to the orthogonal expansion just obtained amounts to testing the corresponding columns of $w$ in $L^2(G)$, by the formula for $\alpha(t_i)$. Thus the right $D$-dimension is $\sum_w k_w\dim w$, as claimed.
\end{proof}

All this transfers by Proposition~\ref{prop:spblocks}, taking the effective quantum group generated by the coefficients. In particular for the projected $d$-ball with its $O_d^+$-action the free frame of length $r$ corresponds to adjoining just $x_1,\ldots,x_r$ to the fixed algebra. We can use the original coordinates here, since the slicing proof of generation only requires covariance and linear independence. This assertion concerns the frame orbit algebra, even when the stabilizer quotient is larger.

\begin{cor}\label{cor:sprot}
For every projected row in Proposition~\ref{prop:spblocks} the fixed algebra under $O_b^+$ is an irreducible copy of $L(F_\infty)$. For the blocks there, simultaneous rotation of both sides also gives an irreducible copy of $L(F_\infty)$, as does rotation on the right alone if $b\geq2$.
\end{cor}
\begin{proof}
In the block case the effective group has defining coefficients $v_{ki}w_{lj}$. It contains the simultaneous sign change by taking the sign on one side. It is infinite since, on setting one of the matrices equal to the identity, the other still has size at least $2$ for a suitable choice of side. The same reasoning applies to right rotations alone. Use Theorem~\ref{thm:spfixed}.
\end{proof}

For the projected row the inclusion has infinite index. Indeed put $f_i=sgn(x_i)$, unitaries by the single entry law \cite{bcz}. The powers of $f_1 f_2$ have distinct degrees under the diagonal quantum subgroup by odd approximation of the signs. Hence their translates of the fixed algebra are mutually orthogonal right modules of dimension one. In particular, even allowing arbitrary bounded functions of the squared radius misses most of the invariants.

\medskip
\noindent\textbf{A compressed Grassmannian.}
The first invariants of right rotations are the entries of the Gram matrix. We conclude by locating the algebra they generate, in the original coordinates.

\begin{thm}\label{thm:spgram}
Let $a\geq3$, $b\geq2$ and $ab\leq 10^{-9}N$. For $p_{ij}=\sum_{l\leq b}u_{il}u_{jl}$ we have strict inclusions
\[
 W^*(p_{ij}\mid i,j\leq a)\ \subsetneq\
 B_{ab}^{O_b^+}\ \subsetneq\ B_{ab}\ \subsetneq\ L^\infty(O_N^+).
\]
The first algebra has scalar relative commutant in the last. The middle inclusion has infinite index.
\end{thm}
\begin{proof}
The sparse cumulant bound used in Proposition~\ref{prop:spblocks} gives conjugate variables for the scaled entries by Section 3 of \cite{p072}. By the theorem of Mai, Speicher and Weber \cite{spmsw}, every nonzero formal polynomial in these entries has trivial kernel. In particular for $1\leq i<j\leq3$ the polar part $v_{ij}$ of $p_{ij}$ is unitary. Under the grading by the rows it has degree $g_i g_j$ in $\mathbb Z_2^{*N}$, by taking bounded strong limits of $p_{ij}(|p_{ij}|+\varepsilon)^{-1}$.

We recall the reflection argument of \cite{p026}. A vector commuting with $v_{ij}$ has components of equal norms on each conjugacy orbit of $g_i g_j$. A word outside $\langle g_i,g_j\rangle$ has infinite orbit, by free product normal form. Thus the common commutant of the 3 unitaries has only the identity degree. Moreover the commutant of each pair's unitary is fixed pointwise by every diagonal reflection outside that pair. The classical orthogonal group on the complementary axes preserves this commutant, so conjugating the reflections shows that it fixes the commutant pointwise. Together the 3 complementary groups generate $O_N$, since we can rotate any axis into the fourth one. Topological generation by $O_N$ and the diagonal subgroup \cite{chgen} proves the assertion.

For strictness of the first inclusion use the invariant
\[
 c=\sum_{l,m\leq b}u_{1l}u_{2m}u_{2m}u_{1l}.
\]
It belongs even to the displayed block. We show that it lies outside the algebra of the \emph{whole} Grassmannian, using the degree $4$ test of \cite{p081,p017}. Let $F_4$ project onto the common kernel of the 3 adjacent contractions. In this irreducible the whole Grassmannian has just the right vector $F_4\sum_{l,m\leq b}e_{llmm}$ up to multiples, by the projection and trace relations contracting adjacent positions. The right vector of $c$ is $F_4\sum_{l,m\leq b}e_{lmml}$. Pair with $e_{1221}-e_{1NN1}$, already in the common kernel. The first pairing is zero and the second is one. The left vector $F_4 e_{1221}$ is nonzero by the same test. Schur orthogonality gives strictness even in the $L^2$ closure.

The first row signs in columns $1,2$ give infinite index as above. Finally the block omits a column, and changing its sign fixes the block and moves a nonzero entry. This proves the last strictness.
\end{proof}

The nested contraction thus survives in the tracial model even when we keep only 3 rows. Here the visible compression of the projection, the algebra fixed by rotations of the columns and the algebra of the projected frame already give 3 different factors.

\section{Stability of the sphere relations}\label{stabsec}

Suppose that we have obtained a good matrix approximation to the
coordinates of a sphere. Can we move the matrices a little, so as to
have a point of the sphere, in the same dimension? We ask this in
the normalized Hilbert-Schmidt norm. Even for the real sphere there
is a difficulty with the usual normalization. Multiplication on the
right by the inverse square root of the sum of squares will generally
destroy self-adjointness.

Here and below $tr$ is the normalized matrix trace. For a family
$a=(a_1,\ldots,a_N)$ in $M_k(\mathbb C)$ put
\[
 L_a=\sum_i a_i a_i^*,\qquad R_a=\sum_i a_i^* a_i,\qquad
 d(a)=\max(\|L_a-1\|_2,\|R_a-1\|_2).
\]
We write $|a|_2^2=\sum_i\|a_i\|_2^2$. The equations of the free
complex sphere are $L_a=R_a=1$. In the real case the entries are
self-adjoint and the 2 equations coincide.

In the terminology of Kwok, Lau, Lee and Ramachandran \cite{kllr},
this is the square operator Paulsen problem. Suppose that both
marginals lie between $(1-\varepsilon)1$ and $(1+\varepsilon)1$.
For real square matrices Theorem 3.6.4 and Remark 3.6.5 in the full
version of \cite{kllr} give the bound $O(k^2\varepsilon)$ for the
unnormalized squared distance, using the improvement by the greatest
common divisor of the dimensions. For the original question on equal
norm Parseval frames see Hamilton and Moitra \cite{hm} and, for the
optimal order in the complex case, Mixon, Needham and Shonkwiler
\cite{mns}.

For $N\ge3$ we want to obtain a linear bound in $k$ under the
weaker assumption $d(a)\le\varepsilon$. In our normalization this
means a bound independent of $k$ for the squared distance.
The idea is
to multiply all the matrices on the left and on the right by
suitable positive matrices. There is an immediate difficulty.
If the $a_i$ have a common kernel, no such multiplication can
give the second equation.

We first perturb $3$ matrices. As in the argument with nested
projections of \cite{p070}, we need a lower bound on the mass
of every corner of certain sizes. For a perturbation of size
$\delta$ we must keep the entire scale $\delta^2$ of the squared
noise. Throughout this section $C,c$ denote absolute positive
constants which can change from one estimate to the next.

\begin{lem}\label{stabflags}
Suppose $N\ge3$, $L_a,R_a\le1$ and $0<\delta\le1/2$. By changing the first
$3$ matrices by at most $\delta$ in operator norm we can obtain
a family $z$ with the following property. Put
\[
 m=\lceil k/2\rceil,\qquad
 j(l)=\min(\lfloor 11l/10\rfloor,k-l),\qquad 1\le l\le m .
\]
For projections $P,Q$ of ranks $l,k-j(l)$ we have
$\sum_i\|Qz_iP\|_2^2\ge c\delta^2 l/k$, and likewise for $z^*$.
For self-adjoint input we can keep self-adjointness if we only
require the estimates for $P\le Q$. For real matrices we can
keep real entries if we test only real projections.
\end{lem}
\begin{proof}
We begin with a covering estimate which will allow us to handle
the deterministic part of the matrices. Suppose $p$ is a polynomial map from $\mathbb R^s$ to a Euclidean
space, of degree at most $3$. For $0<u<1/2$, any subset of its
image in the unit ball has a $u$-net, with centers in the subset,
of cardinality at most
\[
             \left(\frac{C\log(2/u)}u\right)^s .
\]
Indeed take $m\ge2$ points at pairwise distances at least $u$,
so $s\ge1$. The unit vectors in the directions $(1,x)$ for
these points $x$ have pairwise angles at least $cu$, since the
inverse map divides by a first coordinate at least $1/\sqrt2$.
A random hyperplane through the origin with uniform normal separates
2 such vectors with probability equal to their angle divided by
$\pi$. Hence $L=\lceil C u^{-1}\log m\rceil$ independent hyperplanes
separate all pairs with positive probability, with no point on a
hyperplane. Pulling back the linear forms by $(1,p)$ gives $m$
distinct strict sign patterns of $L$ polynomials in $s$ variables.
If $L<s$ we have $m\le 2^s$. Otherwise Theorem 3 of Warren \cite{warren}
gives $m\le(CL/s)^s$. Thus $y=m^{1/s}$ satisfies
$y\le (C/u)(1+\log y)$, giving $y\le C'\log(2/u)/u$ by monotonicity
of $y/(1+\log y)$ for $y>1$. Take a maximal separated set.
In particular the bound is independent of the coefficients of $p$.

We now work over either field. Add $\delta/K$ times 3 independent
Gaussian matrices with independent centered entries of variance
$1/k$, circular in the complex case. For self-adjoint input use
the Gaussian on the real Euclidean space of self-adjoint matrices
with density proportional to $\exp(-k\,Tr(H^2)/2)$.
Here $Tr$ is the ordinary trace. With probability at least $3/4$
all 3 norms are bounded by an absolute $K$ before multiplication
by $\delta/K$. Indeed a $1/4$-net on the unit sphere with at most
$9^{2k}$ points suffices to test matrix coefficients up to a
factor $2$, and each coefficient has tail bounded by
$4\exp(-ckv^2)$ at $v$. Call this the norm event and write
$z_i=a_i+\delta W_i$, where $W_i=0$ for $i>3$.

Write $j=j(l)$, $t=l/k$, $v=j/k$. We denote the unnormalized
Frobenius norm by $\|\cdot\|_F$. For fixed $P,Q$ the probability
that $(\sum_{i=1}^3\|Qz_iP\|_F^2)^{1/2}\le u\delta\sqrt l$
is at most $(Cu)^{r k^2}$ for sufficiently small $u$, where
over $\mathbb C$
\[
 r=\begin{cases}
 6t(1-v)&\text{for general matrices},\\
 3[t^2+2t(1-v-t)]&\text{for self-adjoint matrices}.
 \end{cases}
\]
Indeed in the first case we have the full rectangular corner. In the
second case we have a Hermitian square and a rectangular block beneath
it. Over $\mathbb R$ use half the indicated $r$ in both cases,
since a real symmetric square has dimension $l(l+1)/2\ge l^2/2$.
In real orthonormal coordinates on these corners all Gaussian
variances are at least $c\delta^2/k$, using orthogonal or unitary
invariance. Multiplying the maximum density by the volume bound
$(C u\delta\sqrt{l/D})^D$ in the actual real dimension $D\ge r k^2$
proves the assertion, since $r\ge ct$. The deterministic shift
does not enter this estimate.

We use charts for the projection pairs with $s k^2$ real
parameters, where over $\mathbb C$
\[
 s=\begin{cases}
 2[t(1-t)+v(1-v)]&\text{in the first case},\\
 2[t(1-t)+v(1-t-v)]&\text{in the second}.
 \end{cases}
\]
Over $\mathbb R$ we again halve these numbers. We need at most
$C^{s k^2}$ charts of a fixed small radius in operator norm.
Indeed one can rotate a fixed rank $l$ projection by exponentiating
off-diagonal skew-adjoint matrices of norm at most $\pi/2$, by
principal angles. An operator norm net of fixed small mesh for
these matrices costs at most $C^{2l(k-l)}$ over $\mathbb C$,
by volume comparison, and the exponent halves over $\mathbb R$.
Exponentiation on skew-adjoints is $1$-Lipschitz. For the complement
of $Q$ work independently in the whole space in the first case.
In the second work in the complement of the initial rank $l$
space and transport both by the first rotation. This gives
the stated count, including when a parameter space is trivial.

In each chart take matrices $U,V$ with column spaces the ranges
of $P,Q$, with all singular values between $1$ and $C$.
For independent projections take graph matrices
$U=\binom{1}{A}$ and $V=\binom{1}{B}$ in the respective orthonormal
coordinates of the chart. For nested projections use common
coordinates of sizes $l,j,k-l-j$ and put
\[
 U=\begin{pmatrix}1\\ A\\ B\end{pmatrix},\qquad
 V=\begin{pmatrix}1&0\\ A+T^* B&-T^*\\0&1\end{pmatrix}.
\]
Indeed the range of $1-Q$ has a graph matrix with middle block $1$,
bottom block $T$ and top block $-A^*-B^*T$ by orthogonality to $U$.
The columns of $V$ are its orthogonal complement. All graph
parameters have bounded operator norms, since projection onto the
corresponding coordinate space on a small chart has bounded inverse.
Each parameter matrix has rank at most $\max(l,j)\le 11l/10$.
In both charts the list $w$ of the parameters has Euclidean norm
at most $C\sqrt l$ in the Frobenius metric, and $U,V$ are Lipschitz
in this metric with absolute constants by the product rule for
differences.

On the norm event a small corner can occur only for certain parameters. Indeed, if
\[
 \left(\sum_{i=1}^3\|Qz_iP\|_F^2\right)^{1/2}\le u\delta\sqrt l,
\]
then $\|V^*a_i U\|_F\le C\delta\sqrt l$ for $i\le3$.
We restrict the covering to the parameters satisfying these deterministic
inequalities. The map
\[
 w\ \longrightarrow\
 \left(\frac{w}{\sqrt l},\left(\frac{V^*a_i U}{\delta\sqrt l}\right)_{i=1}^3\right)
\]
has degree at most $3$ in the real parameters and bounded image on
this set. By the covering argument above take a deterministic
$u$-net for this image of cardinality at most
$(C\log(2/u)/u)^{s k^2}$. Choose a representative $w'$ for each
net point. Passing from $w$ to its representative changes each
$V^*a_i U$ by at most $u\delta\sqrt l$ in Frobenius norm. It also
changes each $\delta V^*W_i U$ by at most $Cu\delta\sqrt l$ on
the norm event, by the Lipschitz bound and $\|W_i\|\le1$.
Since $\|Qz_iP\|_F\le\|V^*z_i U\|_F\le C\|Qz_iP\|_F$,
a small corner would therefore give one of size at most
$Cu\delta\sqrt l$ at a fixed net point.

Over $\mathbb C$ we have $r,s\le 7t$ and $r-s\ge t/4$.
For $t\le1/2$ substitute $v=11t/10$ in the difference, which
decreases up to this value. The lower bounds are
$1.8t-2.18t^2$ and $1.8t-2.98t^2$ respectively. For $t>1/2$
use $v=1-t$. Thus over either field $r-s\ge t/8$.
Taking the union over charts and net points bounds the probability
of failure on the norm event for each rank and orientation by
\[
 (Cu)^{r k^2}\left(\frac{C\log(2/u)}u\right)^{s k^2}
 \le \exp(-5lk)
\]
with a sufficiently small absolute $u$. Summing over ranks and
both orientations proves the lemma.
\end{proof}

We next scale the perturbed family. Suppose $N\ge3$, $L_a,R_a\le1$
and $d(a)\le3\varepsilon$ with $0<\varepsilon\le1/2$. Apply
Lemma~\ref{stabflags} with $\delta=\sqrt{\varepsilon}/2$ and
write $z_i=a_i+\delta W_i$. The $W_i$ are contractions vanishing
for $i>3$. Both marginals of $z$ have norm bounded by an absolute
$K\ge1$, by the triangle inequality for block rows and columns.
The corner estimates give a lower bound $c\varepsilon l/k$.

\begin{lem}\label{stabscale}
For $z$ as above there are Hermitian matrices $H,J$ such that
$b_i=e^{H/2}z_i e^{J/2}$ satisfies
\[
 L_b=R_b=1,\qquad \|H\|_2+\|J\|_2\le C,\qquad |b-z|_2^2\le C\varepsilon .
\]
We can take $H=J$ for self-adjoint input and real $H,J$ for real input.
\end{lem}
\begin{proof}
Minimize the following function, restricting to $H=J$ in the
self-adjoint case and to real symmetric variables for real data,
\[
 f(H,J)=\sum_i tr(e^H z_i e^J z_i^*)-tr(H+J).
\]
Write $h_l,g_l$ for the decreasing lists of eigenvalues of $H,J$.
In the unrestricted case we can arrange $h_m=g_m$ by adding opposite
scalars. If $T$ denotes the sum before subtraction, we have
\[
 T\ge c\varepsilon (l/k)\exp(h_l+g_{k-j(l)}),\qquad 1\le l\le m ,
\]
and the interchanged estimate. Indeed compress to the 2 upper
spectral subspaces, chosen nested when $H=J$, and apply
Lemma~\ref{stabflags}.

For existence, keep $k$ fixed. If a sublevel in this normalization
were unbounded, divide both eigenvalue lists by the maximum absolute
entry and pass to limiting lists $u,v$. The sum of their entries
together is $\ge0$, since $T\ge0$. Also $T$ grows at most
linearly in the normalizing factor. Thus
\[
 u_l+v_{k-j(l)}\le0,\qquad v_l+u_{k-j(l)}\le0\qquad(l\le m).
\]
Since $j(l)\ge l-1$, we obtain $u_l+v_{k+1-l}\le0$ for all $l$,
and all these inequalities are equalities by summation. Moreover
$j(l)\ge l$ for $l\le\lfloor k/2\rfloor$. Hence
$v_{k-l}=v_{k+1-l}$ for these $l$, and likewise for $u$.
The equalities pairing the lists give equality also at the opposite
ends. Both lists are constant, and $u_m=v_m$ makes them zero,
a contradiction. Thus the normalized sublevels are compact. The minimum obtained
there is also a minimum without the scalar normalization, by invariance.

Vary $e^H$ along $e^{H/2}e^{sA}e^{H/2}$ for arbitrary Hermitian $A$.
For real data take real symmetric $A$ throughout. By the determinant
formula the normalized trace of the logarithm changes by $s\,tr(A)$.
Differentiation at $0$ gives $L_b=1$ and the other variation gives
$R_b=1$. With the same variation on both sides we get the sum of
these equations, sufficient when $b_i=b_i^*$.

The main point is to estimate the size of the minimizer. An
estimate using the corner bounds directly would cost a logarithm
in $\varepsilon$. We use instead the error in the first order
approximation to the function being minimized. Put
\[
 R=\|H\|_2+\|J\|_2,\qquad F(t)=f(tH,tJ),\qquad \Phi(x)=e^x-1-x .
\]
In the eigenbases of $H,J$ on the left and right write $z_{ipq}$
for the entries of $z_i$, and similarly for $a_i,W_i$. With
$\sigma_{pq}=h_p+g_q$ we have by minimality
\[
 0\le E=F(1)-F(0)-F'(0)
 =\frac1k\sum_{ipq}|z_{ipq}|^2\Phi(\sigma_{pq})\le -F'(0).
\]
In the derivative the contribution with $a$ in place of $z$ is
$tr(H(L_a-1))+tr(J(R_a-1))$, of absolute value at most
$3\varepsilon R$. Expanding $|a_{ipq}|^2=|z_{ipq}-\delta W_{ipq}|^2$
we obtain
\[
 -F'(0)\le 3\varepsilon R+
 \frac1k\sum_{ipq}|\sigma_{pq}|
 \left(2\delta|z_{ipq}W_{ipq}|+\delta^2|W_{ipq}|^2\right).
\]
Now $x^2\le C(1+|x|)\Phi(x)$ by Taylor expansion near zero and
the behavior at both ends of the line. Thus, dropping indices,
\[
 2\delta|\sigma z W|\le \tfrac12|z|^2\Phi(\sigma)
                  +C\delta^2(1+|\sigma|)|W|^2 .
\]
Every row and column of a contraction has squared length at most
$1$. Hence $k^{-1}\sum_{ipq}(1+|\sigma_{pq}|)|W_{ipq}|^2\le3(1+R)$
by Cauchy-Schwarz. This gives
$-F'(0)\le E/2+C\varepsilon(1+R)$, and so
\[
                 E\le -F'(0)\le C\varepsilon(1+R).
\]

Put $\beta=1+\log(1+R)$. If $x=h_l+g_{k-j(l)}\ge2$ then on
the upper corner of these sizes we have
$\Phi(\sigma_{pq})\ge e^x/2$. By Lemma~\ref{stabflags} we get
$E\ge c\varepsilon(l/k)e^x$. Cancelling $\varepsilon$ and
including the case $x<2$, we conclude that
\[
 h_l+g_{k-j(l)}\le C\beta+\log(k/l),\qquad 1\le l\le m ,
\]
and likewise with the lists interchanged.
For the converse estimate take the bottom $r$ eigenvectors of $H$
and omit the top $s$ eigenvectors of $J$, where $0\le s<r\le k$.
The mass of $b$ on this corner is at least $(r-s)/k$, since the
omitted columns have total mass $s/k$. The mass of $z$ there is at
most $Kr/k$. Each squared entry of $z$ on the corner is multiplied
by at most $\exp(h_{k+1-r}+g_{s+1})$ in passing to $b$. Thus
\[
 -h_{k+1-r}\le g_{s+1}+\log\frac{Kr}{r-s},
\]
again with the interchanged estimate.

Here are the details of the iteration, including the middle ranks.
Put $l_0=\lceil 10k/21\rceil$. At $m$ the upper estimate gives
$2h_m\le C\beta$. At $l_0$ we have $j(l_0)=k-l_0$. Apply the
converse estimate with $r=k+1-l_0$, $s=m-1$ and interchange the
lists. Since $r-s\ge k/42$, we get
\[
 h_{l_0}\le C\beta-g_{l_0}\le C\beta+h_m+\log(42K).
\]
The same bound holds for $g_{l_0}$. For $l<l_0$ put
$r=j(l)+1$ and $s=\lfloor 20r/21\rfloor$. Combining the estimates
now gives
\[
 h_l\le C\beta+\log(k/l)+\log(21K)+h_{s+1},
 \qquad s+1>(22/21)l .
\]
After at most $C(1+\log(k/l))$ steps the index reaches or passes
$l_0$. By monotonicity we obtain
$h_l,g_l\le C\beta(1+\log(k/l))^2$ for all $l$. The converse
estimate with $s=\lfloor r/2\rfloor$ gives the same upper bound
for $-h_{k+1-r},-g_{k+1-r}$ with $l$ replaced by $r$. Squaring
and averaging gives $R\le C\beta$, since the decreasing function
$(1+|\log x|)^4$ is integrable on $(0,1)$. Thus
$R\le C(1+\log(1+R))$, forcing $R$ to be bounded by an absolute
constant.

It remains to estimate the distance moved by scaling. The function
$F$ is convex, since its nonlinear part is a sum of exponentials
with coefficients $\ge0$. Expanding the square in the same
eigenbases and using $F(1)\le F(0)$ and $F(1/2)\ge F(0)+F'(0)/2$
gives
\[
 |b-z|_2^2=F(0)+F(1)-2F(1/2)\le -F'(0)\le C\varepsilon .
\]
The last inequality follows from the derivative estimate and the
bound on $R$ just obtained.
\end{proof}

We can now solve the stability problem. We remove the bounds on
the marginals by a preliminary truncation.

\begin{thm}\label{stabmain}
For $N\ge3$ and $0<d(a)=\varepsilon\le1/2$ there is a family $b$
in the same matrix algebra satisfying
\[
 L_b=R_b=1,\qquad |a-b|_2^2\le C\varepsilon .
\]
The constant is independent of both $N$ and $k$. We can preserve
self-adjointness, reality of all entries, or both, whenever present.
\end{thm}
\begin{proof}
For the given family $a$ put
\[
 D=\max(1,L_a)^{-1/2},\qquad E=\max(1,R_a)^{-1/2},\qquad
 a'_i=D a_i E .
\]
Left multiplication alone changes the family by at most
$\varepsilon$, by integrating $(\sqrt t-1)_+^2\le(t-1)^2$ against
the law of $L_a$. The same holds on the right, and $D,E$ are
contractions. Both marginals of $a'$ are bounded by $1$.
To estimate the left defect compare the 2 block rows $(Da_i)_i$
and $(Da_i E)_i$. These are contractions at distance at most
$\varepsilon$ in Hilbert-Schmidt norm divided by $\sqrt{k}$.
Hence their products with their adjoints are at distance at most
$2\varepsilon$. The first product is $\min(1,L_a)$, and the
right defect follows by adjunction. For self-adjoint entries we
have $D=E$. Thus $d(a')\le3\varepsilon$ and
$|a-a'|_2\le2\varepsilon$.

Apply Lemma~\ref{stabflags} to $a'$ with $\delta=\sqrt{\varepsilon}/2$
and then Lemma~\ref{stabscale} to the resulting family $z$.
Since only $3$ matrices were perturbed, we have
\[
 |a-b|_2\le |a-a'|_2+|a'-z|_2+|z-b|_2
 \le 2\varepsilon+\sqrt3\,\delta+C\sqrt{\varepsilon}.
\]
Squaring gives the assertion. Each step preserves the stated
symmetries when they are imposed.
\end{proof}

In particular, when both marginals lie between $(1-\varepsilon)1$ and
$(1+\varepsilon)1$, we have $d(a)\le\varepsilon$ and the estimate
in the unnormalized Frobenius norm is
\[
 \sum_i Tr\big((a_i-b_i)^*(a_i-b_i)\big)\le Ck\varepsilon .
\]
This holds with the original number of matrices, even when some
of the $a_i$ vanish.

How far can we be forced to move? We can compute the best
approximation exactly in a simple example. It already works
with $2$ real symmetric matrices of size $2$.

\begin{prop}\label{stabsharp}
Let $k$ be even, $N\ge2$ and $0<\varepsilon\le1/2$. In equal blocks put
\[
 P=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 Q=1-P,\qquad F=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
For $a=(\sqrt{1-\varepsilon}\,F,\sqrt{2\varepsilon}\,P,0,\ldots,0)$
we have $d(a)=\varepsilon$ and
\[
 \min_{L_b=R_b=1}|a-b|_2^2
 =2-2\sqrt{1-\varepsilon/2}\ \ge\ \varepsilon/2 .
\]
The minimum is the same for arbitrary complex matrices and for
real symmetric matrices.
\end{prop}
\begin{proof}
Both marginals are $1+\varepsilon(P-Q)$, so the defect is also
$\varepsilon$ in operator norm. We have $|a|_2=|b|_2=1$.
For any solution $b$, its first block row and last block column
have squared norm $1/2$. Subtracting the common corner $PbQ$
gives $|PbP|_2=|QbQ|_2=u$, say. Hence the $2$ off-diagonal
corners together have squared norm $1-2u^2$. By Cauchy-Schwarz,
\[
 |\langle b,a\rangle|
 \le\sqrt{1-\varepsilon}\sqrt{1-2u^2}+\sqrt{\varepsilon}\,u
 \le\sqrt{1-\varepsilon/2}.
\]
Equality is attained with positive scalar product by taking
\[
 b=\frac1{\sqrt{1-\varepsilon/2}}
 \left(\sqrt{1-\varepsilon}\,F,\sqrt{\varepsilon/2}\,1,0,\ldots,0\right).
\]
Indeed the $2$ marginals are the identity, and the formula for
the distance follows by expanding the square.
\end{proof}

For $N=2$ a spectral subdivision replaces the estimate on corners.

\begin{prop}\label{stabsmall}
For $0<d(a)=\varepsilon\le1/2$ the squared distance to an exact solution is at most $\varepsilon^2$ for $N=1$ and at most $C\sqrt\varepsilon$ for $N=2$. In both cases we can preserve self-adjointness, real entries, or both.
\end{prop}
\begin{proof}
For $N=1$ complete the polar part to a unitary, choosing the sign
at zero to be $1$ in the self-adjoint case. Apply
$(\sqrt t-1)^2\le(t-1)^2$ to the eigenvalues of $a_1^*a_1$.
For $N=2$, after the truncation in Theorem~\ref{stabmain},
write $a_1=U\sqrt P$, $a_2=V\sqrt Q$ with unitaries
$U,V$ and positive contractions $P,Q$. We have
$\|P+Q-1\|_2\le C\varepsilon$. For general matrices $W=V^*U$
satisfies $\|[W,P]\|_2\le C\varepsilon$ by the left equation.
In the self-adjoint case take $U,V$ to be signs and put $W=V$.
The estimate follows from $[V,Q]=0$.

Cut the spectrum of $P$ by a grid of mesh $\rho$, shifted uniformly
over one period. The expected squared mass of $W$ outside the
diagonal blocks is at most
\[
 \frac1{k\rho}\sum_{ij}|W_{ij}|^2|p_i-p_j|
 \le \frac{\|[W,P]\|_2}{\rho}
\]
in an eigenbasis of $P$. Indeed a pair is separated with probability
at most $|p_i-p_j|/\rho$. Choose such a cut with mass at most this
bound. Replace $P$ by a scalar $P'$ in each interval, staying in
$[0,1]$. Replace the diagonal blocks of $W$ by their unitary polar
parts, using signs for Hermitian blocks. The resulting $W'$ has
$\|W-W'\|_2^2\le C\varepsilon/\rho$, since $(1-t)^2\le1-t^2$
for singular values of the blocks.

For general matrices take $VW'\sqrt{P'}$ and $V\sqrt{1-P'}$.
In the self-adjoint case take $U\sqrt{P'}$ and $W'\sqrt{1-P'}$.
These satisfy the required equations by commutation. The squared
cost of changing the square roots is $O(\rho+\varepsilon)$, by
$\|\sqrt A-\sqrt B\|_2^2\le\|A-B\|_2$ for positive matrices.
Indeed expand in the 2 eigenbases with weights the squared moduli
of the overlaps and use the scalar inequality followed by
Cauchy-Schwarz. Take $\rho=\sqrt\varepsilon$. All the operations can be carried out over $\mathbb R$ for real input.
\end{proof}

In particular the universal algebras of the free spheres are
matricially tracially stable in the sense of Hadwin and Shulman
\cite{hadshu}. A unital representation into a tracial matrix
ultraproduct lifts coordinatewise to unital representations. Indeed
lift the generators, taking self-adjoint parts in the real case,
and apply the estimates along the ultrafilter. On an exceptional
set of indices outside the ultrafilter one can use any scalar point.
This concerns the universal relations. The representations so
obtained need not factor through the reduced algebra.

We count the exact solutions near the invariant law on the scale $k^2$.
Theorem~\ref{stabmain} lets us choose the moment tolerance independently of $k$.

For a row $x$ let $\Gamma_k(m,\eta)$ consist of families in
$M_k(\mathbb C)$ satisfying the sphere equations exactly and matching
the normalized traces of all $*$-words in $x$ of length at most $m$
within $\eta$. Write $K_\rho$ for the covering number in $|\cdot|_2$
at radius $\rho$.

\begin{cor}\label{stabentropy}
For the invariant row of either free sphere we have
\[
 \limsup_{\rho\downarrow0}\frac1{|\log\rho|}
 \inf_{m,\eta}\limsup_{k\to\infty}
 k^{-2}\log K_\rho(\Gamma_k(m,\eta))
 =
 \begin{cases}
 N-1&\text{in the real case},\\
 2N-2&\text{in the complex case}
 \end{cases}
\]
whenever $N\ge3$.
\end{cor}
\begin{proof}
With ordinary microstates and norm cutoff $2$ the expression gives
the free entropy dimension by Jung's formula \cite{rrjung}, using
real and imaginary parts in the complex case. Fix $\rho,m,\eta$.
By imposing sufficiently accurate moments through degree
$\max(m,4)$ we make the defect arbitrarily small. Theorem~\ref{stabmain}
puts every such microstate within $\rho$ of $\Gamma_k(m,\eta)$,
since the prescribed moments change continuously, uniformly in
$k$, by telescoping on a norm ball. Thus a $\rho$-cover for the
exact set gives a $2\rho$-cover for a smaller neighborhood of
ordinary microstates. The converse bound follows by inclusion.
Taking the indicated limits and using the dimension calculation
of \cite{p070} proves the assertion.
\end{proof}

\section{Spectral arcs of the cat}\label{catsec}

Where can we find matrices to which we can apply the preceding
results? We want to see the invariant integral, besides having the
equations of the sphere. We will use the block modifications of
Wishart matrices in \cite{p073}. Even a Wishart matrix of rank one
will do. There is a sharp restriction on the sizes, coming from a
common null space of the modifications.

Let $d,n\to\infty$, let $M\ge1$ vary, and let $B$ be a
$d\times Mn$ matrix with independent centered complex Gaussian
entries of variance $1/d$. Index its columns by pairs in
$\{1,\ldots,M\}\times\mathbb Z_n$. On 2 copies of $\mathbb Z_n$
take the permutation matrix $U$ associated to Arnold's cat
\[
 C=\begin{pmatrix}2&1\\1&1\end{pmatrix}.
\]
For a half-open arc $I$ in the unit circle put
\[
 P_I=1_I(U),\qquad A_I=(B\otimes1_n)(1_M\otimes P_I)(B^*\otimes1_n),
 \qquad t_n=Mn/d.
\]
Thus $A_I$ has size $dn$. These are the spectral modifications in
\cite{p073}, as one sees by rearranging the entries of $\sqrt d B$
into a $dn\times M$ matrix. All arcs use the very same $B$. We
measure their lengths in Haar probability.

When $t_n\to t\in(0,\infty)$, disjoint arcs give free Poisson
variables in the limit by \cite{p073}. To obtain many semicircular
variables from just $2$ matrices we use Haar unitaries, meaning
unitaries whose nonzero integer powers have trace zero.

\begin{lem}\label{catpair}
Suppose positive matrices $a,b$ converge jointly in moments to 2
free Poisson variables of rate $1/2$ each. Inside the algebra they
generate we can form any fixed number of unitaries converging jointly
to free Haar unitaries. The construction also works for convergence
in probability.
\end{lem}
\begin{proof}
For the limiting pair take a standard circular variable $c$ free
from a projection $e$ of trace $1/2$. The required law is
\[
 a_0=cec^*,\qquad b_0=c(1-e)c^* .
\]
Indeed the joint cumulant of $cf_1c^*,\ldots,cf_pc^*$ is
$\tau(f_1\cdots f_p)$ for $f_i$ in the algebra of $e$. In the
circular Wick formula group the positions $c,f_i,c^*$ together.
The pairing connecting all these groups pairs each $c^*$ to the
next $c$ cyclically. The remaining pairings give the products of
these traces over the blocks of the noncrossing partitions. Thus
mixed cumulants vanish and the individual ones equal $1/2$.

Put $p_0=a_0+b_0=cc^*$. Its law is the free Poisson law of rate
one, with density $\sqrt{(4-u)/u}/(2\pi)$ on $(0,4)$, as follows
also by integrating the Catalan moments. In particular its
distribution function $F$ is continuous. The polar decomposition
$c=p_0^{1/2}w$ has unitary $w$, since neither $cc^*$ nor $c^*c$
has a kernel. Thus $q_0=wew^*$ is a projection free from $p_0$,
as conjugation by a unitary in the algebra of $c$ preserves
freeness from that algebra.

For the matrices take $p=a+b$ and $q=p^{-1/2}ap^{-1/2}$ with
inverse zero on the kernel. We have $0\le q\le1$. To prove joint
convergence replace each inverse square root by
$(p+\eta)^{-1/2}$. For fixed $\eta>0$ the assertion follows by
polynomial approximation. More explicitly, convergence of all
moments to a compactly supported law permits bounded continuous
functions of a single self-adjoint variable in joint moments.
Approximate on the limiting support by a polynomial. For each
fixed polynomial the normalized $L^r$ error converges to the
limiting error by weak convergence and the higher moment bounds.
Then telescope and use H\"older's inequality. For convergence in
probability argue on an almost surely converging subsequence of
each subsequence.

The regularized expression is $DqD$ with
$D=(p/(p+\eta))^{1/2}$, so the change costs at most
$2\|1-D\|_2$. This tends to zero in the successive limits by the
absence of an atom at zero. The same argument applies to
$a_0=p_0^{1/2}q_0p_0^{1/2}$. Consequently
\[
 u=\exp(2\pi i F(p)),\qquad v=\exp(\pi i q)
\]
converge jointly to a Haar unitary and a free symmetry of trace
zero. In the limit $u$ and $vuv^*$ are free Haar unitaries,
by expanding alternating products of nonzero powers. Hence
$u^j(vuv^*)u^{-j}$ for distinct integers $j$ have free Haar
limits, again by reduction of words.
\end{proof}

A free semicircular family can now be obtained by ordinary
functional calculus. If $G$ is the standard semicircle distribution
function, the continuous function on the circle given by
\[
 e^{2\pi i s}\ \longrightarrow\
 G^{-1}(2\min(s,1-s)),\qquad 0\le s\le1 ,
\]
with endpoint quantiles $-2,2$, sends Haar measure to the
semicircle. We keep one of the Haar unitaries for the complex
sphere.

We recall the normalization on both sides of \cite{p070}. For our
purpose we only need convergence in moments. A logarithmic
determinant argument then suffices in every dimension.

\begin{prop}\label{catnormal}
Let $s_1,\ldots,s_N$ be standard free semicirculars. For
$0<\lambda\le1$ let $D$ be the positive invertible solution of
\[
 D^{-1}=\lambda 1+\sum_i s_i D s_i .
\]
The contractions $x_i=D^{1/2}s_iD^{1/2}$ converge jointly in moments
as $\lambda\downarrow0$ to the invariant real row.
\end{prop}
\begin{proof}
Here are details which also apply to the matrix implementation.
If $\|s_i\|\le2$, put $\Phi(A)=\sum s_i A s_i$. Iteration of
$A\to(\lambda+\Phi(A))^{-1}$ from $1$ converges in norm uniformly
over these inputs. Indeed the order interval
$[(\lambda+4N/\lambda)^{-1}1,\lambda^{-1}1]$ is preserved.
The least $\alpha$ with $e^{-\alpha}A\le A'\le e^\alpha A$
is a complete metric there, equivalent to the norm metric.
Inversion preserves it, and application of $\lambda+\Phi$
reduces $\alpha$ to at most
\[
 \log(1+\rho(e^\alpha-1)),\qquad
 \rho=\frac{4N}{\lambda^2+4N}<1.
\]
This follows by bounding $\Phi(A)$ by $4N/\lambda$, and likewise
for $A'$. The ratio to $\alpha$ has supremum strictly below $1$
on the bounded distance interval. Every positive invertible
solution belongs to the interval. This also proves that the
solution and $x_i$ admit uniform polynomial approximation for
fixed $\lambda$, by approximating the finitely many inverses
and square roots on their spectral intervals.

For the limit variables consider the energy on positive
invertibles
\[
 E(A)=\sum_i\tau(s_i A s_i A)-2\tau(\log A).
\]
Its infimum is finite. Indeed for $T=A^{1/2}s_1A^{1/2}$ we have
$\tau(\log|T|)=\tau(\log|s_1|)+\tau(\log A)$, with the first
semicircular logarithm integrable. To check this put $H=\log A$
and $T_r=e^{rH/2}s_1 e^{rH/2}$. The tracial derivative of
$\frac12\tau(\log(T_r^2+\eta))$ is
$\tau(HT_r^2(T_r^2+\eta)^{-1})$, by cyclicity. It is bounded by
$\|H\|$ and tends to $\tau(H)$ since $T_r$ has zero kernel.
Integrate from $0$ to $1$ and let $\eta$ decrease to zero.
Now $u^2-2\log|u|\ge1$ gives $E(A)\ge1+2\tau(\log|s_1|)$.

The solution $D$ minimizes $E(A)+2\lambda\tau(A)$. Indeed along
$A_r=D^{1/2}e^{rH}D^{1/2}$ the derivative at zero vanishes by
the equation, and the function is convex. The logarithmic term
is affine by the tracial derivative of $\log$, and each quadratic
term $\tau(x_i e^{rH}x_i e^{rH})$ is an integral of exponentials
against the joint spectral measure of left and right multiplication
by $H$ at $x_i$. Every competitor occurs at $r=1$. Consequently,
for any fixed positive invertible $A$,
\[
 2\lambda\tau(D)\le E(A)-\inf E+2\lambda\tau(A).
\]
First let $\lambda$ decrease to zero, then take the infimum over
$A$. Since $\sum_i x_i^2=1-\lambda D$, the defect goes to zero
also in $L^2$.

Finally the semicircular law is $O_N^+$-invariant by the
noncrossing Wick formula. Each iterate giving $D$ is invariant
by orthogonality, so the normalized family transforms as the
original row. Its limiting laws are invariant and satisfy the
sphere relation. They coincide by the pairing argument of
\cite{p078}, since each innermost pair contracts to $1$.
\end{proof}

For $N\ge3$ we can go further. The corner estimates give a
power bound for the error in the invariant integral. The exponent
below can depend on $N$.

\begin{prop}\label{catrate}
For the semicircular normalization of Proposition~\ref{catnormal},
if $N\ge3$, there is $p\in(0,1)$ such that
\[
 \sup_{0<\lambda\le1}\tau(D^p+D^{-p})<\infty .
\]
For each fixed word the difference between its normalized row
moment and its sphere integral is $O(\lambda^p)$. The estimate
also holds after free complexification.
\end{prop}
\begin{proof}
Put $a=11/10$, $b=20/21$ and $t_0=1/(1+a)$. We use the
semicircular corner estimate of \cite{p070}, Section 10. For
nested projections $P\le Q$ of traces $t,1-at$ in the
semicircular factor, $0<t\le t_0$, it gives
$\sum_i\|Qs_iP\|_2^2\ge ct$ with $c>0$ depending only on $N$.
Take for $P,Q$ upper spectral cuts of $\log D$, splitting
eigenspaces when necessary. If $h$ is the right continuous
decreasing rearrangement of $\log D$, then
\[
 t\ge\sum_i\|Qx_iP\|_2^2
   \ge ct\exp(h(t)+h(1-at)).
\]
In particular $h(t_0)\le\frac12\log(1/c)$.

For $0<r<1$ take $Q$ to be the bottom cut of trace $r$ and $P$
the complement of the top cut of trace $br$. Using
$\sum_i x_i^2=1-\lambda D$ and $\|s_i\|\le2$, we obtain
\[
 r-\lambda r e^{h(1-r)}-br
 \le\sum_i\|Qx_iP\|_2^2
 \le 4Nr\exp(h(1-r)+h(br)).
\]
Indeed the omitted columns cost at most $br$. Hence
$-h(1-r)\le C+\max(h(br),0)$ uniformly in $\lambda$.
With $r=at$ this yields $h_+(t)\le C'+h_+(abt)$ for $t<t_0$,
where $h_+=\max(h,0)$. Since $ab=22/21>1$, iteration gives
$h_+(t)\le C''(1+|\log t|)$, and the same bound follows for
$(-h(1-t))_+$. Exponentiation and integration give the claim
for sufficiently small $p$.

Now $\lambda D\le1$ gives $\lambda\tau(D)\le\lambda^p\tau(D^p)$.
Average the word by $O_N^+$. Its moment is unchanged and the
average is a fixed linear combination of the contractions against
noncrossing pairings. Removing a neighboring pair inserts
$1-\lambda D$ in place of $1$. For each choice of the remaining
indices the trace error is at most $\lambda\tau(D)$, since the
other letters are contractions. Repeating this gives the asserted
bound. Adjoining a free Haar phase preserves it by the polynomial
formula for free mixed moments.
\end{proof}

We choose the arcs once for the limiting rate, before drawing the matrices.
An exact point satisfies the sphere equations at each finite size.
Only the moment requirement is asymptotic.

\begin{thm}\label{catmain}
Suppose $t_n\to t\in(0,\infty)$. For any $N\ge2$ the following are
equivalent.
\begin{enumerate}
\item We have $t\ge1$.
\item There exist $2$ fixed arcs $I,J$ such that the unital matrix algebra generated
by $A_I,A_J$ contains exact points of the free real sphere on $N$
coordinates converging in $*$-moments to the invariant law.
\item The same holds for the free complex sphere.
\end{enumerate}
Convergence is in probability. For $t\ge1$ we can use any disjoint
arcs of lengths $1/(2t)$ and obtain both rows simultaneously,
with the complex row given by free complexification in the limit.
\end{thm}
\begin{proof}
If $t<1$, the kernel of
$B^*\otimes1_n$ has relative dimension at least $1-t_n$ and every
matrix in the algebra of all the arcs acts there by a scalar.
Thus along any sequence with convergence of the moments, passing
to a subsequence of the scalar points, the limit trace dominates
$1-t$ times evaluation at a point. This is impossible for the
invariant trace. Indeed it would dominate the same multiple of
evaluation at every ordinary rotation of this point. In the trace
representation distinct such characters give orthogonal nonzero
projections of trace at least $1-t$. To see this, domination gives
a normal functional by the $L^2$ bound, and the extension is still
multiplicative by separate normality. Its support is a scalar
central summand. There are infinitely many rotations of the point
for $N\ge2$. The argument also excludes convergence in probability,
by passing to an almost surely converging subsequence.

Conversely, suppose $t\ge1$. Choose disjoint arcs $I,J$ of length
$1/(2t)$ each. By \cite{p073} the joint cumulants of the limit
are $t$ times the lengths of intersections. The mixed cumulants
therefore vanish and the pure cumulants all equal $1/2$. Hence
Lemma~\ref{catpair} applies. Form the semicircular approximants
and one extra unitary as above. Use the normalization of
Proposition~\ref{catnormal}. At fixed $\lambda$ the matrix
normalization converges in joint moments with that unitary by
uniform polynomial approximation. In the limit the latter is
Haar and free from the row. Sending $\lambda$ to zero gives the
invariant real row and a free Haar unitary, since free mixed
moments are polynomials in the individual moments.

Choose a deterministic $\lambda_n\downarrow0$ sufficiently slowly.
For instance use $1/j$ after a threshold beyond which the first
$j$ joint moments, in a fixed enumeration, are within $1/j$ of
their fixed-parameter limits with probability at least $1-1/j$.
Increase the thresholds strictly. The self-adjoint families so
obtained are contractions with defect tending to zero in probability.

In the algebra generated by the arcs, take a nearest exact
self-adjoint row for $|\cdot|_2$. The distance tends to zero.
Indeed the trace is a convex combination of normalized matrix
traces on the simple summands. For any $\gamma>0$ the summands
with defect above $\gamma$ have total weight at most the squared
global defect divided by $\gamma^2$. There we can take a scalar
point at bounded cost. On all other summands use
Theorem~\ref{stabmain} or Proposition~\ref{stabsmall}, and finally
let $\gamma$ decrease to zero.

For clarity, the nearest points can be chosen measurably. In each
size, words in the 2 matrices up to the dimension of the ambient
matrix algebra span the generated algebra, by stabilization.
Partition according to a choice of basis among these words using
nonzero Gram minors. On each such piece the projection onto the
span is continuous. Feasibility of the sphere equations in this
span, with coordinates in any fixed closed box and a fixed closed
distance bound, is relatively closed by compactness. Hence the
minimum distance in each box is measurable, with value infinity
for an empty set. Subdivide a box containing the contractions
repeatedly, choosing the first subbox retaining the minimum.
The nested boxes give the required selection.

Write $b_i$ for the resulting row and $z$ for the extra unitary.
By telescoping, all joint moments with $z$ have the same limits
as before correction. The matrices $zb_i$ satisfy both sphere
equations exactly. Their limit law is the invariant complex law
by free complexification \cite{p070}.
\end{proof}

At high rate we center by a matrix, putting
\[
 Z_I=\frac{A_I-t_n(1_d\otimes (tr\otimes id)(P_I))}{\sqrt{t_n}} .
\]

\begin{cor}\label{cathigh}
For $t_n\to\infty$ the simultaneous construction of Theorem~\ref{catmain}
holds in the unital algebra
generated by $Z_I,Z_J$ for $2$ fixed disjoint arcs of positive
lengths, with no restriction on the relative speeds.
\end{cor}
\begin{proof}
Divide by the square roots of the arc lengths. By the Gaussian
arc theorem and variance bound of \cite{p073}, the joint moments
converge in probability to those of $2$ standard free semicirculars.
By the approximation argument in Lemma~\ref{catpair} we may clip
to $[-2,2]$ and apply $\exp(2\pi i G)$ to obtain $2$ free Haar
limits. Conjugate the second by powers of the first and proceed
as in Theorem~\ref{catmain}.
\end{proof}

Disjoint sets of Haar variables give any finite number of freely
independent rows in the limit. Keeping the products $b_i b_j^*$
with the row gives the marked projective inclusion in either case.

For a rank-one rectangle put $T_{ij}=b_i\otimes c_j^*$ for rows
of the required sizes. Then $T,\bar T$ are partial isometries at
each finite size, both rank traces are $1$ and the initial and
final projections have commuting entries across the $2$ legs.
The tensor trace factors even for the same sample on both legs,
giving the orbit law of \cite{p078} in the limit.

\section{Projections of a twisted rectangle}\label{sec:twprojections}

To recover a partial isometry from its initial and final planes, we must choose an isometry between them. To split it further into orthogonal rank-one maps, we must also decompose the initial plane into lines. Both choices will occur in the central reduction.

Let $\mathbb K=\mathbb R,\mathbb C$, with $G_n=O_n,U_n$ respectively. Write $\bar G_n$ for the sign twist, with anticommutation on each row and column and commutation elsewhere for pairs of distinct entries, allowing adjoints. As in \cite{p078}, take the 2 fundamental matrices $a,b$ of $\bar G_M,\bar G_N$ in separate tensor factors. With $1\le r\le\min(M,N)$ put
\[
 T_{ij}=\sum_{s=1}^r a_{is}\otimes b_{js}^*,\qquad
 B=W^*(T_{ij}),\qquad D=W^*((TT^*)_{ik},(T^*T)_{jl}).
\]
We use the product Haar trace. The projections live on separate tensor legs, so their entries commute across legs. We need the position of the algebras computed in \cite{p028} inside $B$.

Write $X$ for the ordinary space of rank $r$ partial isometries $t$ of size $M\times N$ over $\mathbb K$, with its invariant probability. Let $\Sigma_n$ be the group of diagonal signs and let $\Sigma=\Sigma_M\times\Sigma_N$ act by $t\to \epsilon t\eta$ for $(\epsilon,\eta)\in\Sigma$. In $Cl_M\otimes Cl_N$ use self-adjoint Clifford generators $c_i,d_j$ on the respective legs. Thus $c_i^2=d_j^2=1$, the $c_i$ anticommute in distinct indices, the $d_j$ do likewise and the 2 families commute. For increasing products indexed by subsets put
\[
 C=span\{c_Sd_U\mid |S|=|U|\ (2)\},\qquad
 E=Cl_M^0\otimes Cl_N^0\subset C,
\]
where the superscript means even words. All finite algebras here have the trace extracting the empty word. Indeed the ordered Clifford words are an orthonormal basis for this trace, as one sees in the signed left regular representation on subsets.

\begin{lem}\label{lem:twfields}
The algebra $B$ is the algebra of bounded measurable fields on $X$ with values in $C$ satisfying, almost everywhere,
\[
 f(\epsilon t\eta)=\alpha_{\epsilon,\eta}(f(t)),\qquad
 \alpha_{\epsilon,\eta}(c_i)=\epsilon_{ii}c_i,\qquad \alpha_{\epsilon,\eta}(d_j)=\eta_{jj}d_j.
\]
Here $T_{ij}$ is represented by $t_{ij}c_id_j$, and the trace integrates the Clifford trace. Restriction to measurable representatives gives
$B\simeq L^\infty(X/\Sigma)\,\bar\otimes\, C$ with the image probability measure.
\end{lem}
\begin{proof}
For a word in the indicated fields the Clifford product has trace zero unless all outside indices occur evenly on each leg. In the latter case its sign is the product of the 2 inversion signs. This gives exactly the moments of $T$, by the twisted rectangle formula of \cite{p078}. Indeed the common list of summed indices contributes the same sign twice and ordinary integration kills the remaining words of nonzero sign degree. Thus the model is faithful for the measured algebra.

The coordinates satisfy the stated covariance. Conversely, average polynomials in $t_{ij},\bar t_{ij}$ over $\Sigma$. In every surviving monomial the Clifford product attached to it is scalar, equal to $1$ or $-1$. The twisted coordinates therefore generate the scalar functions on $X/\Sigma$, by uniform approximation followed by weak closure.

Almost surely every $t_{ij}$ is nonzero. Its squared modulus is real analytic and positive somewhere, by choosing a coordinate partial isometry. The space is connected except possibly for the real full square, where signs transport the 2 components to each other preserving the modulus. The zero sets in question are thus null. The generic sign stabilizer consists of simultaneous scalar signs, acting trivially on $C$. Choose representatives, for example by lexicographic order on the real and imaginary parts. All fields on these representatives extend covariantly and the trace is unchanged. On the representatives we can divide by $t_{ij}$, first on $|t_{ij}|\ge 1/n$ and then by strong convergence. The resulting $c_id_j$ generate $C$, since pairs on each leg and one product of odd generators suffice.
\end{proof}

There is an extra central sign precisely when $M+N$ is even. For instance, for a square of odd size both individual even Clifford algebras are simple, yet the rectangle has 2 matrix blocks over a generic sign orbit.

\begin{prop}\label{prop:twcenter}
Put $h=2^{\lfloor(M+N-1)/2\rfloor}$ and
$\Sigma^+=\{(\epsilon,\eta)\in\Sigma\mid \det\epsilon\det\eta=1\}$.
The central base of $B$ is $X/\Sigma^+$, with fibers $M_h(\mathbb C)$ and normalized trace. Over $X/\Sigma$ the base has one sheet for odd $M+N$ and 2 equally weighted sheets for even $M+N$, almost everywhere.
\end{prop}
\begin{proof}
Commuting $c_Sd_U$ past $c_id_j$ produces the sign
$(-1)^{1_S(i)+1_U(j)}$ by the parity constraint. Thus only the empty word and possibly the full word are central. The latter occurs for even $M+N$. Multiplying it by a phase gives a central symmetry of trace zero. Changing one coordinate sign exchanges the 2 simple summands. Since $\dim C=2^{M+N-1}$, the matrix size follows in both cases.

For even $M+N$, the symmetry transforms by $\det\epsilon\det\eta$, trivial on the generic stabilizer. Giving the value of a central field at its positive label gives exactly a function on $X/\Sigma^+$. The negative label gives the other lift. For odd $M+N$ each sign orbit is already a $\Sigma^+$-orbit, by multiplying by the simultaneous negative signs.
\end{proof}

We pass from this calculation to the inclusion. For the moment assume $r<M,N$. Give the 2 Grassmannians and all quotients below their invariant or image probabilities. Put
\[
 \Omega=\big(Gr_{rM}(\mathbb K)/\Sigma_M\big)
          \times\big(Gr_{rN}(\mathbb K)/\Sigma_N\big),\qquad
 V=G_r/\{1,-1\}.
\]
The signs act on planes by conjugation of projections. The product in $\Omega$ has independent factors. The extra quotient by $\{1,-1\}$ in $V$ is important already for real lines.

\begin{thm}\label{thm:twprojections}
For $r<M,N$ the tracial inclusion $D\subset B$ is
\[
 L^\infty(\Omega)\,\bar\otimes\, E
 \ \subset\ L^\infty(\Omega)\,\bar\otimes\, L^\infty(V)\,\bar\otimes\, C ,
\]
with constant dependence on $V$ on the left. Its conditional expectation integrates over $V$ and then deletes the odd-odd Clifford terms. In particular
\[
 D'\cap B=L^\infty(\Omega\times V)\,\bar\otimes\,(E'\cap C).
\]
Here $E'\cap C=Z(C)$ if both sizes are odd and $E'\cap C=Z(E)$ otherwise.
\end{thm}
\begin{proof}
Write $p=tt^*,q=t^*t$. The 2 twisted projections have entries $p_{ik}c_ic_k$ and $q_{jl}d_jd_l$, since the middle Clifford generators cancel. Almost surely all off-diagonal entries of each ordinary projection are nonzero. Indeed for any pair use the plane containing the normalized sum of the 2 coordinate vectors and $r-1$ further coordinate vectors outside the pair. The entry there is $1/2$, and the Grassmannian is connected and real analytic. Thus each plane has only scalar signs as stabilizer.

Choose sign representatives for $p,q$, and orthonormal frames $u,v$ for their ranges, all measurably. One can use Gram--Schmidt on the first independent columns of the projections. Every matrix above these planes now has the unique form
\[
                         t=u g v^*,\qquad g\in G_r.
\]
The only remaining ambiguity under signs is $g\to-g$. The ordinary measure first chooses the 2 independent planes and then Haar measure for $g$. Indeed the first $r$ columns of 2 independent Haar matrices have independent Haar changes of frame given the planes, by right invariance. Passing to the representatives for the planes only changes the frames by fixed isometries at each pair of planes. This proves the claimed product decomposition of $X/\Sigma$.

On choosing also a representative for $g$ modulo signs we can use Lemma~\ref{lem:twfields}. The projections depend only on $\Omega$. Averaging ordinary projection polynomials over signs recovers all scalar fields on $\Omega$, and division off the null sets recovers every $c_ic_k,d_jd_l$, as in the lemma. These generate precisely $E$. The expectation follows by orthogonality. Finally a basis word commuting with all the pairs must have $S$ either empty or full, and likewise for $U$. Keeping only the allowed parities gives the stated commutants.
\end{proof}

Here is the finite dimensional calculation in a form which will allow us to compare inclusions with different sizes. Write $M_j=M_j(\mathbb C)$ for matrix blocks and put
\[
 m=2^{\lfloor(M-1)/2\rfloor+\lfloor(N-1)/2\rfloor}.
\]
All direct sums of like blocks have equal weights. In the last line of the table the 4 blocks on the left are grouped in 2 pairs.

\begin{prop}\label{prop:twtable}
The inclusion $E\subset C$ has the following form, with diagonal repetition in the first case and diagonal blocks in each of the others.
\[
\begin{array}{|c|c|c|}\hline
\color{SecondInk}\text{parities of } M,N & \color{SecondInk} E & \color{SecondInk} C \\ \hline
\text{odd, odd} & M_m & M_m\oplus M_m \\ \hline
\text{different} & M_m\oplus M_m & M_{2m} \\ \hline
\text{even, even} & (M_m\oplus M_m)\oplus(M_m\oplus M_m)
 & M_{2m}\oplus M_{2m} \\ \hline
\end{array}
\]
For even $M,N$ the paired labels are $(+,+),(-,-)$ and $(+,-),(-,+)$, using the 2 volume symmetries in $E$.
\end{prop}
\begin{proof}
In $Cl_n^0$ a central basis word must be empty or full by commutation with all pairs. The full word occurs for even $n$, giving 2 equal blocks by changing one sign. Thus the simple blocks have size $2^{\lfloor(n-1)/2\rfloor}$. This gives the middle column. The last follows from Proposition~\ref{prop:twcenter}. The symmetry $c_1d_1$ normalizes $E$, reverses every available volume label and generates $C$ together with $E$. Thus when labels occur it pairs the indicated blocks with equal ranks. When both sizes are odd the 2 coordinate maps from $E$ to the blocks of $C$ are unital isomorphisms by dimension.
\end{proof}

One can also keep the boundary cases in the disintegration. When $r=M<N$, the first projection is the identity. Use just the second Grassmannian modulo signs for $\Omega$, replace $E$ by $1\otimes Cl_N^0$ and use $V=\Sigma_r\backslash G_r$. Indeed in $t=g v^*$ all left signs are still available, absorbing also the common sign of $v$. The same proof gives the field inclusion and expectation with the corresponding Clifford projection. For $r=N<M$ interchange the sides. When $r=M=N$ the smaller algebra is scalar and Lemma~\ref{lem:twfields} applies directly.

\section{The stabilizer quotient after twisting}\label{sec:twstabilizer}

We keep $B,D$ and include all ranks again. Consider the action by the full product, or by its effective image with coefficients
\[
              w_{(ij)(kl)}=a_{ik}\otimes b_{jl}^* .
\]
Let $A$ denote the von Neumann algebra of the quotient by the stabilizer of the rectangular matrix $J$ with ones in the first $r$ diagonal positions and zeroes elsewhere. Thus $B\subset A$. We have equality exactly at rank one at the polynomial level, by \cite{p078}. We now determine the whole measured inclusion. In particular we will see how to recover all the missing functions from one side of the rectangle.

Write $H_r\subset G_r$ for the monomial group, with signs over $\mathbb R$ and phases over $\mathbb C$. The quotient $W=G_r/H_r$ is the space of unordered decompositions of $\mathbb K^r$ into $r$ mutually orthogonal lines, with its invariant probability. Let $Y$ be the space of pairs consisting of $t\in X$ and such a decomposition of $ran(t)$. Equivalently a point of $Y$ is an unordered collection of $r$ rank-one partial isometries with mutually orthogonal initial spaces and mutually orthogonal ranges. Indeed the summands are $p_s t$ when $p_s$ are the projections onto the chosen lines. Give $Y$ the probability obtained by choosing $t$ uniformly and the decomposition uniformly in its range.

\begin{lem}\label{lem:twmarked}
For the full product, $A$ is the algebra of covariant fields on $Y$ with values in $C$, with the same covariance and trace as in Lemma~\ref{lem:twfields}. The action on the marked lines is by the left signs. The inclusion of $B$ is pullback along $Y\to X$.
\end{lem}
\begin{proof}
In the stabilizer the equation $aJb^*=J$ gives $aJ=Jb$ and $a^*J=Jb^*$. Hence both matrices preserve their leading blocks and these blocks coincide. Since the 2 factors commute, the common block has commuting entries and adjoints. Anticommutation then makes products in distinct positions of a row or column vanish. This gives exactly $H_r$ on the leading block and independent twisted groups on the complements, omitting empty complements. Conversely such blocks give the required stabilizer, as in \cite{p078}.

First take invariants for the complements. These are precisely the 2 frame algebras on the first $r$ columns by the frame theorem of \cite{p078}, applied separately. As vector spaces they are the ordinary frame polynomial algebras, since in the sign twist each monomial changes only by its row and column inversion signs. We explain why the remaining diagonal $H_r$ action leaves only the outside twist.

Average first over simultaneous column signs. This keeps just the words whose lists of column indices on the 2 legs have identical parities, index by index. For complex matrices we also require invariance under simultaneous column phases, imposing the usual equality of total starred and unstarred multiplicities at each column. The signs in the twist do not affect these diagonal actions. A common permutation changes the inversion sign of a column list by
\[
             (-1)^{\sum_{i<j,\ \pi(i)>\pi(j)} n_i n_j},
\]
where $n_i$ is the multiplicity of $i$ in the list. The changes cancel between the 2 lists by the parity condition. Hence on the diagonal invariants the permutation action is the ordinary one under the linear identification. The column signs in multiplying 2 such homogeneous elements also cancel. Indeed the exponent on either leg is $\sum_{i>j} n_i n'_j$ for the 2 column lists on that leg. The same applies to the adjoint, using $n'=n$ for the order reversal. These computations can be made before averaging over permutations.

Thus we have the ordinary functions of 2 frames modulo simultaneous right multiplication by $H_r$, with multiplication and adjoint twisted just on the outside indices. This ordinary quotient is $Y$. In fact a pair of frames $u,v$ gives $t=uv^*$ and the lines of the columns of $u$. Once those columns are chosen in order with their phases, $v=t^*u$ is forced. The image of the 2 frame measures is the stated law by simultaneous right invariance under $G_r$.

For clarity, an ordinary homogeneous function of outside degree $(S,U)$ is represented by that function times $c_Sd_U$. The allowed degrees have equal parities by simultaneous scalar signs. The multiplication of the ordered words supplies precisely the outside twist, and the empty coefficient integrates to the Haar trace. The invariant polynomials are dense in continuous quotient functions by polynomial approximation on the frame product followed by averaging over $H_r$. Taking the finite sign components and then weak closures gives all the indicated fields. Equivalently one can take the invariant polynomial vectors first, since Haar averaging onto the stabilizer invariants is a trace-preserving projection with dense polynomial image in its range. Finally $T_{ij}$ goes to $t_{ij}c_id_j$, which proves the assertion about $B$.
\end{proof}

We will use the following fourth-order tensor, suppressing the tensor unit on the second leg,
\[
                    R_{iklm}=\sum_{s\le r}a_{is}a_{ks}^*a_{ls}a_{ms}^*.
\]
A sum of fourth powers detects strictness as in \cite{p078}. Keeping the other entries of the tensor will let us reconstruct the omitted decomposition.

\begin{thm}\label{thm:twstabilizer}
For the full and effective actions the 2 stabilizer quotient algebras coincide inside the product. At every rank we have
\[
 A=W^*(B,R_{iklm}),\qquad
 (B\subset A)\simeq
 (B\otimes 1\subset B\,\bar\otimes\, L^\infty(G_r/H_r)).
\]
The expectation onto $B$ integrates the last variable. In particular $B'\cap A=Z(A)$, and $A$ is generated by $B$ and its relative commutant.
\end{thm}
\begin{proof}
For the full action choose representatives on $X/\Sigma$ as before. The generic sign stabilizer acts trivially also on the lines. A measurable frame of the range identifies their unordered decompositions with $W$, preserving the conditional probabilities. Restricting the fields of Lemma~\ref{lem:twmarked} to these representatives proves the product formula.

In this model we have
\[
              R_{iklm}=\left(\sum_s (p_s)_{ik}(p_s)_{lm}\right)c_ic_kc_lc_m .
\]
The column signs disappear since the column is constant within each summand. All constant matrices in $C$ belong to $B$ on the representatives, so we recover the scalar tensor. As an operator on matrices it gives the map
\[
                     z\to\sum_s Tr(p_s z)p_s .
\]
Its range is the span of the $p_s$, whose rank-one projections are exactly the $p_s$. Thus the tensor separates decompositions, even without choosing an ordering. More explicitly, on the compact space $Y$ the entries of $t$ and of the scalar tensor are continuous and jointly separate points. On our representatives the former are scalar functions already in $B$. Polynomial approximation on $Y$ and restriction therefore give all scalar fields, and hence all of $A$.

It remains to show that the same tensor belongs to the effective quotient. Its algebra is contained in the full one, since restricting the full stabilizer map to the effective algebra factors through the effective stabilizer. Denote the latter quotient map by $\pi$. All products $a_{ih}a_{kl}^*$ belong to the effective algebra by summing $w_{(ij)(h1)}w_{(kj)(l1)}^*$ over $j$. For $s\le r$ we have
\[
 \sum_j w_{(ij)(ss)}^* T_{kj}=a_{is}^*a_{ks},\qquad
 \sum_j T_{kj} w_{(ij)(ss)}^*=a_{ks}a_{is}^* .
\]
After applying $\pi$ the 2 left sides agree, since $\pi(T)=J$. For $i\ne k$ the right sides are opposite, so both vanish in the quotient. For $i=k$ their common image $q_{is}$ is zero for $i>r$ and equals $\pi(w_{(ii)(ss)}^*)$ otherwise.

The positive elements $q_{is}$ sum to one on each column, and on each row for $i\le r$ by $\pi(T_{ii})=1$. They are orthogonal on each column since for $i\ne k$ we have
\[
 (a_{is}^*a_{is})(a_{ks}^*a_{ks})=(a_{is}^*a_{ks})(a_{ks}^*a_{is}),
\]
by normality and commutation of squared moduli. Hence they are projections. The effective stabilizer coaction now sends $a_{is}a_{ks}^*$ to
$\sum_{h\le r}a_{ih}a_{kh}^*\otimes q_{hs}$. Multiplying 2 such formulas at the same $s$ and summing over $s$ fixes $R_{iklm}$. This proves equality of the 2 algebras. The final claims follow from the product formula.
\end{proof}

How high a degree is needed here? Count letters from $a,b$ and their adjoints in the full product. In the effective image count letters from $w$ and its adjoint. In each case degree means the least bound on word length in a polynomial expression.

\begin{cor}\label{cor:twdegree}
For $r\ge2$ the least degree of stabilizer invariants generating $A$ over $B$ as a von Neumann algebra is $4$ for the full product and $2$ for the effective image. In the second case we can take the entries of
\[
                  S_{ijkl}=\sum_{s\le r} w_{(ij)(ss)} w_{(kl)(ss)}^*
\]
as generators over $B$.
\end{cor}
\begin{proof}
Average full-product words of length at most 3 under the ordinary monomial subgroup of the stabilizer, simultaneous on the leading columns and independent on the complements. Odd lengths disappear by simultaneous negation of the matrices. At length 2 the diagonal signs require the same column within the same block, and phases in the complex case require opposite exponents. A permutation average then sums over that block. For letters on different legs only the leading block contributes and we get multiples of $T_{ij}$ or its adjoint. On the same leg we get entries of the 2 projections or of their complements, up to signs and scalar multiples. Indeed the opposite order is obtained by interchanging the row indices and using anticommutation for distinct positions in one column. Thus all invariants of degree at most 3 belong to $B$. This gives both lower bounds since a letter of $w$ has degree 2 in the full product, and $B\ne A$.

Theorem~\ref{thm:twstabilizer} gives the first upper bound. For the other, $S_{ijkl}$ is invariant under the full stabilizer by the monomial description. It belongs to the effective algebra, hence to the effective stabilizer quotient by the same theorem. This also gives polynomial invariance, since the averaging projection preserves polynomials and the Haar trace is faithful on them.

Let $q_s=t^*p_st$ be the corresponding initial lines, identified with their projections. In the field model we have
\[
                    S_{ijkl}=\left(\sum_s(p_s)_{ik}(q_s)_{lj}\right)c_ic_kd_jd_l .
\]
Here the 2 equal column indices on each leg yield no sign. Removing the constant Clifford factor on representatives gives the coefficients of the map $z\to\sum_s Tr(q_sz)p_s$. Its range is the span of the $p_s$ since the $q_s$ are orthogonal rank-one projections. The same separation argument as before finishes the proof.
\end{proof}

The expectation of the tensor $R$ itself has a short formula. Use the ordinary projection $p=tt^*$ on the sign representatives, and put $\delta=1,0$ over $\mathbb R,\mathbb C$, respectively.

\begin{prop}\label{prop:twaverage}
The conditional expectation from $A$ onto $B$ satisfies
\[
 E_B(R_{iklm})=
 \frac{p_{ik}p_{lm}+p_{im}p_{lk}+\delta p_{il}p_{km}}{r+1+\delta}
                   \,c_ic_kc_lc_m .
\]
In each term the Clifford letters stay in the original order.
\end{prop}
\begin{proof}
At fixed $t$ we may order the lines uniformly. Each projection $p_s$ then has the law of $zz^*$ for a uniform unit vector in the range of $p$. Take a standard real or complex Gaussian vector in this range with covariance $p$. Its fourth moment in positions $i,k,l,m$ with conjugation in the second and fourth positions is the numerator, by the Gaussian pairing formula. Its radius is independent of its direction and has fourth moment $r(r+1+\delta)$ by summing the same formula on the diagonal in an orthonormal basis. Division and summation over the $r$ lines give the result.
\end{proof}

For the full square the larger space thus retains an entire decomposition of the ambient space even though $TT^*=T^*T=1$. We can see this extra variable in the law of one positive element. For an ordinary matrix with orthonormal columns the expression in question is
\[
 \frac{\sum_{s\le r}|a_{1s}|^4}{(\sum_{s\le r}|a_{1s}|^2)^2}.
\]
It measures how the projection of the first basis vector is distributed among the $r$ lines. Both numerator and denominator survive twisting because the signs disappear in the squares of the moduli. The calculation exhibits a distinction that the abstract inclusions will lose.

\begin{prop}\label{prop:twdir}
Let $r\ge2$, put $P=(TT^*)_{11}$ and consider the central element of $A$ given by
\[
                   F=\frac{R_{1111}}{P^2}.
\]
This quotient is bounded and independent of $B$ and has the law of $\sum_{s=1}^r z_s^2$ for a Dirichlet vector of parameters $(\beta,\ldots,\beta)$, where $\beta=1/2,1$ over $\mathbb R,\mathbb C$ respectively. Its law determines $r$ and $\mathbb K$.
\end{prop}
\begin{proof}
In the field model $P=\sum_s (p_s)_{11}$ is positive almost everywhere, and $R_{1111}=\sum_s (p_s)_{11}^2\le P^2$. Thus the quotient is scalar on the matrix fibers and is obtained by bounded truncations. Given $t$, the ratios $(p_s)_{11}/P$ in a uniformly random ordering are the squared coordinate moduli of a uniform unit vector in $\mathbb K^r$. Indeed we express the normalized projection of the first basis vector in a Haar basis of the range. Normalizing independent Gaussians gives the stated Dirichlet law. The conditional law of $F$ is constant over $t$, so the expectation of any bounded function of $F$ onto $B$ is scalar.

The support is $[1/r,1]$ by continuity and full support on the simplex. Each coordinate has second moment $\beta(\beta+1)/(r\beta(r\beta+1))$ by the beta integral. Thus the mean of $F$ is $(\beta+1)/(r\beta+1)$, distinguishing the 2 fields once $r$ is known.
\end{proof}

Keeping just the first diagonal entries of the 2 projections in addition to $F$ recovers both ambient sizes as well, since their integrals are $r/M$ and $r/N$. For example, when $r=2$ we have
\[
 F=z^2+(1-z)^2=\frac12+2\left(z-\frac12\right)^2 .
\]
Over $\mathbb R$ the variable $z$ has the arcsine law on $[0,1]$, and over $\mathbb C$ it is uniform there. Writing $F=(1+u^2)/2$ with $u=|2z-1|$ gives the respective densities
\[
 f_{\mathbb R}(t)=\frac{1}{\pi\sqrt{(t-1/2)(1-t)}},\qquad
 f_{\mathbb C}(t)=\frac{1}{\sqrt{2t-1}},\qquad \frac12<t<1.
\]
Indeed $u$ has density $2/(\pi\sqrt{1-u^2})$ in the first case and density $1$ in the second. Thus the real law is again an arcsine law. The means are $3/4$ and $2/3$, respectively.

We conclude with the classification obtained by forgetting all the coordinates. The inclusions remember which of the extra classical variables have a diffuse law. To detect this for the first inclusion we use the index of its trace-preserving expectation $E$, given by
\[
 [B:D]=\left(\sup\{c\ge0\mid E(x)\ge cx\text{ for all }x\in B,\ x\ge0\}\right)^{-1}
\]
with value infinity when the supremum is zero.

\begin{thm}\label{thm:twchain}
For $r<M,N$ a complete list of invariants of the tracial chain $D\subset B\subset A$ consists of
\begin{enumerate}
\item the integer $m=2^{\lfloor(M-1)/2\rfloor+\lfloor(N-1)/2\rfloor}$,
\item whether both $M,N$ are odd,
\item whether $r=1$,
\item whether $r=1$ and $\mathbb K=\mathbb R$.
\end{enumerate}
In particular, at fixed ambient sizes all interior ranks at least $2$ over either field give isomorphic chains.
\end{thm}
\begin{proof}
The homogeneous matrix sizes of $D,B$ recover $m$ and the second answer by Proposition~\ref{prop:twtable}. The equality $B=A$ detects $r=1$ by Theorem~\ref{thm:twstabilizer}, since $W$ is diffuse at every higher rank. Finally $D\subset B$ has index 2 for real lines and infinity otherwise. Indeed for real lines $V$ is a point and the expectation is the average of the identity and the sign change on the odd-odd part. The lower bound $1/2$ is sharp on $(1+c_1d_1)/2$. In all other cases $V$ is diffuse, and projections of arbitrarily small positive measure in its scalar algebra rule out any positive bound.

Conversely, the base $\Omega$ is a diffuse standard probability space, since both Grassmannians have positive dimension and the sign groups are finite. In the last line of Proposition~\ref{prop:twtable} absorb the choice of a pair of blocks into this base. We are left with exactly the same inclusion as for different parities. The first line is already determined by $m$. Each of $V,W$ is either a point or a diffuse standard probability space, as specified by the last 2 answers. Indeed the nontrivial quotients here are infinite transitive compact spaces, so have no atoms. Replacing every diffuse base by the unit interval in the 2 product descriptions now identifies the entire chains.
\end{proof}

Thus the loss of rank in the measured Grassmannians of \cite{p028} persists even if we retain the rectangle and its full stabilizer quotient. The conditional law in Proposition~\ref{prop:twdir} locates the rank in the choice of coordinates on the last space.

\medskip
\noindent{\em Computations.} The accompanying file {\tt checks.py} checks the numerical bounds in Section 3 and computes the overlaps in small dimensions directly from the kernels of the contractions. It also checks the rank inequalities of Section 9 through matrix size $1000$ and the Clifford calculation of Section 11 for $2\le M,N\le7$. It also tests the graph parametrizations, the scaling identities and the sharpness example of Section 9. The file {\tt aspects\_checks.py} by Claude gives independent tests for Section 3 and numerical experiments for Sections 10 and 12. The proofs above are independent of these finite checks.

\end{document}